\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{capt-of,placeins,needspace}
\usepackage{seqsplit}
\usepackage{tikz}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Sublinear Bounds on Radial Transport Enhancement in a Modified Hasegawa\textendash{}Wakatani Channel},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheoremstyle{discussion}{6pt}{3pt}{\normalfont}{}{\bfseries}{.}{\newline}{}
\theoremstyle{discussion}
\newtheorem{conjecture}{Conjecture}[section]
\newtheorem{question}[conjecture]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Nu}{\mathrm{Nu}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}

\title[Transport enhancement in a modified Hasegawa--Wakatani channel]{Sublinear Bounds on Radial Transport Enhancement in a Modified Hasegawa--Wakatani Channel}
\author{Dave Goel}

\begin{document}

\dedicatory{\upshape First version: December 11, 2026. This version: December 11, 2026.}

\begin{abstract}
We bound long-time radial particle transport relative to conduction in the two-dimensional modified Hasegawa--Wakatani model with fixed densities at stress-free walls one ion-sound gyroradius apart. As the density drop increases with all other parameters fixed and positive, our upper bounds grow as the square root of the drop for equal viscosity and diffusivity and as its two-thirds power otherwise. To our knowledge these are the first continuum bounds on this flux in that setting. We also give a sufficient condition for disturbances of arbitrary amplitude to decay and certify sharper transport bounds at five parameter values. We establish these estimates for smooth, boundary-compatible global solutions without proving global existence for general initial data.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:intro}

How much faster can drift waves carry particles across the magnetic field at the edge of a confined plasma than diffusion alone? By analogy with heat transfer, we call the ratio of total radial transport to the conductive flux the Nusselt number $\Nu$. Pure conduction gives $\Nu=1$, so $\Nu-1$ isolates the convective contribution. A simulation measures this excess along a particular trajectory over a finite time. We seek a bound on the long-time average that holds for every smooth solution.

For over four decades the two-field equations of Hasegawa and Wakatani~\cite{HasegawaWakatani1983,WakataniHasegawa1984} (HW) and their variants have served as minimal models of resistive drift-wave turbulence~\cite{CamargoBiskampScott1995,Bos2008} and its regulation by zonal flows~\cite{PushkarevBosNazarenko2013}. Zonal flows also regulate transport in tokamak simulations~\cite{Dimits2000} and other drift-wave models~\cite{Diamond2005,ConnaughtonNazarenkoQuinn2015}. In the modified Hasegawa--Wakatani (mHW) model of Numata, Ball, and Dewar~\cite{NumataBallDewar2007}, parallel resistive coupling acts only on non-zonal fluctuations. Linear theory locates the first growing disturbance. It leaves open the transport sustained after that disturbance has grown.

We take the channel width to equal one ion-sound gyroradius. At this width the dimensionless vorticity is the Laplacian of the potential. The parameters are density drop $G$, viscosity $\mu$, particle diffusivity $D$, adiabaticity $\alpha$ and poloidal period $L_y$. As $G\to\infty$ with all other parameters fixed and positive, our upper bounds on $\Nu$ scale as $G^{1/2}$ for $\mu=D$ and $G^{2/3}$ for $\mu\ne D$. The distinction comes from potential vorticity, the vorticity minus the total density. With equal diffusivities it stays between its wall values if it starts there. For general initial data the overshoots decay exponentially in $L^2$. With unequal diffusivities we bound these excursions using the density field.

When must even large disturbances decay? Figure~\ref{fig:before_after}(a) compares two thresholds we derive for this channel at $\mu=D=\nu$. Linear theory tests infinitesimal disturbances. Our nonlinear estimate guarantees decay at any amplitude below a sufficient threshold in $G$. At period $2\pi$ we can choose this threshold so its ratio to linear onset tends to one as $R=\alpha/\nu\to\infty$. Even above linear onset, at $G=3.2$, $\alpha=10$, $\nu=10^{-3}$ and $L_y=2\pi$, we bound long-time transport by $1.355$ times conduction. We compare our bounds with finite-window means from spectral and finite-difference direct numerical simulations (DNS).

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figs_r13/fig1_phase_before_after.pdf}
\caption{\textbf{Stability and transport at $\mu=D=\nu=10^{-3}$ and $L_y=2\pi$.} \emph{(a)} We derive both curves for these walls (Appendix~\ref{app:A2}). The dashed curve marks linear onset $G_L$. Above it, conduction remains a solution but is linearly unstable (pink). The solid curve joins sufficient thresholds for decay at any amplitude (Remark~\ref{rem:32ray_period}). At each sample, decay holds strictly below the unrounded threshold. In the gray gap the plotted tests leave open whether all disturbances decay. Joins and shading between samples are schematic. \emph{(b)} At $R=10^4$ both drives exceed linear onset ($G_L\simeq2.87622$). Linear theory alone gives no transport ceiling. Our optimized bounds (solid) improve our analytical bounds (dashed, Theorem~\ref{thm:skewpv}(2)). Red excludes values strictly above the solid lines (Table~\ref{tab:five_fixtures}).}
\label{fig:before_after}
\end{figure}

Two variational approaches guide our analysis. Howard and Busse~\cite{Howard1963,Busse1969} optimized transport subject to integral constraints. Doering and Constantin~\cite{DoeringConstantin1992,DoeringConstantin1994,DoeringConstantin1996} introduced background fields to bound long-time averages. Kerswell~\cite{Kerswell1998} related the two approaches.

In two-dimensional stress-free convection, Whitehead and Doering~\cite{WhiteheadDoering2011} used enstrophy to control the normal velocity near the walls. We adapt that estimate to drift waves and unequal diffusivities. Related work treats convection at infinite Prandtl number~\cite{OttoSeis2011}, competing diffusing fields~\cite{Balmforth2006}, steady solutions and time stepping~\cite{WenChiniKerswellDoering2015,WenGoluskinLeDucChiniDoering2020,WenGoluskinDoering2022}, and optimal wall-to-wall transport~\cite{HassanzadehChiniDoering2014,TobascoDoering2017,SouzaTobascoDoering2020}.

The computational bounds draw on auxiliary functionals and sums of squares for dynamical systems~\cite{Chernyshenko2014,FantuzziGoluskinHuangChernyshenko2016,TobascoGoluskinDoering2018,Goluskin2018,FantuzziWynn2015,GoluskinFantuzzi2019} and on variational bounds for shear flows and convection~\cite{FantuzziWynn2016,Fantuzzi2018,ArslanFantuzziCraskeWynn2021,FantuzziArslanWynn2022,RajkotiaZaheerGoluskin2026}. We use a semidefinite program (SDP) to find candidate coefficients and then check each bound on all spatial modes.

Three features of wall-bounded mHW shape the estimates.
\begin{enumerate}
\item \emph{Dispersive drift waves.} Parallel resistivity excites traveling waves with nonzero real frequency at linear onset. The resulting stability problem is non-self-adjoint.
\item \emph{Active potential vorticity.} The advected scalar $q=\Delta\phi-N$ couples the electrostatic potential $\phi$ to the total density $N$. We exploit this coupling by combining the energy, potential-vorticity (PV) and enstrophy balances.
\item \emph{Dependence on diffusivity.} When $\mu=D$, potential vorticity $q$ obeys a pure advection--diffusion equation. If $q$ initially lies in $[-G,0]$, it remains there pointwise. For arbitrary compatible initial data, the overshoots $(q)_+$ and $(-G-q)_+$ decay exponentially in spatial $L^2$. For any bounded positive radial weight of unit integral, the weighted non-zonal PV variance averaged over $[0,T]$ is at most $G^2/4+O(1/T)$. When the diffusivities differ, the density perturbation supplies a source that can drive $q$ outside the wall interval. Lemma~\ref{lem:identities} estimates the non-zonal part of these excursions. Theorem~\ref{thm:unequal_wallstrain} uses that estimate to bound transport.
\end{enumerate}

\subsection{Related models and main results}
\label{sec:lit}

Table~\ref{tab:before_after} compares our results with earlier work. The choice of potential vorticity matters. In the flux-balanced Hasegawa--Wakatani (bHW) model~\cite{MajdaQiCerfon2018,QiMajdaCerfon2019}, $q^b=\Delta\phi-\tilde n$ uses only the non-zonal density fluctuation $\tilde n$. The corresponding advected field in mHW contains the full density.

For channel bHW, Qi and Majda~\cite[Propositions~1--2]{QiMajda2020} used a conserved impulse to bound inviscid enstrophy. Their steady-state analysis relates radial flux to dissipation. The resulting variance estimates use an effective count of zonal modes and, for energy variance, an empirical sign condition on the advected flux. These estimates leave open a bound on long-time radial transport in channel mHW. Related studies~\cite{QiMajdaCerfon2020,GuillonGurcan2025,Guillon2025JPP} examine transport numerically. Stals~\cite{Stals2011} studied Fourier approximations by centre-manifold reduction.

\begin{table}[!ht]
\centering
\caption{Stability and transport between fixed-density walls one ion-sound gyroradius apart. Here $R=\alpha/\nu$ for $\mu=D=\nu$. The estimates apply to smooth global solutions.}
\label{tab:before_after}
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
\textbf{Question} & \textbf{Before} & \textbf{After (this paper)} \\
\midrule
When must all disturbances decay? &
Linear stability leaves open whether disturbances of arbitrary amplitude decay to conduction. &
\textbf{Theorem~\ref{thm:dome}.} We derive linear onset for these walls and prove decay at any amplitude below a sufficient threshold. At period $2\pi$ we can choose it so its ratio to onset tends to one as $R\to\infty$. \\
\addlinespace[4pt]
How large can transport be if $\mu=D$? &
The bHW variance estimates~\cite{QiMajda2020} concern a different advected field and observable. &
\textbf{Theorems~\ref{thm:skewpv}--\ref{thm:wd_mhw}.} At high drive the bound on $\Nu$ grows as $(G/\nu)^{1/2}$ for fixed $R$. A bound of order $(G/\nu)^{2/3}$ holds uniformly in $\alpha$. \\
\addlinespace[4pt]
What changes if $\mu\ne D$? &
Unequal diffusion breaks the PV maximum principle. Bounds for double-diffusive convection~\cite{Balmforth2006} do not bound the flux in this model. &
\textbf{Theorems~\ref{thm:unequal_basic}--\ref{thm:unequal_wallstrain}.} A linear bound covers both stress-free and no-slip walls. At stress-free walls the high-drive bound grows as $G^{2/3}$ for any fixed positive $\alpha,\mu,D$. \\
\addlinespace[4pt]
Can optimization sharpen the bounds? &
Semidefinite methods~\cite{FantuzziWynn2015,FantuzziWynn2016,Goluskin2018} bound averages in other systems. Simulations~\cite{QiMajdaCerfon2020,Guillon2025JPP} give finite-time fluxes. &
\textbf{Sections~\ref{sec:sdp} and~\ref{sec:dns}.} We sharpen our analytical bounds at five benchmarks. At $G=3.2$, $\alpha=10$, $\nu=10^{-3}$ and $L_y=2\pi$ our bound drops from $5.825187$ to $1.354599$, at most $35.5\%$ above conduction. \\
\bottomrule
\end{tabular}
\end{table}

After the model and balances (Section~\ref{sec:pde}), we treat stability, analytical bounds, optimization and numerical comparisons in turn. Appendices~\ref{app:proofs} and~\ref{app:modal} give the proofs and certificate checks.

\section{Channel equations and balances}
\label{sec:pde}

\subsection{The modified Hasegawa--Wakatani model}
\label{sec:model}

Let $x$ be the radial coordinate and $y$ the periodic poloidal coordinate in $\Omega=(0,1)\times\mathbb T_{L_y}$. We use $L_y=2\pi$ for numerical comparisons and retain $L_y$ as a parameter in the analysis.
We measure lengths in units of the channel width $L_x$ and restrict
the model to $L_x=\rho_s$, where $\rho_s$ is the ion-sound gyroradius. This fixes a physical ratio. For other
widths the polarization relation becomes $\zeta=(\rho_s/L_x)^2\Delta\phi$,
which the analysis below does not treat. We scale density and potential so that the resistive response is
proportional to $\tilde\phi-\tilde n$. The perturbation $n$ and the imposed drop
$G=N(0)-N(1)$ have the same dimensionless density units.
All times and time steps use the dimensionless time $t$ of~\eqref{eq:mhw},
in which advection has unit coefficient.
Write
\[
 \bar f(x,t)=\frac1{L_y}\int_0^{L_y} f(x,y,t)\,dy,\qquad
 \tilde f=P_\perp f=f-\bar f,\qquad
 \langle f\rangle=\int_0^1\bar f(x,t)\,dx .
\]
Thus $\bar f$ is the zonal part, also denoted by $\langle f\rangle_y$. A radial function inside a domain average is extended constantly in $y$. All poloidal $L^2$ norms use $dy/L_y$, so $\|f(x,\cdot)\|_y^2=\overline{|f|^2}(x)$ and $\|f\|^2=\langle|f|^2\rangle$.

The electrostatic potential $\phi$ determines the incompressible drift $\mathbf u=(-\phi_y,\phi_x)$ and vorticity $\zeta=\Delta\phi$. The total density $N=G(1-x)+n$ consists of the conductive profile with imposed wall drop $G>0$ and a perturbation $n$. Total potential vorticity is $q=\zeta-N=-G(1-x)+\hat q$, where $\hat q=\zeta-n$ vanishes at the walls. With $J(a,b)=a_xb_y-a_yb_x$, the equations are
\begin{equation}
\label{eq:mhw}
\begin{aligned}
\partial_t \zeta + J(\phi, \zeta) &= \alpha P_\perp(\phi - n) + \mu\Delta\zeta, \\
\partial_t n + J(\phi, n) &= \alpha P_\perp(\phi - n) + D\Delta n - G\phi_y,
\end{aligned}
\end{equation}
subject to stress-free, fixed-density boundary conditions at the radial walls $x \in \{0, 1\}$,
\begin{equation}
\label{eq:bc}
\phi = \zeta = n = \hat{q} = 0 \qquad \big(N(0)=G,\; N(1)=0,\; q(0)=-G,\; q(1)=0\big) \qquad \text{on } x \in \{0, 1\}.
\end{equation}
Zonal modes ($k = 0$) are retained everywhere in advection, diffusion, Poisson inversion, and diagnostics, and are subtracted solely in the parallel resistive coupling $\alpha P_\perp(\phi - n) = \alpha(\tilde{\phi} - \tilde{n})$. Writing $w := \tilde{n} - \tilde{\phi}$ and $\tilde{q} = \tilde{\zeta} - \tilde{n} = P_\perp \hat{q}$, the instantaneous and finite-time-averaged radial convective particle flux and Nusselt number are
\begin{equation}
\label{eq:flux_nu}
\Gamma(t) := \langle n u_x \rangle = -\langle n \phi_y \rangle, \qquad \Gamma_T := \frac{1}{T}\int_0^T \Gamma(t)\,dt, \qquad \Nu_T := 1 + \frac{\Gamma_T}{D G},
\end{equation}
so that pure conduction ($\phi = n \equiv 0$) satisfies $\Gamma_T = 0$ and $\Nu_T = 1$. We use $\Gamma$ without a time argument for the instantaneous flux when the time is clear. In continuum bounds we abbreviate $\limsup_{T\to\infty}\Nu_T$ by $\Nu$ and $\limsup_{T\to\infty}\Gamma_T$ by $\overline{\Gamma}$. Numerical values refer to the indicated finite windows. Equal-diffusivity results set $\mu = D = \nu$ and define the adiabaticity ratio $R := \alpha/\nu$. Throughout, we write $\langle f, g\rangle_T := \frac{1}{T}\int_0^T \langle f(t)g(t)\rangle\,dt$ and $\langle f\rangle_T := \frac{1}{T}\int_0^T \langle f(t)\rangle\,dt$.

\subsection{Solution class and a priori estimates}
\label{sec:identities}

We consider smooth, boundary-compatible global solutions of~\eqref{eq:mhw}--\eqref{eq:bc}, with $\mu,D,G>0$ and $\alpha\ge0$, for which the integrations by parts below are valid. We do not address global existence for arbitrary initial data. Kondo~\cite{Kondo2018} studied global existence for the periodic HW equations. For bHW, Chen, Chen and Luo~\cite{ChenChenLuo2026} proved local well-posedness for large data and global well-posedness for small data under a further restriction on the coefficients. Cao, Farhat and Titi~\cite{CaoFarhatTiti2013} treated an inviscid three-dimensional pseudo-Hasegawa--Mima model.

\begin{lemma}[Uniform bounds and finite-time balances]
\label{lem:identities}
Along every smooth, boundary-compatible global trajectory of~\eqref{eq:mhw}--\eqref{eq:bc} with $\mu, D > 0$, $\alpha \ge 0$, and $G > 0$ (proof in Appendix~\ref{app:A1}), the energy and enstrophy remain uniformly bounded in time,
\[
\sup_{t \ge 0}\big(\|n(t)\|^2 + \|\nabla\phi(t)\|^2\big) \le C_E(\mathrm{data}, G, \alpha, \mu, D) < \infty,
\qquad
\sup_{t \ge 0}\|\zeta(t)\|^2 \le C_\zeta(\mathrm{data}, G, \alpha, \mu, D) < \infty,
\]
and the following identities and estimates hold. We display the finite-time endpoint terms where they affect the bounds.
\begin{enumerate}
\item \emph{Lifted energy balance.} For any $\tau \in H^1(0,1)$ with $\tau(0) = G$, $\tau(1) = 0$, $b(x) := \tau(x) - G(1-x)$, and $\theta := N - \tau = n - b$ ($\theta|_{x=0,1} = 0$, $\tilde{\theta} = \tilde{n}$),
\begin{equation}
\label{eq:lifted_energy}
D\langle\|\nabla\theta\|^2\rangle_T + \mu\langle\|\zeta\|^2\rangle_T + \alpha\langle\|w\|^2\rangle_T + 2\langle\tau' u_x \theta\rangle_T = D\|\tau'\|_2^2 - D G^2 - G\Gamma_T + \frac{F(T) - F(0)}{T},
\end{equation}
where $F(t) := \|b\|^2 - \frac{1}{2}\|\theta(t) - b\|^2 - \frac{1}{2}\|\nabla\phi(t)\|^2 \le \|b\|^2$ unconditionally (so $F(T) \le G^2$ uniformly in wall-layer width $\delta$ whenever $\tau(x) \in [0, G]$, and $(F(T)-F(0))/T \equiv 0$ on steady conduction). Taking $\tau(x) = G(1-x)$ ($b \equiv 0$) recovers the perturbation-energy balance
\[
D\langle\|\nabla n\|^2\rangle_T + \mu\langle\|\zeta\|^2\rangle_T + \alpha\langle\|w\|^2\rangle_T = G\Gamma_T + \frac{E(0) - E(T)}{T}, \qquad E(t) := \frac{1}{2}\|n\|^2 + \frac{1}{2}\|\nabla\phi\|^2,
\]
and hence $D\langle\|\nabla n\|^2\rangle_T \le G\Gamma_T + E(0)/T$. In particular, $\liminf_{T\to\infty}\Nu_T\ge1$.

\item \emph{PV equation and wall-clipped $L^2$ PV ceilings.} Subtracting the density equation from the vorticity equation in~\eqref{eq:mhw} cancels $\alpha P_\perp(\phi - n)$ identically:
\begin{equation}
\label{eq:pv}
\partial_t q + J(\phi, q) = \mu\Delta q + (\mu - D)\Delta n.
\end{equation}
When $\mu = D = \nu$, the interval $[-G, 0]$ is pointwise invariant whenever $q(\cdot, 0) \in [-G, 0]$. For arbitrary compatible initial data, writing $r_+ := (q)_+$ and $r_- := (-G - q)_+$ ($r_\pm|_{x=0,1} = 0$), overshoots decay exponentially as $\|r_\pm(t)\|_2 \le e^{-\nu\pi^2 t}\|r_\pm(0)\|_2$, and for any bounded radial weight $p$ positive almost everywhere with $\int_0^1 p(x)\,dx = 1$,
\begin{equation}
\label{eq:pv_equal}
\langle p(x)\tilde{q}^2\rangle_T \le \frac{G^2}{4} + O(1/T) \qquad \text{and} \qquad Q_T := \langle\|\tilde{q}\|^2\rangle_T \le \frac{G^2}{4} + O(1/T).
\end{equation}
When $\mu \neq D > 0$, testing~\eqref{eq:pv} with $r_+ - r_-$ and applying the non-zonal Poincar\'e inequality after projection ($\kappa_0 := \sqrt{\pi^2 + (2\pi/L_y)^2}$) gives
\begin{equation}
\label{eq:pv_unequal}
Q_T^{1/2} = \langle\|\tilde{q}\|^2\rangle_T^{1/2} \le \frac{G}{2} + d\sqrt{\frac{G\Gamma_T + E(0)/T}{D}} + o(1), \qquad d := \frac{|\mu - D|}{\kappa_0 \mu}.
\end{equation}

\item \emph{Lifted PV balance ($\mu = D = \nu$).} For any $\sigma \in H^1(0,1)$ with $\sigma(0) = -G$, $\sigma(1) = 0$, $b_q(x) := \sigma(x) + G(1-x)$, and $\vartheta := q - \sigma = \hat{q} - b_q$ ($\vartheta|_{x=0,1} = 0$, $\tilde{\vartheta} = \tilde{q}$),
\begin{equation}
\label{eq:lifted_pv}
\nu\langle\|\nabla\vartheta\|^2\rangle_T + 2\langle\sigma' u_x \vartheta\rangle_T = \nu\|\sigma'\|_2^2 - \nu G^2 - G\Gamma_T + \frac{F_q(T) - F_q(0)}{T},
\end{equation}
where $F_q(t) := \|b_q\|^2 - \frac{1}{2}\|\vartheta(t) - b_q\|^2 \le \|b_q\|^2$ unconditionally.

\item \emph{Stress-free vorticity enstrophy balance (all $\mu, D > 0$).} Testing the vorticity equation of~\eqref{eq:mhw} with $\zeta$ yields
\begin{equation}
\label{eq:enstrophy}
\frac{1}{2}\frac{d}{dt}\|\zeta\|^2 + \mu\|\nabla\zeta\|^2 + \alpha\|\nabla\tilde{\phi}\|^2 + \alpha\langle\tilde{n}, \tilde{\zeta}\rangle = 0.
\end{equation}
For $\alpha > 0$, substituting $\tilde{n} = \tilde{\zeta} - \tilde{q}$ yields $Z_T := \langle\|\tilde{\zeta}\|^2\rangle_T \le Q_T + o(1)$ and $\mu P_T := \mu\langle\|\nabla\zeta\|^2\rangle_T \le \frac{\alpha}{4}Q_T + o(1)$ for all $\mu, D > 0$. For $\alpha = 0$, \eqref{eq:enstrophy} gives $\|\zeta(t)\|_2 \le e^{-\mu\pi^2 t}\|\zeta(0)\|_2 \to 0$.

\item \emph{Pointwise-in-time signed skew-adjoint flux identity.} Because $1 - \Delta$ is self-adjoint positive definite on $H^2 \cap H^1_0$ and $\tilde{q} = -(1 - \Delta)\tilde{\phi} - w$ gives $\partial_y\tilde{\phi} = -\mathcal{K}\tilde{q} - \mathcal{K}w$ with $\langle\tilde{\phi}, \partial_y\tilde{\phi}\rangle = \langle w, \mathcal{K}w\rangle = 0$,
\begin{equation}
\label{eq:skew_flux}
\Gamma(t) = -\langle w, \partial_y\tilde{\phi}\rangle = \langle w, \mathcal{K}\tilde{q}\rangle = -\langle\tilde{q}, \mathcal{K}w\rangle, \qquad \mathcal{K} := \partial_y(1 - \Delta)^{-1},
\end{equation}
where $\mathcal K$ is skew-adjoint with symbol $ik/(1+s_j(k))$ and $s_j(k)=j^2\pi^2+k^2$.
\end{enumerate}
\end{lemma}

The flux pairing in~\eqref{eq:skew_flux} can be written using the adiabatic and nonadiabatic potentials $a,b$ of Stoltzfus-Dueck, Scott and Krommes~\cite{StoltzfusDueckScottKrommes2013}. On a non-zonal mode with $s=s_j(k)$, their variables satisfy $(1+s)a=-\tilde q$ and $(1+s)b=-w$. For equal diffusivities their energy split gives the diffusive part of~\eqref{eq:orth_diag}.

For stress-free walls we use Lemma~\ref{lem:identities} on $[0,T]$ and take upper limits along a sequence $T_m\to\infty$ realizing $\limsup_{T\to\infty}\Gamma_T$. Appendix~\ref{app:A7} derives the balance needed for no-slip walls.

\section{Nonlinear stability of conduction}
\label{sec:dome}

Simulations of periodic mHW show a transition between turbulence and zonal flows~\cite{NumataBallDewar2007} and hysteresis across that transition~\cite{GuillonGurcan2025}. Here we ask when every disturbance in the channel must decay to conduction. We derive the linear neutral curve for the present walls in Appendix~\ref{app:A2}. Below a second, sufficient threshold, a quadratic functional decreases along every nontrivial solution. The gap between the thresholds is the range in which these estimates leave subcritical motion possible.

For non-zonal real perturbations the sine--Fourier modes are
\[
 e_{j,k}(x,y)=\sqrt{2}\sin(j\pi x)e^{iky},\qquad j\in\mathbb N_{\ge1},\quad
 k\in(2\pi/L_y)(\mathbb Z\setminus\{0\}),\quad s_{j,k}=j^2\pi^2+k^2 .
\]
We also write $s_j(k)=s_{j,k}$, or simply $s$ when both indices are clear. Reality pairs the coefficients at $k$ and $-k$ by complex conjugation. In the modal infimum below, $k$ ranges over the positive admissible wavenumbers. In non-zonal quadratic sums each conjugate pair contributes twice the positive-mode contribution. For $\mu=D=\nu$ and $\alpha>0$, write $R=\alpha/\nu$. The neutral curve is
\begin{equation}
\label{eq:linear_neutral}
\frac{G_L(R)}{\sqrt{\alpha\nu}} = \inf_{j \ge 1,\; k > 0} \frac{\left(1 + s_{j,k} + \dfrac{2 s_{j,k}^2}{R}\right)\sqrt{1 + s_{j,k} + \dfrac{s_{j,k}^2}{R}}}{k}.
\end{equation}
On $L_y = 2\pi$: as $R \to \infty$, mode $(j,k) = (1,2)$ gives $G_L/\sqrt{\alpha\nu} \to (5 + \pi^2)^{3/2}/2 \approx 28.6694$ ($28.66943446\ldots$); as $R \to 0$, mode $(1,1)$ gives $G_L \sim 2(1 + \pi^2)^3\nu^2/\alpha \approx 2568.45\,\nu^2/\alpha$.

\begin{theorem}[Sufficient conditions for decay and limits of scalar weights]
\label{thm:dome}
Let $(\phi, \zeta, n)$ be any smooth, boundary-compatible global trajectory of~\eqref{eq:mhw}--\eqref{eq:bc} (proof in Appendix~\ref{app:A2}).
\begin{enumerate}
\item \emph{Large-$\alpha$ asymptotic coincidence ($\mu = D = \nu$).} For any $r \in (0, 1)$, consider the coupled energy--PV functional $V_r := \frac{1-r}{2}(\|n\|^2 + \|\nabla\phi\|^2) + \frac{r}{2}\|\hat{q}\|^2$. The energy dissipation admits the decomposition
\begin{equation}
\label{eq:orth_diag}
\nu s|n|^2 + \nu s^2|\phi|^2 + \alpha|w|^2 \equiv \frac{\nu s}{1+s}|\tilde{q}|^2 + \left(\alpha + \frac{\nu s^2}{1+s}\right)|w|^2
\end{equation}
on every non-zonal mode $(j,k)$. For $V_r$ the dissipation is $(1-r)$ times~\eqref{eq:orth_diag} plus $r\nu s|\tilde q|^2$. Whenever $G<G_{\mathrm{NL}}(R;r)$, each such solution converges exponentially to conduction and $\Nu_T\to1$. Here
\begin{equation}
\label{eq:gnl}
\frac{G_{\mathrm{NL}}(R; r)}{\sqrt{\alpha\nu}} := \inf_{j \ge 1,\; k > 0}\frac{(1+s)^{3/2}}{k}\sqrt{1 - \left(\frac{1 + (2r-1)s}{1+s}\right)^2}\sqrt{1 + \frac{s^2}{(1+s)R}}.
\end{equation}
Write $G_{\mathrm{NL}}(j,k;r)$ for the modal threshold before taking the infimum, including the factor $\sqrt{\alpha\nu}$. We may choose $r$ to improve the minimum. Two consequences at period $2\pi$ are especially useful.
\begin{itemize}
\item At $r_{*,2\pi}=(\pi^2+3)/[2(\pi^2+4)]$, the unique minimizing mode in the limit is $(1,2)$. For this weight $G_{\mathrm{NL}}(R;r_{*,2\pi})/G_L(R)\to1$ as $R\to\infty$.
\item With $r=6/13$, the threshold exceeds $32\sqrt{\alpha\nu}$ throughout $0<R\le50$. Thus conduction is stable along the ray $G=32\sqrt{\alpha\nu}$ in this range.

\end{itemize}

\item \emph{Small adiabaticity.} For arbitrary $\mu, D > 0$, the weighted energy functional $V_{\varepsilon, 1} = \frac{\varepsilon}{2}\|n\|^2 + \frac{1}{2}\|\nabla\phi\|^2$ ($\varepsilon > 0$) proves global exponential stability whenever
\[
\varepsilon^2 G^2 k^2 + \alpha^2(1 + \varepsilon)^2 < 4\varepsilon(Ds + \alpha)(\mu s^2 + \alpha) \qquad (\forall\, j \ge 1,\; k > 0).
\]
This criterion covers drives up to $D\mu/\alpha$ when $0<\alpha\le\sqrt{D\mu}$. At equal diffusivities and $L_y=2\pi$, the limiting conditions at $k=1,2$ prevent this scalar family from certifying a threshold higher than approximately $95.95\%$ of $G_L$ as $\alpha\to0$. Appendix~\ref{app:A2} gives the exact factor.
\end{enumerate}
\end{theorem}

\begin{remark}[Dependence on the poloidal period]
\label{rem:32ray_period}
\emph{Continuous-$k$ adiabatic optimality.} At $r_{*,\mathrm{cont}} := (3\pi^2 - 1)/[2(3\pi^2 + 1)] \approx 0.467330$ ($s_* = (3\pi^2 + 1)/2$), the factorization in Appendix~\ref{app:A2} establishes optimality of the $R\to\infty$ limit of~\eqref{eq:gnl} over all continuous $k > 0$.

\emph{Tied modes at large $R$.} For each integer $m \ge 1$, there exists a tie period $L_y = 2\pi/h$ where adjacent wavenumbers $mh$ and $(m+1)h$ share the limiting linear minimum (for $m=1$: $h^2 = (1+\pi^2)(4^{1/3}-1)/(4 - 4^{1/3})$). Because no single scalar $r$ can match two distinct $s_1 \neq s_2$, continuity and compactness imply $\sup_r \lim_{R\to\infty} G_{\mathrm{NL}}(R; r)/G_L(R) < 1$ across an open neighborhood of periods around every tie, including periods with a unique linear minimizer.

The $0 < R \le 50$ certificate in Theorem~\ref{thm:dome}(1) relies on integer poloidal wavenumbers ($L_y = 2\pi$). At non-$2\pi$ periods admitting non-integer wavenumbers such as $L_y = 10\pi/11$ ($k = 11/5$), \eqref{eq:gnl} evaluates at $R = 50$ and $r = 6/13$ to $G_{\mathrm{NL}}/\sqrt{\alpha\nu} \le 31.962761 < 32$ (and optimizing $r$ at that mode gives $31.963881 < 32$). At this period the $V_r$ argument cannot establish the stated threshold. The small-$\alpha$ obstruction in Theorem~\ref{thm:dome}(2) likewise concerns the chosen family of functionals. Open Question~\ref{q:small_alpha} asks about the actual nonlinear threshold for $L_y=2\pi$.

For the solid curve in Figure~\ref{fig:before_after}(a), we use $R_i=0.055(190000/0.055)^{i/149}$ for $i=0,\ldots,149$. At each $R_i$ we take the larger of~\eqref{eq:gnl} at $r=0.465$ and the best admissible threshold in part~(2) for $\varepsilon=10^{m/20}$, $m=-121,\ldots,0$. We minimize over modes before maximizing over weights. Other weights may improve the bounds. The limit $G_{\mathrm{NL}}/G_L\to1$ uses the separate matching weight $r_{*,2\pi}$ in part~(1).
\end{remark}

\section{Analytical transport bounds}
\label{sec:envelope}

The common starting point is that radial motion vanishes at the walls. A background profile can therefore concentrate the entire density drop where the radial velocity is small. Narrowing these layers reduces the convective term but increases the diffusive cost. The useful width depends on which estimate controls the velocity.

For equal diffusivities, the maximum principle controls the non-zonal PV variance. We first use that variance directly in the flux identity (Theorems~\ref{thm:skewpv} and~\ref{thm:kinpv}). A wall-layer argument then gives a bound uniform in $\alpha$ (Theorem~\ref{thm:wirtinger}). Retaining the enstrophy dissipation sharpens the estimate on velocity near a wall and gives the square-root upper bound at fixed $R$ (Theorem~\ref{thm:wd_mhw}).

For unequal diffusivities, the PV equation contains a source proportional to $\mu-D$. Theorem~\ref{thm:unequal_basic} gives a bound valid even at no-slip walls. At stress-free walls we put the background profile in the density equation and use the PV equation only to control the overshoots. This leads to the two-thirds power in Theorem~\ref{thm:unequal_wallstrain} without any smallness assumption. Table~\ref{tab:regime_map} compares the estimates. The proofs are in Appendix~\ref{app:proofs}, and numerical upper bounds marked $\le$ are rounded outwards.

\begin{table}[!ht]
\centering
\caption{Selected analytical transport bounds from Theorems~\ref{thm:skewpv}--\ref{thm:unequal_wallstrain}.}
\label{tab:regime_map}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}p{0.27\textwidth} >{\raggedright\arraybackslash}p{0.17\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
\textbf{Theorem} & \textbf{Upper Bound on $\limsup\Nu_T$} & \textbf{Diffusivity / Walls} & \textbf{Period and scaling} \\
\midrule
Theorem~\ref{thm:skewpv} (Skew-PV) &
$1 + f\,G^2 B(\alpha,\nu)/(4\nu)$ ($f = \frac{17}{20}$ analytic; $\frac{8283}{10000}$ rational) &
$\mu = D = \nu$, stress-free &
At $L_y=2\pi$ the bound on $\Nu-1$ is $O(G^2/(\alpha\nu))$. \\
Theorem~\ref{thm:kinpv} (Kinetic-PV) &
$1 + \frac{\alpha G}{8\nu}\max_{t\ge 0}\frac{\sqrt{t}}{m(t)}$. Factors $\frac{17}{20}$ and $\frac{8283}{10000}$ apply to the viscosity-only bound. &
$\mu = D = \nu$, stress-free &
At every period the bound on $\Nu-1$ is $O(\alpha G/\nu^2)$. \\
Theorem~\ref{thm:wirtinger} (Wirtinger) &
$\max\!\big(1, \frac{3}{4\pi^{4/3}}(G/\nu)^{2/3}\big)$ &
$\mu = D = \nu$, stress-free &
All $\alpha, L_y > 0$; $\alpha$-uniform intermediate-drive cap. \\
Theorem~\ref{thm:wd_mhw}, \eqref{eq:wd_mhw} (Wall strain) &
$\max\!\big(1, C_D R^{1/8}(G/\nu)^{1/2}\big)$ ($C_D \approx 0.213964$) &
$\mu = D = \nu$, stress-free &
All $\alpha,L_y>0$. At fixed $R$ the high-drive bound grows as $(G/\nu)^{1/2}$. \\
Theorem~\ref{thm:unequal_basic} (Unequal I) &
(1) $\max\!\big(1, \frac{G}{2\pi^2\sqrt{D\mu}}\big)$; (2) $1 + \frac{C_{\mathcal{K}}^2 G^2}{4\alpha D(1-\eta_{\mathrm{sharp}})^2}$ &
$\mu\ne D$. (1) Stress-free or no-slip. (2) Stress-free. &
All periods. (1) Uniform for $\alpha\ge0$. (2) Perturbative bound for $\alpha>0$ and $\eta_{\mathrm{sharp}}<1$. \\
Theorem~\ref{thm:unequal_wallstrain} (Unequal II) &
Wall-strain bound~\eqref{eq:thm7_nu}, with the smaller of the two diffusivity-mismatch corrections &
Arbitrary $\mu \neq D > 0$, stress-free &
All $\alpha,L_y>0$. No $\eta<1$ condition. The correction is linear in $|\mu-D|$ near equality, retaining $C_D$. \\
\bottomrule
\end{tabular}
\end{table}

The skew-adjoint flux identity pairs $\tilde q$ with the resistive mismatch $w$. In the dissipation variables of~\eqref{eq:orth_diag}, Cauchy--Schwarz separates the cost of $w$ from a variance of $\tilde q$. The freedom to weight that variance in~\eqref{eq:pv_equal} lets us reduce the contribution of the lowest radial modes.

\begin{theorem}[Weighted PV bound at $L_y=2\pi$]
\label{thm:skewpv}
Let $\mu = D = \nu$ and $L_y = 2\pi$. Define $H_j(k) := \alpha + \nu s_j(k)^2/(1 + s_j(k))$, $d_j(k) := k^2/[(1 + s_j(k))^2 H_j(k)]$, and $B(\alpha,\nu) := \max_{k \in \mathbb{Z}_{\ge 1}} d_1(k)$. Then the ratios $d_j(k)/B(\alpha,\nu)$ satisfy the $(\alpha,\nu,k)$-uniform diagonal envelope
\begin{equation}
\label{eq:Dj_env}
\frac{d_1(k)}{B(\alpha,\nu)} \le D_1 := 1, \qquad \frac{d_j(k)}{B(\alpha,\nu)} \le D_j := \frac{51}{5(1 + 9j^2)} \qquad (\forall\, j \ge 2,\; k \in \mathbb N_{\ge1},\; \alpha > 0,\; \nu > 0).
\end{equation}
Take $p\in L^\infty(0,1)$, positive almost everywhere with
$\int_0^1p=1$. We identify weights equal almost everywhere.
Let $\mathbf{M}_p$ denote multiplication by $p$ in the orthonormal Dirichlet sine basis. Any rational factor $f \in (0, 1)$ satisfying $f\mathbf{M}_p - \diag(D_j) \succeq 0$ proves, for every $\alpha > 0$ and $\nu > 0$,
\begin{equation}
\label{eq:skewpv_bound}
\limsup_{T\to\infty}\Gamma_T \le f\cdot\frac{G^3 B(\alpha,\nu)}{4} \le f\cdot\frac{G^3}{16(1 + \pi^2)\alpha}, \qquad \limsup_{T\to\infty}(\Nu_T - 1) \le f\cdot\frac{G^2 B(\alpha,\nu)}{4\nu}.
\end{equation}
In particular:
\begin{enumerate}
\item \emph{One cosine ($f=17/20$).} For $p=1-\frac23\cos(2\pi x)$, $\min p=1/3$. Three rational inequalities prove~\eqref{eq:skewpv_bound}, reducing the unweighted bounds on convective flux and $\Nu-1$ by $15\%$.
\item \emph{Computer-assisted exact rational $8$-cosine factor ($f = 8283/10000 = 0.8283$).} With the eighth Fourier partial sum of $(\pi/2)\sin(\pi x)$,
\begin{equation}
\label{eq:p8}
p(x) = 1 - \sum_{r=1}^{8}\frac{2}{4r^2 - 1}\cos(2r\pi x) \qquad \left(\int_0^1 p(x)\,dx = 1,\;\; \min_{x\in[0,1]} p(x) = \frac{1}{17}\right),
\end{equation}
the two $20\times20$ rational blocks and the remaining tail are strictly positive after the split at $J=40$ in Appendix~\ref{app:A3}. For every $\alpha,\nu>0$ the bounds on convective flux and $\Nu-1$ are $17.17\%$ below the unweighted bounds and about $2.55\%$ below the one-cosine bounds.
\end{enumerate}
\end{theorem}

\begin{remark}[Verification and scope of the weighted bound]
\label{rem:thm2}
Appendix~\ref{app:verify} describes two exact rational checks using different eliminations. Since $D_1=1$, the operator inequality requires
$f\int p|v|^2\ge|\langle \sqrt{2}\sin(\pi x),v\rangle|^2$.
Taking $v=1$ by density of finite sine sums gives $f\ge8/\pi^2$.
The factor $0.8283$ certifies feasibility for the diagonal envelope. We do not optimize directly against the full ratios $d_j(k)/B(\alpha,\nu)$.
For fixed $\alpha,\nu>0$, at $k_1=2\pi/L_y\to\infty$
each fixed $j$ has $d_j(k_1)\sim1/(\nu k_1^4)$.
Thus the low radial costs coalesce. The discrete normalization
and its improvement factor require a check at the specified period.

At $L_y=2\pi$ it suffices to compare $d_1(k)$ for $k=1,2,3,4$ to evaluate $B$. For $k\ge4$ the factor $k^2/(1+\pi^2+k^2)^2$ decreases while $H_1(k)$ increases. Table~\ref{tab:five_fixtures} gives the resulting bounds for B1--B4 at $\nu=10^{-3}$.
\end{remark}

Combining kinetic energy with the PV variance bound gives another estimate. Using the same PV spectrum in both factors of Cauchy--Schwarz reduces the optimization to one variable.

\begin{theorem}[Kinetic-energy bound at arbitrary period]
\label{thm:kinpv}
Let $\mu = D = \nu$, write $M_{j,k} := \nu s_{j,k}^2 + \alpha(1 + s_{j,k})$ and $m(t) := \nu(\pi^2 + t)^2 + \alpha(1 + \pi^2 + t)$ ($t = k^2 \ge 0$). For every $\alpha, \nu, G, L_y > 0$,
\begin{equation}
\label{eq:kinpv}
\limsup_{T\to\infty}\Gamma_T \le \frac{\alpha G^2}{8}\max_{t \ge 0}\frac{\sqrt{t}}{m(t)} \le \min\!\left\{\frac{9\alpha G^2}{128\sqrt{3}\,\pi^3\nu},\;\; \frac{G^2}{16\sqrt{1 + \pi^2}}\right\},
\end{equation}
with unique maximizer $t_* = 2c_0/[c_1 + \sqrt{c_1^2 + 12\nu c_0}]$ ($c_0 = \nu\pi^4 + \alpha(1+\pi^2)$, $c_1 = 2\nu\pi^2 + \alpha$).

Take $p$ positive almost everywhere, bounded and of unit integral as in Theorem~\ref{thm:skewpv}. Give the kinetic-energy balance weight $c_\phi>0$ and the weighted PV estimate weight $\gamma\ge0$. The Schur complement in Appendix~\ref{app:A4} gives $\limsup\Gamma_T\le\gamma G^2/4$ whenever $\gamma\mathbf M_p\succeq\diag_{j\ge1}(e_j(k))$ for all admissible $k>0$, where $e_j(k)=(c_\phi^2\alpha^2+k^2)/(4c_\phi M_{j,k})$. The effect of radial weighting depends on the terms retained in $M_{j,k}$.
\begin{enumerate}
\item \emph{An obstruction in the viscosity-independent comparison.} For this comparison alone drop $\nu s_{j,k}^2$ in $M_{j,k}$, leaving $\alpha(1+s_{j,k})$. This changes the auxiliary estimate, while the transport problem retains positive viscosity. Set
$u=\sqrt{1+\pi^2}$ and $c_\phi=u/\alpha$.
For each fixed $j$, $e_j(k)\to 1/(4u)$ as $k\to\infty$.
Thus $\gamma\,\operatorname*{ess\,inf}p\ge 1/(4u)$.
Every weight differing from $1$ on a set of positive measure
strictly worsens the constant at this multiplier.
\item \emph{Exact $17/20$ radial-weight reduction (all $\alpha > 0$, $\nu > 0$, $L_y > 0$).} Choosing $c_\phi = \pi/(\sqrt{3}\alpha)$ and using $M_{j,k} > \nu s_{j,k}^2$ for all $\alpha > 0$ gives $e_1(k) \le e_1^* := 3\sqrt{3}\alpha/(32\pi^3\nu)$ and $e_j(k)/e_1^* \le 2/(3j^2 - 1) < 10/(1 + 9j^2) < D_j$ for all $j \ge 2$ and all continuous $k > 0$. Theorem~\ref{thm:skewpv}(1)'s three-inequality proof therefore transfers verbatim without any small-$\alpha$ or period restriction, proving
\begin{equation}
\label{eq:kinpv_1720}
\limsup_{T\to\infty}\Gamma_T \le \frac{17}{20}\cdot\frac{9\alpha G^2}{128\sqrt{3}\,\pi^3\nu} = \frac{153\alpha G^2}{2560\sqrt{3}\,\pi^3\nu} \qquad (\forall\,\alpha > 0,\; \nu > 0,\; L_y > 0).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Radial weights and period dependence]
\label{rem:thm3}
For $j\ge2$, Theorem~\ref{thm:kinpv}(2) gives $e_j(k)/e_1^*<D_j$ for every real $k>0$. Thus the eight-cosine certificate replaces $17/20$ by $8283/10000$ in~\eqref{eq:kinpv_1720} at every period. The normalization $B(\alpha,\nu)$ in Theorem~\ref{thm:skewpv} still requires $L_y=2\pi$.

For the viscosity-independent comparison let $u=\sqrt{1+\pi^2}$ and choose $L_y=\pi/u$, so $k_{\min}=2\pi/L_y=2u$. Replace the multiplier $u/\alpha$ of Theorem~\ref{thm:kinpv}(1) by $c_\phi=2u/\alpha$. Since $|k|\ge2u$ on non-zonal modes,
\[
 e_j(k)\le\frac{4u^2+k^2}{8u(u^2+k^2)}\le\frac1{5u}.
\]
The short period and the new multiplier allow $\gamma=1/(5u)<1/(4u)$ even with $p=1$. The obstruction at the original multiplier still holds.

Separately, for every period,~\eqref{eq:kinpv} gives $\Nu<33.5$ at $(G,\alpha,\nu)=(2,0.1,10^{-3})$.
\end{remark}

\begin{theorem}[A wall-layer estimate uniform in $\alpha$]
\label{thm:wirtinger}
For equal diffusivities $\mu = D = \nu$, and for every $\alpha > 0$, $\nu > 0$, $G > 0$, and $L_y > 0$,
\begin{equation}
\label{eq:wirtinger}
\limsup_{T\to\infty}\Nu_T \le \max\!\left(1,\; \frac{3}{4\pi^{4/3}}\left(\frac{G}{\nu}\right)^{2/3}\right) \qquad \left(\frac{3}{4\pi^{4/3}} \approx 0.163003\right).
\end{equation}
\end{theorem}

At $(G, \alpha, \nu) = (2, 0.1, 10^{-3})$, Theorem~\ref{thm:wirtinger} certifies $\Nu \le 25.875064$, independent of $\alpha$ and $L_y$. We now adapt the wall-strain method of Whitehead and Doering~\cite{WhiteheadDoering2011} to our enstrophy balance. This gives a square-root bound in the density drop at fixed $\alpha,\nu$.

\begin{theorem}[Wall strain at equal diffusivities]
\label{thm:wd_mhw}
Let $\mu = D = \nu$ and define the stress-free wall-strain sum $\Sigma_{\mathrm{str}}(k) := \sum_{n=1}^\infty \frac{k^2 (n\pi)^2}{((n\pi)^2 + k^2)^{5/2}}$. By Poisson summation and modified Bessel identities, $\Sigma_{\mathrm{str}}(k) < \frac{1}{3\pi}$ for every $k > 0$ with exact kinematic supremum $\sup_{k>0}\Sigma_{\mathrm{str}}(k) = \frac{1}{3\pi}$. Applying this estimate to the lifted PV balance~\eqref{eq:lifted_pv} gives, for every $\alpha > 0$, $\nu > 0$, $G > 0$, and $L_y > 0$,
\begin{equation}
\label{eq:wd_mhw}
\limsup_{T\to\infty}\Nu_T \le \max\!\left(1,\; C_D\left(\frac{\alpha}{\nu}\right)^{1/8}\left(\frac{G}{\nu}\right)^{1/2}\right), \qquad C_D := \frac{2}{3}(30\pi)^{-1/4} \approx 0.213964 < 0.214.
\end{equation}
Moreover, coupling enstrophy dissipation directly to the energy-balance flux bound yields
\begin{equation}
\label{eq:wd_coupled}
\limsup_{T\to\infty}\Gamma_T \le C_{\mathrm{cpl}}\,\nu^{2/5}\alpha^{1/15} G^{23/15}, \qquad C_{\mathrm{cpl}} := \left[\frac{2}{3}\cdot 2^{1/8}(15\pi)^{-1/4}\right]^{16/15} \approx 0.254747 < 0.25475.
\end{equation}
\end{theorem}

For the conduction branches of~\eqref{eq:wirtinger} and~\eqref{eq:wd_mhw} see Lemma~\ref{lem:energy_decay} and, for $R\le1$ in~\eqref{eq:wd_mhw}, Theorem~\ref{thm:dome}(2).

\begin{remark}[Sharpness of the velocity estimate]
\label{rem:thm5}
The sharp constant $1/(3\pi)$ in Theorem~\ref{thm:wd_mhw} concerns the kinematic sum. Optimality of $C_D$ for transport remains open. Put $U=C_D R^{1/8}\sqrt{G/\nu}$. Since $C_{\rm cpl}=(2^{3/8}C_D)^{16/15}$, dividing~\eqref{eq:wd_coupled} by $\nu G$ and adding one gives $\limsup_{T\to\infty}\Nu_T\le 1+U(64U/R)^{1/15}$. For $R=10^4$, $\nu=10^{-3}$ and $3.2\le G\le12$, we have $30<U<76$ by taking fourth powers and using $3<\pi<4$. Hence $64U/R<1/2<(29/30)^{15}$, so this bound lies strictly below $U$.

At $(G,\alpha,\nu,L_y)=(2,0.1,10^{-3},2\pi)$, \eqref{eq:wd_mhw} gives $\Nu\le17.015941$. The unweighted bounds from Theorem~\ref{thm:skewpv} are approximately $231.00$ for continuous wavenumbers with viscosity omitted from $H_j$ and $194.3200$ for integer wavenumbers with viscosity retained (maximum at $k=3$).
\end{remark}

When viscosity and diffusivity differ, the PV equation has a source. We first obtain a bound valid for either wall condition and then use the extra control of enstrophy at stress-free walls.

\begin{theorem}[Global and perturbative bounds at unequal diffusivities]
\label{thm:unequal_basic}
Let $\mu, D > 0$, $G > 0$, and $L_y > 0$.
\begin{enumerate}
\item \emph{Parameter-unrestricted global cap (both stress-free and no-slip walls).} Under either stress-free ($\phi = \Delta\phi = 0$) or no-slip ($\phi = \partial_x\phi = 0$) radial boundary conditions, and for every $\alpha \ge 0$,
\begin{equation}
\label{eq:unequal_global}
\limsup_{T\to\infty}\Nu_T \le \max\!\left(1,\; \frac{G}{2\pi^2\sqrt{D\mu}}\right).
\end{equation}
\item \emph{Perturbative bound (stress-free walls).} Define the all-period operator-norm upper bound
\begin{equation}
\label{eq:C_norm}
\|\mathcal{K}\|_{L^2\to L^2} \le C_{\mathcal{K}} := \frac{1}{2\sqrt{1+\pi^2}}, \qquad \kappa_0 := \sqrt{\pi^2 + (2\pi/L_y)^2}.
\end{equation}
For $\alpha > 0$, whenever the smallness parameter satisfies
\begin{equation}
\label{eq:unequal_pert}
\eta_{\mathrm{sharp}} := \frac{C_{\mathcal{K}}|\mu - D|G}{2\kappa_0\mu\sqrt{\alpha D}} < 1, \qquad \text{one has} \qquad \limsup_{T\to\infty}\Nu_T \le 1 + \frac{C_{\mathcal{K}}^2 G^2}{4\alpha D(1 - \eta_{\mathrm{sharp}})^2}.
\end{equation}
\end{enumerate}
\end{theorem}

On our unequal-diffusivity benchmark ($\mu = 10^{-3}$, $D = 1.1\times 10^{-3}$, $\alpha = 10$, $G = 3.2$, $L_y = 2\pi$), Theorem~\ref{thm:unequal_basic}(2) yields $\eta_{\mathrm{sharp}} \approx 0.0701746$ and certifies outward-rounded $\Nu \le 7.191142$. For stress-free walls, the kinetic--PV argument in Appendix~\ref{app:A7} also applies when $\eta_{\mathrm{kin}} := \frac{|\mu-D|}{\kappa_0\mu}\sqrt{K_{\mathrm{new}} G/D} < 1$ with $K_{\mathrm{new}} := \frac{\alpha}{2}\max_{t\ge 0}\sqrt{t}/[\mu(\pi^2+t)^2 + \alpha(1+\pi^2+t)]$, giving $\limsup\Nu_T \le 1 + K_{\mathrm{new}} G/[4D(1 - \eta_{\mathrm{kin}})^2]$.

To remove the smallness restriction we apply the wall-layer construction to the total density $N$. This avoids the source $(\mu-D)\Delta n$ in the wall balance. We use~\eqref{eq:pv_unequal} to control the PV overshoot, retaining the square root until the final estimate.

\begin{theorem}[Parameter-unrestricted wall-strain bound]
\label{thm:unequal_wallstrain}
Assume stress-free walls with fixed densities and $\mu,D,\alpha,G,L_y>0$. With $C_D$ as in~\eqref{eq:wd_mhw} and $d$ as in~\eqref{eq:pv_unequal}, put $R_\mu=\alpha/\mu$, $A=\tfrac23(2/5)^{1/4}$ and $C_{\neq}=[32/(1215\pi)]^{1/3}\approx0.203146<0.20315$. Without a smallness condition on $d$, we have
\begin{equation}
\label{eq:thm7_gamma}
\limsup_{T\to\infty}\Gamma_T \le a + \min\!\left\{b^{4/3},\;\; \frac{b^2}{2\sqrt{a}}\right\},
\end{equation}
where $a := C_D D^{1/2} R_\mu^{1/8} G^{3/2}$ and $b := A(3\pi)^{-1/4} D^{1/4} R_\mu^{1/8} d^{1/2} G^{5/4}$, and consequently
\begin{equation}
\label{eq:thm7_nu}
\limsup_{T\to\infty}\Nu_T \le 1 + C_D R_\mu^{1/8}\left(\frac{G}{D}\right)^{1/2} + \min\!\left\{C_{\neq} R_\mu^{1/6} d^{2/3}\left(\frac{G}{D}\right)^{2/3},\;\; \frac{A^2}{2\sqrt{3\pi C_D}} R_\mu^{3/16} d\left(\frac{G}{D}\right)^{3/4}\right\}.
\end{equation}
\end{theorem}

As $\mu\to D$ the correction in~\eqref{eq:thm7_nu} is linear in $|\mu-D|$. The square-root term approaches that in~\eqref{eq:wd_mhw}, while~\eqref{eq:thm7_nu} retains an additive one. For fixed positive $\alpha,\mu,D$ with $\mu\ne D$, the two-thirds power eventually improves on the linear growth in~\eqref{eq:unequal_global}. For large $\alpha/\mu$ at fixed drive, however,~\eqref{eq:unequal_global} can be smaller. On our unequal benchmark Theorem~\ref{thm:unequal_wallstrain} gives $\Nu\le44.180709$, whereas Theorem~\ref{thm:unequal_basic}(2) gives $\Nu\le7.191142$.
For stress-free walls one may take the minimum of the applicable
bounds from Theorems~\ref{thm:unequal_basic}
and~\ref{thm:unequal_wallstrain} and the kinetic--PV variant above.

\section{Optimized bounds and their certification}
\label{sec:sdp}

\subsection{A quadratic form for each poloidal mode}
\label{sec:sdp_formulation}

Each analytical estimate uses only part of the available information. We now choose the relative weights of the balances together with the radial profiles. A single set of coefficients must work for every mode. The optimization searches over finitely many constraints, while the proof includes every radial and poloidal frequency.

We use $\mu=D=\nu$ in this section. The numerical certificates use $L_y=2\pi$. For other periods the same construction uses the admissible positive wavenumbers $2\pi m/L_y$, $m=1,2,\ldots$. For a real field write
\begin{equation}
\label{eq:fourier_conv}
f(x,y,t) = \bar{f}(x,t) + \sum_{k \in \frac{2\pi}{L_y}\mathbb{Z}_{\ge 1}} 2\,\RePart\!\big(\hat{f}_k(x,t)\,e^{iky}\big) \qquad \big(\hat{f}_{-k} = \overline{\hat{f}_k}\big),
\end{equation}
where $\hat f_k$ is the ordinary two-sided Fourier coefficient at $+k$. The conjugate pair contributes $2\|\hat f_k\|_{L^2(0,1)}^2$ to the squared norm and $2\Gamma_k$ to the flux, with
\[
 \Gamma_k=\RePart\int_0^1 \overline{\hat\theta_k(x)}\,(-ik)\hat\phi_k(x)\,dx .
\]
Below, inner products on a single mode integrate over $x$ and are linear in the second argument. The zonal mode contributes no radial flux.

We assign nonnegative coefficients $a_E$ and $a_Ec_\phi$ to the lifted density and kinetic-energy balances, respectively. We add the lifted PV balance~\eqref{eq:lifted_pv} with weight $a_q\ge0$ and the enstrophy balance~\eqref{eq:enstrophy} with weight $c_\zeta\ge0$. The weighted variance bound~\eqref{eq:pv_equal} has multiplier $\gamma_{\max}\ge0$. Finally, $-\lambda$ multiplies the spatial identity $\Gamma(t)+\langle\tilde\theta\,\partial_y\tilde\phi\rangle=0$ at each time. This is equivalent to the skew formulation~\eqref{eq:skew_flux} because $\mathcal K_k(\mathbf S_k+I)=ikI$. We take the finite cosine expansions
\begin{equation}
\label{eq:profiles}
\begin{aligned}
\tau'(x) &= -G + \sum_{\ell=1}^{P_\tau} a_\ell\cos(\ell\pi x), \qquad \sigma'(x) = G + \sum_{\ell=1}^{P_\sigma} b_\ell\cos(\ell\pi x), \\
p(x) &= 1 + \sum_{\ell=1}^{P_p} p_\ell\cos(\ell\pi x) \ge p_{\min} > 0,
\end{aligned}
\end{equation}
with $D_{\mathrm{den}}=(a_E+a_q)G-\lambda>0$.

For clarity, fix $k>0$ and suppress its subscript on the fields. Here $\mathbf S_k$ denotes the matrix of $-\Delta$ on this mode, and $I$ is the identity. The vector $n=\hat\theta_k$ represents the non-zonal density and $q$ denotes the coefficient of $\tilde q$ at $k$. In the orthonormal sine basis, write $\mathbf S_k=\diag_{j\ge1}(j^2\pi^2+k^2)$ and let $\mathbf M_p$ denote multiplication by $p$. Then $\phi=-\mathbf S_k^{-1}(n+q)$. Write $U=a_E\tau'+\lambda/2$ and $V=a_q\sigma'$. The quadratic form in these coordinates is
\begin{equation}
\label{eq:B3}
\begin{aligned}
\mathcal{Q}_k(n, q) &= a_E\nu\langle n, \mathbf{S}_k n\rangle + a_E c_\phi\nu\|n + q\|^2 + a_q\nu\langle q, \mathbf{S}_k q\rangle + a_E\alpha\,\RePart\langle n - c_\phi\phi, n - \phi\rangle \\
&\quad + c_\zeta\Big[\nu\langle n + q, \mathbf{S}_k(n + q)\rangle + \alpha\langle n + q, \mathbf{S}_k^{-1}(n + q)\rangle + \alpha\,\RePart\langle n, n + q\rangle\Big] \\
&\quad + \gamma_{\max}\langle q, \mathbf{M}_p q\rangle + 2\,\RePart\langle U n + V q,\; i k\mathbf{S}_k^{-1}(n + q)\rangle.
\end{aligned}
\end{equation}
Since $\RePart\langle a,b\rangle=\RePart\langle b,a\rangle$ and
$u_x=-\partial_y\phi$ has coefficient $-ik\hat\phi_k$, the profile
terms $2\langle u_x(U\tilde\theta+V\tilde q)\rangle$ contribute
$2\RePart\langle Un+Vq,-ik\phi\rangle$ to each $\mathcal Q_k$.

These coordinates separate the density and PV diffusion terms. The first line contains their dissipation and the kinetic-energy terms. The second line comes from enstrophy. The last gives the weighted variance and the flux. Appendix~\ref{app:B1} gives the equivalent matrix in $(\theta,\phi)$ coordinates. In~\eqref{eq:master_ineq} we restore the subscripts and write $n_k=\hat\theta_k$ and $q_k=-\mathbf S_k\hat\phi_k-\hat\theta_k$.

Write $K=\|\nabla\phi\|^2/2$, $J_\zeta=\|\zeta\|^2/2$ and
$[B]_0^T=B(T)-B(0)$. Take the following linear combination,
with differential balances averaged over $[0,T]$,
\[
\begin{aligned}
 &a_E\,\eqref{eq:lifted_energy}
 +a_E(c_\phi-1)\,\eqref{eq:A1}
 +a_q\,\eqref{eq:lifted_pv}+c_\zeta\,\eqref{eq:enstrophy},\\
 &-\lambda(\Gamma_T-\langle\tilde\theta u_x\rangle_T)=0,
 \qquad
 \gamma_{\max}\langle p\tilde q^2\rangle_T
 \le\gamma_{\max}G^2/4+O(T^{-1}).
\end{aligned}
\]
The kinetic identity is an equality even when its multiplier is
negative. The net kinetic coefficient is $a_E c_\phi$ and the
resistive term from the first two balances is
$a_E\alpha\langle\tilde\theta-c_\phi\tilde\phi,
\tilde\theta-\tilde\phi\rangle_T$.
The two lifts give $(a_E+a_q)G$ in the flux coefficient and the constraint subtracts $\lambda$. Thus
\[
\begin{aligned}
 D_{\mathrm{den}}\Gamma_T+\langle\mathcal Z\rangle_T
   +2\sum_{k>0}\langle\mathcal Q_k\rangle_T
 &\le\nu a_E(\|\tau'\|_2^2-G^2)
       +\nu a_q(\|\sigma'\|_2^2-G^2)\\
 &\quad+\gamma_{\max}G^2/4+[B]_0^T/T+O(T^{-1}),\\
 B&=a_E[F-(c_\phi-1)K]+a_qF_q-c_\zeta J_\zeta,\\
 \mathcal Z&=\nu\big(a_E\|\partial_x\bar\theta\|^2
   +a_Ec_\phi\|\bar\zeta\|^2+a_q\|\partial_x\bar\vartheta\|^2
   +c_\zeta\|\partial_x\bar\zeta\|^2\big).
\end{aligned}
\]
In physical fields the non-zonal form is
\[
\begin{aligned}
2\sum_{k>0}\mathcal Q_k
 &= a_E\big(\nu\|\nabla\tilde\theta\|^2+
    c_\phi\nu\|\tilde\zeta\|^2+
    \alpha\langle\tilde\theta-c_\phi\tilde\phi,w\rangle\big)\\
 &\quad+a_q\nu\|\nabla\tilde q\|^2+
    \gamma_{\max}\langle p\tilde q^2\rangle\\
 &\quad+c_\zeta\big(\nu\|\nabla\tilde\zeta\|^2+
    \alpha\|\nabla\tilde\phi\|^2+
    \alpha\langle\tilde\theta,\tilde\zeta\rangle\big)\\
 &\quad+2\langle u_x[(a_E\tau'+\lambda/2)\tilde\theta
                +a_q\sigma'\tilde q]\rangle .
\end{aligned}
\]
Its modal blocks are given in~\eqref{eq:B2}.
The radial velocity has zero zonal mean, and each positive
wavenumber contributes twice by reality. Lemma~\ref{lem:identities}
bounds $B$ for fixed profiles, so the endpoint difference divided
by $T$ is $O(T^{-1})$. Drop $\mathcal Z\ge0$, divide by $\nu G$
and add $D_{\mathrm{den}}$ to obtain
\begin{equation}
\label{eq:master_ineq}
D_{\mathrm{den}}\,\Nu_T \le \frac{a_E\|\tau'\|_2^2 + a_q\|\sigma'\|_2^2 - \lambda G + \dfrac{\gamma_{\max} G^2}{4\nu}}{G} - \frac{1}{\nu G}\sum_{k>0} 2\,\langle\mathcal{Q}_k(n_k,q_k)\rangle_T + o(1).
\end{equation}
If $\mathcal Q_k$ is nonnegative for all admissible $k>0$, the first term on the right divided by $D_{\mathrm{den}}$ bounds $\limsup_{T\to\infty}\Nu_T$. Appendix~\ref{app:modal} shows how a finite collection of matrix tests and analytical estimates for the remaining modes establish this positivity.

\subsubsection*{Searching for coefficients}

For fixed $c_\phi\ge0$ we normalize $D_{\mathrm{den}}=1$ by positive homogeneity, so $\lambda=(a_E+a_q)G-1$. The Charnes--Cooper transformation~\cite{CharnesCooper1962} and the scaled coefficients
\[
 a^{\mathrm{sc}}_\ell=a_Ea_\ell,\qquad
 b^{\mathrm{sc}}_\ell=a_qb_\ell,\qquad
 p^{\mathrm{sc}}_0=\gamma_{\max},\qquad
 p^{\mathrm{sc}}_\ell=\gamma_{\max}p_\ell
\]
make the matrix of the quadratic form affine in the variables of the search. Write $H_k^{(J)}$ for its truncation to the first $J$ radial modes in $(n,q)$ coordinates. The constant terms in the numerator of~\eqref{eq:master_ineq} satisfy $(a_E+a_q)G^2-\lambda G=GD_{\mathrm{den}}$. Each nonconstant cosine has squared norm $1/2$, giving the convex objective
\begin{equation}
\label{eq:perspective_sdp}
\min_{a_E, a_q, c_\zeta, a^{\mathrm{sc}}, b^{\mathrm{sc}}, p^{\mathrm{sc}}_0, p^{\mathrm{sc}}} \;\; 1 + \frac{\|a^{\mathrm{sc}}\|_2^2}{2 G\,a_E} + \frac{\|b^{\mathrm{sc}}\|_2^2}{2 G\,a_q} + \frac{G}{4\nu}\,p^{\mathrm{sc}}_0,
\end{equation}
subject to $H_k^{(J)} \succeq \delta_{\mathrm{slack}} I$ and the scaled PV-weight positivity constraint
\begin{equation}
\label{eq:scaled_pos}
p^{\mathrm{sc}}(x) := p^{\mathrm{sc}}_0 + \sum_{\ell=1}^{P_p}p^{\mathrm{sc}}_\ell\cos(\ell\pi x) \ge p_{\min}p^{\mathrm{sc}}_0 \qquad (\forall\, x \in [0, 1],\;\; p_{\min} > 0).
\end{equation}
Here $\delta_{\mathrm{slack}}$ is a prescribed matrix margin in the finite search. At zero weight the corresponding quotient is defined to be zero when its numerator vanishes, and $+\infty$ otherwise. If $a_E=0$ then $a^{\mathrm{sc}}=0$, and if $a_q=0$ then $b^{\mathrm{sc}}=0$. If $p^{\mathrm{sc}}_0=0$ all the $p^{\mathrm{sc}}_\ell$ vanish and we may use $p=1$, as in Theorem~\ref{thm:onset}.

In the finite candidate search we imposed the sufficient convex
condition $\sum_{\ell\ge1}|p^{\mathrm{sc}}_\ell|\le0.95p^{\mathrm{sc}}_0$,
which gives $p^{\mathrm{sc}}(x)\ge0.05p^{\mathrm{sc}}_0$ on the entire interval
by $|\cos(\ell\pi x)|\le1$. The implemented variables differ by
a common positive scale. After rationalization each exported
unit-mean profile was checked afresh in exact rational arithmetic
using $1-\sum_{\ell\ge1}|p_\ell|\ge p_{\min}>0$.
The archived B1--B4 profiles pass this test and the two B5
profiles used for the stated ceiling have $p\equiv1$.
The interval matrix and tail checks then use these certified floors.

For the cases in Table~\ref{tab:five_fixtures} we used $D_{\mathrm{den}}=G$ and
diagonally scaled $(n,q)$ blocks, split by radial parity.
The initial constraints at $k=1,\ldots,4$ used radial indices
through 20 with requested margin $2\times10^{-4}$ for B1 and B3,
and through 8 with margin $2\times10^{-5}$ for B2 and the
precursor of B4. We screened both parities through $j=36$ at
$k=1,\ldots,18,22,26,32,40,48,64,80$ and used eigenvector cuts
below half the requested margin. We adjusted the B4 profile by
adding $10^{-3}$ to the constant coefficient of the scaled PV
weight. These margins are targets for the finite search
only. For the rationalized profiles, interval arithmetic and analytical tail estimates establish nonnegativity of each modal quadratic form.

We used Clarabel through CVXPY for B1--B4. In the rationalized profiles only even cosine harmonics occur. The maximal retained indices are $P_\tau=P_\sigma=8$, with $P_p=2$ for B1, B2 and B4 and $P_p=8$ for B3. In the archive normalization $D_{\mathrm{den}}=G$, B5 uses a structured PV and enstrophy profile with $P_\sigma=16$, $a_E=0$, $a_q=1$, $c_\zeta=1/2$, $p=1$ and $\lambda=0$.

To verify each proposed bound we use 192-bit outward-rounded Arb arithmetic~\cite{Johansson2017}. We check the finite blocks by $LDL^T$ factorization after accounting for the analytical tails in Appendix~\ref{app:tails}. The radial and poloidal cutoffs $(J,K)$ are $(32,64)$ for B1--B4. For B5 we check $(64,64)$ and use a separate elimination at $(64,36)$. The two tests share arithmetic and input routines. Positive homogeneity permits the normalization $D_{\mathrm{den}}=G$ for the rational certificates. For B1 this convention uses the rational drive before transfer.

\subsection{Five certified bounds}
\label{sec:five_fixtures}

At B2 we reduce the analytical ceiling from $5.825187$ to $1.354599$. Table~\ref{tab:five_fixtures} gives all five improvements. Appendix~\ref{app:verify} identifies the profiles and checks. The earlier B5 profile gave $9.854193$ with $c_\phi=1$ and $a_E>0$.

\begin{table}[!p]
\centering
\caption{Transport at $\nu=D=\mu=10^{-3}$ and $L_y=2\pi$. We divide the certified bound by the unrounded mean (seed \texttt{50701}, spectral then FD), subtracting one from both for excess. Tables~\ref{tab:primary_dns} and~\ref{tab:other_windows} give sampling half-widths for B2 and B1. Both B2 seeds fail solver agreement. B3--B5 are exploratory. The ratios describe finite windows alone.}
\label{tab:five_fixtures}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
& & & \multicolumn{2}{c}{Upper bound on $\Nu$} & \multicolumn{1}{c}{DNS means} & \multicolumn{2}{c}{Ratios}\\
\cmidrule(lr){4-5}\cmidrule(lr){7-8}
Case & $G$ & $\alpha$ & Analytical & Certified & $\Nu$ & Total & Excess \\
\midrule
B1 & $\sqrt{512/5}$ & 100 & 5.832968 & \textbf{1.441141} & 1.04854, 1.04823 & 1.37, 1.37 & 9.09, 9.15 \\

B2 & 3.2 & 10 & 5.825187 & \textbf{1.354599} & 1.06207, 1.06174 & 1.28, 1.28 & 5.71, 5.74 \\

B3 & 10 & 10 & 48.120966 & \textbf{16.847573} & 6.485, 6.519 & 2.60, 2.58 & 2.89, 2.87 \\

B4 & 2 & 1 & 19.549753 & \textbf{5.378240} & 3.2107, 3.2106 & 1.68, 1.68 & 1.98, 1.98 \\

B5 & 2 & 0.1 & 17.015941 & \textbf{8.253536} & 5.083, 5.071 & 1.62, 1.63 & 1.78, 1.78 \\
\bottomrule
\end{tabular*}

\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrrrrrr@{}}
\toprule
 & & & & \multicolumn{4}{c}{Weights divided by $D_{\mathrm{den}}$} &\\
\cmidrule(lr){5-8}
Case & Window & Gain & $D_{\mathrm{den}}$ & $a_E$ & $a_q$ & $c_\zeta$ & $\gamma_{\max}$ & $p_{\min}$ \\
\midrule
B1 & $[6144,12288]$ & $4.05$ & $253/25$ & $0.674$ & $0.498$ & $3.23\!\times\!10^{-4}$ & $2.78\!\times\!10^{-9}$ & $689/703$\\
B2 & $[8192,16384]$ & $4.30$ & $16/5$ & $2.074$ & $1.662$ & $0$ & $1.26\!\times\!10^{-9}$ & $10/101$\\
B3 & $[1024,2048]$ & $2.86$ & $10$ & $0.110$ & $6.74\!\times\!10^{-3}$ & $2.62\!\times\!10^{-3}$ & $5.59\!\times\!10^{-3}$ & $0.050$\\
B4 & $[4096,8192]$ & $3.63$ & $2$ & $0.936$ & $0.646$ & $0.0606$ & $2.35\!\times\!10^{-3}$ & $0.252$\\
B5 & $[4096,8192]$ & $2.06$ & $2$ & $0$ & $0.500$ & $0.250$ & $3.213\!\times\!10^{-3}$ & $1$\\
\bottomrule
\end{tabular*}

\smallskip
\begin{minipage}{\linewidth}\footnotesize
Gain is the analytical bound (Theorem~\ref{thm:skewpv} for B1--B4, \eqref{eq:wd_mhw} for B5) divided by the certified bound. The decimal weights are rounded. B1 uses $G_*=253/25$ before transfer. B1--B4 use $c_\phi=1$. Both B5 profiles giving $8.253536$ have $a_E=c_\phi=0$, so the kinetic term vanishes. The certificate for case B$i$ is denoted by $\mathcal C_i$ in Table~\ref{tab:replay}.
\end{minipage}
\par\medskip\normalsize

\centering
\includegraphics[width=\textwidth]{figs_r13/fig2_five_fixtures.pdf}
\captionof{figure}{\textbf{Total transport and convective excess.} Ratios use spectral means (circles) or, in the inset, FD means (squares) for seed \texttt{50701}. Red excludes long-time means above the bounds and, in (a), below one by Lemma~\ref{lem:identities}(1). B2 fails solver agreement. B3--B5 lack enough blocks for sampling intervals. At B3 the FD wall discrepancy is about $4.47\%$ of the volume flux. The flux error is unknown.}
\label{fig:five_fixtures}
\end{table}

Figure~\ref{fig:five_fixtures} compares the bounds with finite-window spectral and finite-difference (FD) means. Only B1 and B2 meet the sampling minimum, and both B2 seeds fail the solver agreement test (Section~\ref{sec:dns_verdict}). The ratios describe these runs alone. Two features of the certificates are worth noting.
\begin{enumerate}
\item \emph{Transfer for B1.} We certify $\mathcal C_1$ at $G_*=253/25$ and set $t=\sqrt{512/5}/G_*<1$. Scaling $(\tau',\sigma',\lambda)$ by $t$ gives a convex combination of each Hermitian matrix and its entrywise conjugate, with weights $(1\pm t)/2$. Both the numerator and $G D_{\mathrm{den}}$ scale by $t^2$, preserving $\Nu\le1.441141$ (Appendix~\ref{app:conjugate}).
\item \emph{Combining the balances.} Table~\ref{tab:five_fixtures} gives feasible weights. At B1 and B2 the two largest listed multipliers are those of energy and PV. At B4 the density, kinetic, PV, enstrophy and weighted variance coefficients in~\eqref{eq:B3} are all positive. Both B5 tests in Appendix~\ref{app:tails} give $16507070211357/2000000000000\le8.253536$.
\end{enumerate}

\FloatBarrier
\subsection{Bounds near onset and across a range of drives}
\label{sec:onset_interp}

Figure~\ref{fig:continuous_drive} distinguishes two ways to bound transport as the drive increases. Theorem~\ref{thm:onset} gives a local upper curve just above the energy threshold $G_E(r)$ for any fixed admissible parameters. Corollary~\ref{cor:interp} instead uses the certificate $\mathcal{C}_2$ at $(G_1,\alpha)=(3.2,10)$ to bound transport over the whole interval $0<G\le3.2$ at the parameters of benchmark B2.

\begin{theorem}[A local upper bound above the energy threshold]
\label{thm:onset}
Fix $\alpha > 0$, $\nu = \mu = D > 0$, $L_y > 0$, and any coupled Energy--PV weight $r \in (0, 1)$ ($a_E^0 = 1-r$, $a_q^0 = r$, $c_\phi = 1$) with Theorem~\ref{thm:dome} stability threshold $G_E(r) := G_{\mathrm{NL}}(R; r)$. Appendix~\ref{app:A9} specifies positive constants $\Delta_0,K_8$ depending on $r,\alpha,\nu,L_y$, using compactness for the intermediate spectral gap. Put $G=G_E(r)+\Delta G$ with $0<\Delta G\le\Delta_0$. In~\eqref{eq:master_ineq} choose $c_\zeta=\gamma_{\max}=0$, $a_E=(1-r)/\Delta G$, $a_q=r/\Delta G$, $\lambda=G/\Delta G-1$ and the profiles
\begin{equation}
\label{eq:thm8_profiles}
\tau'(x) = -G - \eta\cos(2\pi x), \qquad \sigma'(x) = G + \eta\cos(2\pi x), \qquad \eta := \frac{1 - \sqrt{1 - 8 K_8\Delta G}}{2 K_8}.
\end{equation}
Then $\mathcal Q_k\succeq0$ for every $k\in(2\pi/L_y)\mathbb Z_{\ge1}$ on finite sine sums, including at wavenumber ties. Positivity extends by density to the stress-free form domain $\theta_k\in H^1_0(0,1)$, $\phi_k\in H^3(0,1)\cap H^1_0(0,1)$ with $\phi_k''(0)=\phi_k''(1)=0$. Consequently,
\begin{equation}
\label{eq:thm8_bound}
\limsup_{T\to\infty}\Nu_T \le 1 + \frac{\eta^2}{2 G\,\Delta G} = 1 + 2\left(\frac{G - G_E(r)}{G}\right) + \frac{8 K_8}{G}\big(G - G_E(r)\big)^2 + O\!\left(\big(G - G_E(r)\big)^3\right).
\end{equation}
\end{theorem}

\begin{remark}[Exact scale separation between $G_E(r_{*,2\pi})$ and $G_L$]
\label{rem:limit_order}
On $L_y = 2\pi$ with the $(1,2)$-matching weight $r_{*,2\pi} = (s-1)/(2s)$ ($s = \pi^2 + 4$), mode $(1,2)$ is the unique minimizer of both~\eqref{eq:linear_neutral} and~\eqref{eq:gnl} for all sufficiently large $R = \alpha/\nu$. The square-root factors cancel identically, yielding the exact ratio
\[
\begin{aligned}
\frac{G_L(R)}{G_E(R; r_{*,2\pi})} &= 1 + \frac{2s^2}{(1+s)R}
\\
G_L(R) - G_E(R; r_{*,2\pi}) &= \frac{s^2\sqrt{1+s}}{\sqrt{R}}\,\nu\sqrt{1 + \frac{s^2}{(1+s)R}} = \Theta\!\left(\frac{\nu}{\sqrt{R}}\right)
\end{aligned}
\]
For a general fixed $r\in(0,1)$ the gap can be of order $\nu\sqrt R$. Here the non-critical coercivity fraction $\kappa_{\mathrm{nc}}=O(1/R)$ limits the interval guaranteed by the proof of Theorem~\ref{thm:onset} to width $\Delta_0=O(\nu/R)$. Thus even with the matching weight, the guaranteed interval falls short of linear onset for large $R$. The coefficient $2$ in~\eqref{eq:thm8_bound} refers to the relative excess drive above $G_E(r)$. The one-mode Landau--Stuart calculation in Section~\ref{sec:flattening} starts at $G_L$. Open Question~\ref{q:onset_slope} asks about comparing slopes at the same drive.
\end{remark}

\begin{corollary}[Global continuous-drive upper bound on {$G \in (0, 3.2]$}]
\label{cor:interp}
Fix $\alpha = 10$, $\nu = \mu = D = 10^{-3}$, $L_y = 2\pi$, $G_0 = 2.85$, $G_1 = 3.2$, and let
\[
U_1 := \frac{298813656625050346524228917}{220592028108955450000000000} \le 1.354599
\]
be the upper bound at $G_1=3.2$ certified by $\mathcal C_2$ (Table~\ref{tab:five_fixtures}).
The weights of $\mathcal C_2$ give exponential decay to conduction
for $0<G\le G_0$. The dissipation remaining at $G_0$ controls
the weighted PV term in the following interpolation bound.
\begin{equation}
\label{eq:cor_interp}
\limsup_{T\to\infty}\Nu_T \le 1 \quad (0 < G \le 2.85), \qquad \limsup_{T\to\infty}\Nu_T \le 1 + \frac{G - 2.85}{0.35}\cdot\frac{3.2}{G}\,(U_1 - 1) \quad (2.85 < G \le 3.2).
\end{equation}
\end{corollary}

\begin{figure}[t!]
\centering
\includegraphics[width=0.92\textwidth]{figs_r13/fig3_continuous_drive.pdf}
\caption{\textbf{Transport at $\alpha=10$, $\nu=\mu=D=10^{-3}$ and $L_y=2\pi$.} The green curve and shading illustrate~\eqref{eq:cor_interp} using rounded samples. The formula fixes the exact boundary between samples. The additional hatching excludes long-time $\Nu>1$ by Theorem~\ref{thm:dome} for $2.85<G<G_E(r_{*,2\pi})$. The endpoint $G_E$ is excluded from this guarantee. The two reference curves extrapolate leading terms from the energy threshold $G_E\approx2.8688$ and linear threshold $G_L\approx2.87622$. The coefficient $2$ in Theorem~\ref{thm:onset} multiplies the relative excess drive, so the initial slope against $G$ is $2/G_E$. Only~\eqref{eq:thm8_bound} for $0<G-G_E\le\Delta_0$ is certified by Theorem~\ref{thm:onset}. The leading terms alone give no guarantee. The DNS means at $G=3.2$ on $[8192,16384]$ fail the solver agreement test.}
\label{fig:continuous_drive}
\end{figure}

\Needspace{8\baselineskip}
\section{Finite-window illustrations}
\label{sec:dns}

The simulations illustrate the scale of the bounds. They provide no validation of the continuum flux or of sharpness. The proofs use no simulation data.

\subsection{Discretization and sampling}
\label{sec:dns_arch}

For the comparisons in Table~\ref{tab:five_fixtures} both solvers
used $N_x=64$ radial intervals and $N_y=128$ periodic points.
The steps were $1/64$ for B2, $1/128$ for B1, B4 and B5, and
$1/512$ for B3. Each initial field was a sum of
$\sin(j\pi x)\cos(ky+\xi)$ over $(1,2),(2,2),(1,3),(2,1)$ in
this order, with amplitudes $10^{-5}$ for $\phi$ and $10^{-4}$ for
$n$. For each pair we drew a phase for $\phi$, then one for $n$,
uniformly on $[0,2\pi)$ using NumPy's \texttt{default\_rng} with
seed 50701 or 50702. We set $\zeta$ by the corresponding Laplacian.

Let $U=(\zeta,n)$, $L$ contain diffusion, nonzonal resistive coupling
and the linear drive in~\eqref{eq:mhw}, and $F(U)=-J(\phi,U)$.
The spectral scheme used the implicit--explicit method ARS(2,2,2)~\cite{AscherRuuthSpiteri1997} with $a=1-1/\sqrt2$ and
$b=1-1/(2a)$ and stages
\[
 \begin{aligned}
 (I-ahL)V&=U^m+ahF(U^m),\\
 (I-ahL)U^{m+1}&=U^m+h[bF(U^m)+(1-b)F(V)+(1-a)LV].
 \end{aligned}
\]
We evaluated products on a $3N_x$ by $3N_y/2$ grid on the
radially doubled domain, retaining $0<|j|<N_x$, $|k|<N_y/2$.
The nonlinear terms and implicit outputs were projected onto
radial oddness and Hermitian symmetry. The finite-difference solver
used the five-point Laplacian, centred poloidal differences, the
three-form Arakawa Jacobian~\cite{Arakawa1966} and a coupled implicit linear solve.
After one implicit-linear, explicit-advection Euler step it used
\[
 (3I/2-hL)U^{m+1}=2U^m-U^{m-1}/2+h[2F(U^m)-F(U^{m-1})].
\]

\Needspace{6\baselineskip}
\paragraph{Sampling.} We saved diagnostics every $\Delta t_s=1/2$ time unit. Means use trapezoidal
integration over the full retained window (the second half of each
reported run). For each trajectory we centred each of $\Gamma$ and
the zonal kinetic energy and formed the lagged sums of products
divided by the zero-lag sum. For each series we estimated
$\tau=\Delta t_s[1/2+\sum_{r=1}^{r_*}(\rho_{2r-1}+\rho_{2r})]$,
stopping before the first nonpositive pair and using $\Delta t_s/2$ for
a constant series. With the larger $\tau$ we took consecutive blocks
of length $\Delta t_s\lceil5\tau/\Delta t_s\rceil$ starting at the left endpoint.
For $m\ge8$ complete blocks, the nominal 95\% sampling half-width was
$H=t_{0.975,m-1}s_b/\sqrt m$, with $s_b$ the sample standard
deviation of the trapezoidal block means of $\Nu-1$. Only the
block calculation discards an incomplete final block. For the split-window test we require the mean excesses on the two halves of the retained window to differ by at most $2H$. We specified the split-window comparison in advance and chose its tolerance $2H$ during implementation.
At B2 we also compared solvers for each seed. We doubled both grid counts at fixed step and separately halved the step at fixed grid. The two sampling half-widths $H$ plus the magnitudes of all four shifts define the agreement allowance.

\paragraph{Balance residuals.} Write $[f]$ for a retained-window mean and $\dot f_W$ for the
endpoint difference divided by window length. With
$M_L=\langle(1-x)N\rangle$, $J_L=-D\overline{\partial_x N}(0)$ and
$J_V=DG+\Gamma$, the left-wall diagnostic is
\[
 r_L=|[J_L]-[J_V]-\dot M_{L,W}|/(DG).
\]
Here $\dot M_{L,W}$ denotes the storage rate of $M_L$.
The FD wall derivative uses the one-sided stencil
$(-3N_0+4N_1-N_2)/(2\Delta x)$. If $\mathcal D$ denotes the
perturbation dissipation in the energy balance and
$E_N=(\|N\|^2+\|\nabla\phi\|^2)/2$, the full-energy diagnostic is
$|\dot E_{N,W}+[\mathcal D]+DG^2-G[J_L]|/(DG^2)$.
The perturbation-energy residual in Table~\ref{tab:primary_dns} is
$|\dot E_W+[\mathcal D]-G[\Gamma]|/
 (|\dot E_W|+[\mathcal D]+G[|\Gamma|])$.
For FD the density term in $\mathcal D$ is $-D\langle n,\Delta_h n\rangle_h$ with the five-point Laplacian. Radial trapezoidal quadrature and a periodic mean give weight $1/(N_xN_y)$ per interior node and half that at the walls. Wall products vanish for $n$ but contribute to $M_L$ and $E_N$.
At B3 both FD wall and full-energy diagnostics round to $0.29119$.
The wall discrepancy is about $4.47\%$ of the total volume flux.
This balance defect leaves the flux error unknown.

We excluded an early spectral trajectory from all comparisons and figures because omission of the Hermitian projection at intermediate stages produced a large imaginary velocity. In the corrected scheme the Hermitian defect was zero and the largest sampled imaginary-to-real ratio was below $7\times10^{-16}$.

The supplement replays the certificates. Its archived \texttt{DNS.md} summarizes selected runs, including the two failures below. It omits the solvers, histories and checkpoints needed to reproduce the diagnostics.

\subsection{A failed agreement test at B2}
\label{sec:dns_verdict}

All four B2 runs passed the sampling and split-window checks (Table~\ref{tab:primary_dns}). For both seeds the gap between solvers exceeded the allowance.

\begin{table}[t!]
\centering
\caption{B2 on $[8192,16384]$. Both seeds fail the cross-solver test in Section~\ref{sec:dns_arch}. We give nominal $95\%$ sampling half-widths, relative perturbation-energy residuals and final kinetic-energy shares at $k=\pm2$. For FD we partition $-\langle\phi,\Delta_h\phi\rangle_h/2$ at $T=16384$ using the grid average and five-point Laplacian. The denominator includes all modes, counting zero and Nyquist once each.}
\label{tab:primary_dns}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l r r r c r r@{}}
\toprule
\textbf{Solver and seed} & \textbf{Mean $\Nu$} & \textbf{95\%} & \textbf{Blocks} & \textbf{Half-window excess} & \textbf{Residual} & \textbf{$|k|=2$ share} \\
\midrule
Spectral, \texttt{50701} & $1.06206904$ & $0.00000638$ & $48$ & $0.0620695,\; 0.0620686$ & $< 9.3\times 10^{-8}$ & $66.19\%$ \\
Spectral, \texttt{50702} & $1.06206437$ & $0.00001243$ & $15$ & $0.0620602,\; 0.0620685$ & $< 9.3\times 10^{-8}$ & $66.17\%$ \\
Arakawa FD, \texttt{50701} & $1.06174106$ & $0.00000994$ & $25$ & $0.0617400,\; 0.0617422$ & $7.47\times 10^{-7}$ & $66.44\%$ \\
Arakawa FD, \texttt{50702} & $1.06173740$ & $0.00001509$ & $13$ & $0.0617326,\; 0.0617422$ & $7.47\times 10^{-7}$ & $66.44\%$ \\
\bottomrule
\end{tabular}
\end{table}

\Needspace{10\baselineskip}
We report the changes in $\Nu$ (refined minus baseline) and the comparison in units of $10^{-6}$. The uncovered gap is the absolute baseline difference less the allowance. Entries are rounded separately.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
&\multicolumn{3}{c}{Spectral}&\multicolumn{3}{c}{Finite difference}&\multicolumn{3}{c}{Comparison}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}\cmidrule(l){8-10}
Seed & $H$ & Mesh & Step & $H$ & Mesh & Step & Gap & Allowance & Uncovered\\
\midrule
50701 & $6.37615$ & $-1.87\!\times\!10^{-10}$ & $+0.22561$ & $9.93973$ & $+242.26439$ & $+4.13955$ & $327.974$ & $262.945$ & $65.029$\\
50702 & $12.43445$ & $+1.18\!\times\!10^{-10}$ & $+0.22571$ & $15.09374$ & $+241.13848$ & $+4.13454$ & $326.970$ & $273.027$ & $53.943$\\
\bottomrule
\end{tabular}
\end{center}
Doubling the FD mesh at $h=1/64$ reduced the gaps by factors of $3.83$ and $3.81$. One refinement cannot determine the continuum error of either solver.

\subsection{Other parameters and resolution checks}
Table~\ref{tab:other_windows} separates the two seeds. At B1 the sampling tests pass for both solvers, but their differences ($0.00030686$ and $0.00030596$) exceed the sampling half-widths alone. The discretization uncertainty remains open. From B2 to B1 on $G=32\sqrt{\alpha\nu}$ the normalized excess falls by about $22\%$, while the convective flux $DG(\Nu-1)$ increases by a factor of $2.47$ because $G$ increases by $\sqrt{10}$.

\begin{table}[!htb]
\centering
\caption{Finite-window means of $\Nu$ with complete block counts in parentheses. The digits distinguish runs. Sampling half-widths omit discretization error. The unequal case uses the parameters of B2 with $D=1.1\times10^{-3}$. The B2 comparison is in Table~\ref{tab:primary_dns}.}
\label{tab:other_windows}
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrrr@{}}
\toprule
& & \multicolumn{2}{c}{Spectral} & \multicolumn{2}{c}{Finite difference} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
Case & Window & 50701 & 50702 & 50701 & 50702\\
\midrule
B1 & $[6144,12288]$ & 1.04853747 (17) & 1.04853148 (10) & 1.04823061 (13) & 1.04822552 (9)\\
B3 & $[1024,2048]$ & 6.484748 (4) & 6.484748 (4) & 6.518612 (4) & 6.518612 (4)\\
B4 & $[4096,8192]$ & 3.210746 (1) & 3.210746 (1) & 3.210592 (3) & 3.210592 (4)\\
B5 & $[4096,8192]$ & 5.083239 (3) & 5.083239 (2) & 5.071415 (7) & 5.071415 (4)\\
Unequal & $[8192,16384]$ & 1.05732596 (14) & 1.05732888 (16) & 1.05702154 (12) & 1.05702496 (16)\\
\midrule
\multicolumn{6}{l}{Nominal $95\%$ sampling half-widths in units of $10^{-6}$ (fewer than eight blocks for B3--B5)}\\
B1 & & 9.79 & 17.24 & 11.01 & 19.20\\
Unequal & & 11.05 & 8.32 & 13.14 & 11.97\\
\bottomrule
\end{tabular*}
\end{table}

At the unequal diffusivities in Table~\ref{tab:other_windows}, all four trajectories pass the sampling and split-window checks. Raising $D$ by $10\%$ at fixed grid lowers $\Nu-1$ by about $7.6\%$ in both solvers. The convective flux increases by about $1.6\%$. As at B1, the discretization uncertainty is unresolved.

Each B3--B5 trajectory has fewer than eight blocks on its comparison window. Agreement between seeds cannot establish stationarity or remove the B3 wall discrepancy. A separate B5 FD extension on $[8192,16384]$ passed sampling (25 and 8 blocks). Both means round to $5.071415$, yet the wall and full-energy residuals remain about $0.086$. The tables use $[4096,8192]$ for B5 to match both solvers.

For the stable controls at $G=2$ and $\alpha\in\{10^{-4},10,1000\}$, both spectral seeds give $\Nu=1.00000$ on $[512,1024]$. The FD controls have $|\Nu-1|\le1.1\times10^{-11}$ at $\alpha=10^{-4}$ and give exactly one at $\alpha=1000$.

\paragraph{A spectral resolution check.} On $G=100\sqrt{\alpha\nu}$ the exploratory spectral means on $[256,512]$ are $2.76585$ and $2.59893$ at $R=10^2$, and $5.10137$ and $5.09959$ at $R=10^3$. Each seed supplies just one block. Theorem~\ref{thm:wd_mhw} gives upper bounds of $12.032087$ and $28.532575$, respectively.

At $R=10^4$ this ray passes through B3. At $R=10^5$, where $G=\sqrt{1000}\approx31.62$ and $\alpha=100$, Theorem~\ref{thm:skewpv} gives $\Nu\le48.196949$. Here the initial perturbations satisfy $|\partial_x(\Delta\phi_0-n_0)|<0.009<G$. Thus the initial PV varies monotonically between $-G$ and zero. Lemma~\ref{lem:identities}(2) keeps it in this interval for all subsequent times.

At each saved time we took extrema of $q$ on the padded spectral grid in the physical channel, including both walls ($97\times192$ nodes on the coarse mesh and $193\times384$ on the fine mesh). We counted excursions beyond $[-G,0]$ larger than $10^{-12}$. Both $64\times128$ trajectories exceeded this tolerance at all $1{,}537$ saved times on $[768,1536]$. The largest excursion on this window was $0.118588$, or $0.375\%$ of $G$. The late mean $\Nu\approx4.99123$ thus comes from a trajectory that violates the maximum principle. Its flux error is unknown.

Halving the step from $1/1024$ to $1/2048$ left all $257$ coarse-grid violations on $[128,256]$ intact. At step $1/2048$ on the doubled $128\times256$ mesh, neither seed exceeded the tolerance at any of the $1{,}025$ saved times through $t=512$. This test gives no information between nodes or saved times and no error estimate on the late window.

\FloatBarrier
\subsection{Zonal density and spectral transport}
\label{sec:flattening}

Fix $\alpha=10$, $\nu=10^{-3}$ and $L_y=2\pi$. We examine the formal single-mode branch with small parameter
$\varepsilon=\sqrt{(G-G_c)/G_c}$ as $G\downarrow G_c$, $G_c=G_L(10^4)\simeq2.87622$.
Put $f=\sin(\pi x)$, $k=2$, $s=\pi^2+k^2$ and
$\psi=ky+\omega t$. The leading fields are
$(\phi,n)=(1,\rho)Af e^{i\psi}+\mathrm{c.c.}$, $A=O(\varepsilon)$,
where the vorticity equation gives
$\rho=1+s(\nu s+i\omega)/\alpha$ at neutrality. Since
$\zeta_1=-s\phi_1$ and the $+k$ radial profiles of $\phi_1$ and $n_1$ are proportional,
the quadratic vorticity bracket and the $2k$ density harmonic vanish.

The zonal convective flux is $2\Gamma^{(2)} f^2$ with
$\Gamma^{(2)}=-k\,\mathrm{Im}(\rho)|A|^2$.
Constancy of the mean total flux and the two homogeneous perturbation
boundary values give
$\nu\bar n_2'=\Gamma^{(2)}(2f^2-1)=-\Gamma^{(2)}\cos(2\pi x)$.
In the density equation the cubic feedback is $+\phi_{1y}\bar n_2'$.
Since $\int_0^1 f^2\cos(2\pi x)\,dx/\int_0^1 f^2\,dx=-1/2$,
its fundamental part is $+ikAf e^{i\psi}\Gamma^{(2)}/(2\nu)$
plus its conjugate. The other radial harmonic is orthogonal to $f$.
The projected feedback thus replaces $G$ by $G-\Gamma^{(2)}/(2\nu)$ in the fundamental mode. The crossing is transverse. Indeed, for the temporal eigenvalue $\lambda$, the characteristic equation is
\[
 (\lambda+\nu s)^2+\alpha(1+1/s)(\lambda+\nu s)+ik\alpha G/s=0 .
\]
At $\lambda=i\omega$ with $\omega<0$, implicit differentiation gives $\RePart\lambda'(G_c)>0$. A frequency shift alone changes only the imaginary part of the eigenvalue. At a transverse crossing, neutrality to cubic order therefore requires the projected drive to return to $G_c$. The resulting truncation gives
\begin{equation}
\label{eq:landau_stuart}
 \bar n_2=-\frac{\Gamma^{(2)}}{2\pi\nu}\sin(2\pi x),\qquad
 \Gamma^{(2)}=2\nu(G-G_c),\qquad
 \Nu_{\mathrm{WNL}}^{(1\text{-mode})}=1+2(1-G_c/G).
\end{equation}
At $G=3.2$ the $k=3$ pair is also linearly unstable.
We therefore treat this value away from onset as a formal extrapolation of the isolated mode.

We compare~\eqref{eq:landau_stuart} with the simulated density and examine the distribution of energy and flux among poloidal modes (Figure~\ref{fig:dns_structure}).
\begin{enumerate}
\item \emph{Zonal density.} In both FD simulations of B2 the $\sin(2\pi x)$ component accounts for $99.963\%$ of the variance of the time-averaged zonal density perturbation over $[8192,16384]$. Its amplitudes are $-0.0302438$ and $-0.0302424$, about $96.18\%$ of those obtained from the measured fluxes in~\eqref{eq:landau_stuart}. Let $b_2$ denote the signed coefficient of $\sin(2\pi x)$. Averaging $2\pi b_2\cos(2\pi x)$ with the unit-integral weight $2\sin^2(\pi x)$ as in~\eqref{eq:landau_stuart} gives a measured reduction $\Delta G_{\mathrm{flat}}=-\pi b_2$. Using the unrounded coefficients gives $0.095014$ for seed \texttt{50701} and $0.095009$ for \texttt{50702}. This comparison tests the spatial profile given the flux. Predicting the flux from the drive is more demanding. The isolated-mode extrapolation gives an excess of $0.2024$, about $3.26$ times the measured spectral excess of $0.06207$.
\item \emph{Energy and transport by poloidal mode.} The right panels show selected shells of the spectral solver at
seed 50701. For normalized poloidal Fourier coefficients set
$c_0=1$ and $c_m=2$ for $m>0$. At each stored endpoint define
\[
 K_m=\frac{c_m}{2}\int_0^1
 \left(m^2|\hat\phi_m|^2+|\partial_x\hat\phi_m|^2\right)\,dx,
 \qquad
 F_m=\frac{c_m}{DG}\RePart\int_0^1
 \overline{\hat n_m}(-im\hat\phi_m)\,dx .
\]
The upper panel gives $100K_m/\sum_{\ell\ge0}K_\ell$ for
$m=0,1,2,3,4,6$. The lower gives $F_m$ for $m=0,1,2,3$.
The sum over all retained shells equals the instantaneous
$\Gamma/(DG)$. Both panels use B2 at $T=16384$ and B1 at
$T=12288$. The B5 energy bars use a later spectral checkpoint at $T=12288$, beyond the comparison window $[4096,8192]$.
The left panel uses the B2 FD time mean over $[8192,16384]$.

At the B2 spectral endpoint for seed 50701 the $m=2$ shell
contributes $0.053394$ of the instantaneous excess $0.062085$
and holds $66.19\%$ of kinetic energy. The zonal share is
$0.0260\%$ there. Over $[8192,16384]$, the ratio of mean zonal
to mean total kinetic energy for this seed is $0.0399\%$
spectrally and $0.0388\%$ by FD. The linearly damped $m=1$ shell carries $33.59\%$ of the endpoint kinetic energy, while the linearly unstable $m=3$ shell carries only $0.191\%$.

At B1 the $m=2$ shell holds $62.7\%$ of kinetic energy and contributes $0.0409$ to the excess. At the later B5 checkpoint its share is $98.5\%$. Earlier snapshots, before the comparison windows, give $98.48$--$98.50\%$ across both B5 seeds at $T=1024$ and $96.30\%$ at B3 at $T=512$.
\end{enumerate}

\begin{figure}[!htb]
\centering
\includegraphics[width=\textwidth]{figs_r13/fig4_dns_structure.pdf}
\caption{\textbf{Zonal density and spectral transport for seed \texttt{50701}.} \emph{Left.} The $j=2$ projection of the B2 mean FD density perturbation onto $\sin(2\pi x)$ accounts for $99.963\%$ of its zonal variance. Its amplitude is $96.18\%$ of that obtained by replacing $\Gamma^{(2)}$ in~\eqref{eq:landau_stuart} by the measured mean flux. \emph{Right.} Both bar charts use linear scales and $m=|k|$. The upper bars give spectral kinetic-energy shares for B2 at $T=16384$ and B1 and B5 at $T=12288$. The B5 checkpoint follows the comparison window. Below, the signed contributions $F_m$ to the instantaneous flux $\Gamma/(DG)$ at $m=3$ are $+0.000254$ (B2) and $+0.000137$ (B1). The zonal flux vanishes.}
\label{fig:dns_structure}
\end{figure}

\FloatBarrier
\Needspace{15\baselineskip}
\section{Discussion}
\label{sec:discussion}

Our sublinear bounds leave sharpness open. At B1 the bound is $1.37$ times the finite-window FD mean for seed \texttt{50701}. Subtracting conduction from both raises the ratio to $9.15$. The solver gap exceeds the sum of the sampling half-widths. The discretization error is unknown.

We assume smooth global solutions with fixed wall densities. Theorem~\ref{thm:unequal_basic}(1) covers stress-free and no-slip walls. General existence and flux-driven boundaries~\cite{Guillon2025JPP} remain outside our scope. Theorem~\ref{thm:skewpv} uses $L_y=2\pi$, while the improvements to the viscosity-only estimate in Theorem~\ref{thm:kinpv} and Remark~\ref{rem:thm3} hold at every period.

The certificates use equal diffusivities. For unequal diffusivities, incorporating the overshoot estimate~\eqref{eq:pv_unequal} into the semidefinite program would allow comparison with Theorems~\ref{thm:unequal_basic} and~\ref{thm:unequal_wallstrain}.

The choice of functional may limit the bound. Nobili and Otto~\cite{NobiliOtto2017} found a logarithmic loss in the background method for infinite-Prandtl convection. In two-dimensional stress-free convection, Whitehead and Doering~\cite{WhiteheadDoering2011} used enstrophy to obtain a $5/12$ power of the Rayleigh number. Here balancing $\delta^{-1}$ against $\delta^3(G/\nu)^2$ at fixed $R$ gives the square-root bound. The gap between bounds and steady transport in convection~\cite{WenGoluskinLeDucChiniDoering2020} motivates the following conjecture---

\begin{conjecture}[High-drive growth at equal diffusivities]
\label{conj:scaling}
Fix $\alpha>0$, $\mu=D=\nu>0$ and $L_y>0$. There exist $\beta(R,L_y)<1/2$ and $C(R,L_y)$ such that every smooth, boundary-compatible global solution of~\eqref{eq:mhw}--\eqref{eq:bc} satisfies $\limsup_{T\to\infty}\Nu_T\le C(R,L_y)(G/\nu)^\beta$ for all sufficiently large $G/\nu$, with $R=\alpha/\nu$.
\end{conjecture}

For the next three questions fix $\mu=D=\nu>0$ and $L_y=2\pi$. The matching weight gives $G_{\mathrm{NL}}/G_L\to1$ at large $R$. As $\alpha\to0$, two modes limit the scalar energy estimate to about $95.95\%$ of $G_L$. This leaves open both the actual threshold and what stronger methods can prove.

\begin{question}[Nonlinear onset at small $\alpha$]
\label{q:small_alpha}
Let $G_{\mathrm{NL}}^{\mathrm{PDE}}(\alpha)$ be the supremum of drives below which all smooth, boundary-compatible global solutions converge to conduction. As $\alpha\to0$ at fixed $\nu$, does $G_{\mathrm{NL}}^{\mathrm{PDE}}(\alpha)/G_L(\alpha/\nu)$ tend to one?
\end{question}
Subcritical states in a gap of vanishing relative width would be compatible with this limit.

\begin{question}[Improving the stability test]
\label{q:functional}
As $\alpha\to0$, can a quadratic functional with operator-valued weights or a higher-degree functional certify a larger limiting fraction of $G_L$ than the scalar family in Theorem~\ref{thm:dome}(2) allows?
\end{question}

At large $R$, the $O(\nu/R)$ interval proved in Theorem~\ref{thm:onset} is narrower than the $\Theta(\nu/\sqrt R)$ gap in Remark~\ref{rem:limit_order}. The local bound starts at $G_E(r_{*,2\pi})$ and the formal one-mode branch at $G_L$.

\begin{question}[Onset slope at large $R$]
\label{q:onset_slope}
For fixed large $R$, does the supremum of $\Nu-1$ over smooth, boundary-compatible global solutions have a right derivative with respect to $G$ at $G_L$ equal to the slope predicted by the formal one-mode calculation?
\end{question}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\clearpage
\appendix

\section{Proofs of the analytical bounds}
\label{app:proofs}

\Needspace{6\baselineskip}
\subsection{Proof of Lemma~\ref{lem:identities}}
\label{app:A1}

\paragraph{1. Perturbation energy and the single-lift balance.}
Under~\eqref{eq:bc}, $\phi = \zeta = n = 0$ on $x \in \{0, 1\}$, so every integration by parts in $x$ has zero boundary trace (and $y$ is periodic). Testing the vorticity equation of~\eqref{eq:mhw} against $-\phi$ yields
\begin{equation}
\label{eq:A1}
\frac{1}{2}\frac{d}{dt}\|\nabla\phi\|^2 + \mu\|\zeta\|^2 + \alpha\langle\tilde{\phi}, \tilde{\phi} - \tilde{n}\rangle = 0.
\end{equation}
Testing the density equation of~\eqref{eq:mhw} against $n$ gives $\frac{1}{2}\frac{d}{dt}\|n\|^2 + D\|\nabla n\|^2 + \alpha\langle\tilde{n}, \tilde{n} - \tilde{\phi}\rangle = -G\langle n\phi_y\rangle = G\Gamma(t)$. Adding~\eqref{eq:A1} gives the perturbation-energy balance ($E(t) := \frac{1}{2}\|n\|^2 + \frac{1}{2}\|\nabla\phi\|^2$):
\begin{equation}
\label{eq:A2}
\frac{dE}{dt} + D\|\nabla n\|^2 + \mu\|\zeta\|^2 + \alpha\|w\|^2 = G\Gamma(t).
\end{equation}
For any $\tau \in H^1(0,1)$ with $\tau(0) = G$, $\tau(1) = 0$, put $b(x) := \tau(x) - G(1-x) \in H^1_0(0,1)$ and $\theta := N - \tau = n - b$ ($\theta|_{x=0,1} = 0$, $\tilde{\theta} = \tilde{n}$). Testing $\partial_t N + \mathbf{u}\cdot\nabla N = \alpha P_\perp(\phi - n) + D\Delta N$ weakly against $\theta$ (integrating by parts once in $x$, requiring only $\tau \in H^1(0,1)$) and adding~\eqref{eq:A1} yields the single-lift balance
\begin{equation}
\label{eq:A3}
\frac{1}{2}\frac{d}{dt}\big(\|\theta\|^2 + \|\nabla\phi\|^2\big) + D\|\nabla\theta\|^2 + \mu\|\zeta\|^2 + \alpha\|w\|^2 + \langle\tau' u_x, \theta\rangle + D\langle\tau', \theta_x\rangle = 0.
\end{equation}

\paragraph{2. Uniform energy and enstrophy bounds.}
Choose the piecewise-linear wall lift $\tau_\delta \in H^1(0,1)$ with $\tau_\delta'(x) = -G/(2\delta)$ on $I_\delta := [0,\delta] \cup [1-\delta, 1]$ ($\delta \in (0, 1/2]$) and $\tau_\delta'(x) = 0$ on $(\delta, 1-\delta)$. Because $\theta = u_x = 0$ on $x \in \{0,1\}$, the one-end Dirichlet Wirtinger inequality gives $\|f\|_{L^2(I_\delta)} \le \frac{2\delta}{\pi}\|f_x\|_{L^2(I_\delta)}$ for both $f = \theta$ and $f = u_x$, while $\|\partial_x u_x\| = \|\phi_{xy}\| \le \frac{1}{2}\|\Delta\phi\| = \frac{1}{2}\|\zeta\|$ (proved in Appendix~\ref{app:A7}). Hence
\[
|\langle\tau_\delta' u_x, \theta\rangle| \le \frac{G}{2\delta}\cdot\frac{4\delta^2}{\pi^2}\|\partial_x u_x\|\|\theta_x\| \le \frac{G\delta}{\pi^2}\|\zeta\|\|\nabla\theta\| \le \frac{D}{4}\|\nabla\theta\|^2 + \frac{G^2\delta^2}{\pi^4 D}\|\zeta\|^2.
\]
Choosing $\delta = \min\!\big(\frac{1}{2}, \frac{\pi^2\sqrt{D\mu}}{\sqrt{2}\,G}\big)$ makes $\frac{G^2\delta^2}{\pi^4 D} \le \frac{\mu}{2}$, while Young's inequality gives $|D\langle\tau_\delta', \theta_x\rangle| \le \frac{D}{4}\|\nabla\theta\|^2 + D\|\tau_\delta'\|_2^2$. Substituting into~\eqref{eq:A3} yields
\[
\frac{1}{2}\frac{d}{dt}\big(\|\theta\|^2 + \|\nabla\phi\|^2\big) + \frac{D}{2}\|\nabla\theta\|^2 + \frac{\mu}{2}\|\zeta\|^2 + \alpha\|w\|^2 \le D\|\tau_\delta'\|_2^2 = \frac{D G^2}{2\delta}.
\]
By Dirichlet Poincar\'e ($\|\nabla\theta\|^2 \ge \pi^2\|\theta\|^2$ and $\|\zeta\|^2 \ge \pi^2\|\nabla\phi\|^2$), Gronwall's inequality implies $\sup_{t\ge 0}(\|n(t)\|^2 + \|\nabla\phi(t)\|^2) \le C_E(\mathrm{data}, G, \alpha, \mu, D) < \infty$. Feeding this bound into~\eqref{eq:enstrophy} and absorbing $\alpha|\langle\tilde{\zeta}, \tilde{n}\rangle| \le \frac{\mu\pi^2}{2}\|\zeta\|^2 + \frac{\alpha^2}{2\mu\pi^2}\|n\|^2$ into $\frac{\mu}{2}\|\nabla\zeta\|^2 \ge \frac{\mu\pi^2}{2}\|\zeta\|^2$ gives $\sup_{t\ge 0}\|\zeta(t)\|^2 \le C_\zeta(\mathrm{data}, G, \alpha, \mu, D) < \infty$.

\paragraph{3. Lifted energy identity~\eqref{eq:lifted_energy}.}
Since $n = \theta + b$ with $\int_0^1 \theta_x\,dx = 0$ and $\int_0^1 \tau'\,dx = -G$, expanding $\|\nabla n\|^2 = \|\nabla\theta\|^2 + \|\tau' + G\|_2^2 + 2\langle\tau' + G, \theta_x\rangle = \|\nabla\theta\|^2 + \|\tau'\|_2^2 - G^2 + 2\langle\tau', \theta_x\rangle$ gives $2D\langle\tau', \theta_x\rangle = D\|\nabla n\|^2 - D\|\nabla\theta\|^2 - D\|\tau'\|_2^2 + DG^2$. Subtracting~\eqref{eq:A2} from twice~\eqref{eq:A3} cancels $D\|\nabla n\|^2$ identically and yields
\[
D\|\nabla\theta\|^2 + \mu\|\zeta\|^2 + \alpha\|w\|^2 + 2\langle\tau' u_x, \theta\rangle = D\|\tau'\|_2^2 - DG^2 - G\Gamma(t) + \frac{d}{dt}\left(\frac{1}{2}\|n\|^2 - \|\theta\|^2 - \frac{1}{2}\|\nabla\phi\|^2\right).
\]
Completing the square $\frac{1}{2}\|\theta + b\|^2 - \|\theta\|^2 \equiv \|b\|^2 - \frac{1}{2}\|\theta - b\|^2$ identifies $F(t) := \|b\|^2 - \frac{1}{2}\|\theta(t) - b\|^2 - \frac{1}{2}\|\nabla\phi(t)\|^2 \le \|b\|^2$. Time-averaging over $[0, T]$ gives~\eqref{eq:lifted_energy}.

\paragraph{4. PV equation, wall-clipped $L^2$ bounds~\eqref{eq:pv_equal}--\eqref{eq:pv_unequal}, and lifted PV identity~\eqref{eq:lifted_pv}.}
Subtracting the density equation from the vorticity equation in~\eqref{eq:mhw} and using $J(\phi, -G(1-x)) = -G\phi_y$, $\Delta(-G(1-x)) = 0$ gives~\eqref{eq:pv}. Because $q(0) = -G$ and $q(1) = 0$, both $r_+ := (q)_+$ and $r_- := (-G - q)_+$ belong to $H^1_0(\Omega)$ with disjoint supports.
\begin{itemize}
\item For $\mu = D = \nu$, testing~\eqref{eq:pv} with $r_+$ yields $\frac{1}{2}\frac{d}{dt}\|r_+\|^2 + \nu\|\nabla r_+\|^2 = 0$, so $\|r_+(t)\|_2 \le e^{-\nu\pi^2 t}\|r_+(0)\|_2$ (and identically for $r_-$). In particular, $q(\cdot, 0) \in [-G, 0]$ implies $q(t) \in [-G, 0]$ for all $t \ge 0$. For arbitrary initial data, write $q = q_{\mathrm{clip}} + (r_+ - r_-)$ with $q_{\mathrm{clip}} \in [-G, 0]$. By Popoviciu's inequality on each $y$-slice, $\frac{1}{L_y}\int_0^{L_y}(P_\perp q_{\mathrm{clip}})^2\,dy \le G^2/4$, so $\langle p(x)(P_\perp q_{\mathrm{clip}})^2\rangle \le \frac{G^2}{4}\int_0^1 p = G^2/4$. Since $e^{-\nu\pi^2 t} \in L^1(0,\infty) \cap L^2(0,\infty)$, the overshoot and Cauchy--Schwarz cross-terms decay as $O(1/T)$, yielding~\eqref{eq:pv_equal}.
\item For $\mu \neq D > 0$, testing~\eqref{eq:pv} with $r_+ - r_-$ (using $\langle\nabla r_+, \nabla r_-\rangle = 0$ and $\langle J(\phi, q), r_+ - r_-\rangle = 0$) and time-averaging over $[0, T]$ gives
\[
\mu\langle\|\nabla(r_+ - r_-)\|^2\rangle_T \le |\mu - D|\langle\|\nabla(r_+ - r_-)\|\|\nabla n\|\rangle_T + \frac{\|r_+(0)\|^2 + \|r_-(0)\|^2}{2T}.
\]
Let $X^2=\langle\|\nabla(r_+-r_-)\|^2\rangle_T$,
$Y^2=\langle\|\nabla n\|^2\rangle_T$ and
$C=(\|r_+(0)\|^2+\|r_-(0)\|^2)/2$.
Cauchy--Schwarz gives $\mu X^2\le|\mu-D|YX+C/T$.
The positive-root bound is
$X\le|\mu-D|Y/\mu+\sqrt{C/(\mu T)}$, also valid at $X=0$.
Applying the non-zonal Poincar\'e inequality $\kappa_0\|P_\perp(r_+ - r_-)\| \le \|\nabla P_\perp(r_+ - r_-)\| \le \|\nabla(r_+ - r_-)\|$ (with $\kappa_0 = \sqrt{\pi^2 + (2\pi/L_y)^2}$) together with $D\langle\|\nabla n\|^2\rangle_T \le G\Gamma_T + E(0)/T$ yields
\[
\langle\|P_\perp(r_+ - r_-)\|^2\rangle_T^{1/2} \le d\sqrt{(G\Gamma_T + E(0)/T)/D} + o(1).
\]
Minkowski's inequality on $\tilde{q} = P_\perp q_{\mathrm{clip}} + P_\perp(r_+ - r_-)$ gives~\eqref{eq:pv_unequal}.
\item For $\mu = D = \nu$ and $\sigma \in H^1(0,1)$ with $\sigma(0) = -G$, $\sigma(1) = 0$, repeating the derivation of~\eqref{eq:lifted_energy} for $\partial_t q + J(\phi, q) = \nu\Delta q$ (taking twice the $\vartheta$-tested balance minus the $\hat{q}$-tested balance and noting $\langle\hat{q}\phi_y\rangle = -\langle n\phi_y\rangle = \Gamma$ because $\langle\Delta\phi, \phi_y\rangle = 0$) yields~\eqref{eq:lifted_pv}.
\end{itemize}

\paragraph{5. Enstrophy balance~\eqref{eq:enstrophy} and skew-adjoint flux identity~\eqref{eq:skew_flux}.}
Testing the vorticity equation of~\eqref{eq:mhw} with $\zeta$ (using $\zeta = \phi = 0$ on walls, $\langle J(\phi,\zeta), \zeta\rangle = 0$, and $\langle\tilde{\phi}, \tilde{\zeta}\rangle = -\|\nabla\tilde{\phi}\|^2$) yields~\eqref{eq:enstrophy}. For $\alpha = 0$, $\|\zeta(t)\|_2 \le e^{-\mu\pi^2 t}\|\zeta(0)\|_2 \to 0$. For $\alpha > 0$, writing $\tilde{n} = \tilde{\zeta} - \tilde{q}$ gives $\mu P_T + \alpha Z_T + \alpha\langle\|\nabla\tilde{\phi}\|^2\rangle_T = \alpha\langle\tilde{q}, \tilde{\zeta}\rangle_T + (\|\zeta(0)\|^2 - \|\zeta(T)\|^2)/(2T)$, so Cauchy--Schwarz gives $Z_T \le Q_T + o(1)$ and completing the square $\alpha\|\tilde{\zeta} - \frac{1}{2}\tilde{q}\|^2 \ge 0$ gives $\mu P_T \le \frac{\alpha}{4}Q_T + o(1)$. Finally, $\tilde{q} = -(1 - \Delta)\tilde{\phi} - w$ implies $\tilde{\phi} = -(1 - \Delta)^{-1}(\tilde{q} + w)$; applying $\partial_y$ and pairing with $-w$ (using $\langle\tilde{\phi}, \partial_y\tilde{\phi}\rangle = 0$ and $\langle w, \mathcal{K}w\rangle = 0$ by skew-adjointness of $\mathcal{K} = \partial_y(1-\Delta)^{-1}$) establishes~\eqref{eq:skew_flux}. \qed

\Needspace{6\baselineskip}
\subsection{Proof of Theorem~\ref{thm:dome}}
\label{app:A2}

\paragraph{1. Linear neutral curve~\eqref{eq:linear_neutral}.}
Linearizing~\eqref{eq:mhw} around conduction ($\mu = D = \nu$) on mode $e_{j,k} = \sqrt{2}\sin(j\pi x)e^{iky}$ ($s = j^2\pi^2 + k^2$) with $L := \lambda + \nu s$ yields $(s L + \alpha)\hat{\phi} - \alpha\hat{n} = 0$ and $(i k G - \alpha)\hat{\phi} + (L + \alpha)\hat{n} = 0$, with characteristic equation $s L^2 + \alpha(1 + s)L + i k G\alpha = 0$. Setting $\lambda = i\omega$ ($L = \nu s + i\omega$) and separating real and imaginary parts yields $\omega = -k G\alpha/[2\nu s^2 + \alpha(1+s)]$ and $\omega^2 = \nu\alpha(1 + s + s^2/R)$, giving $G^2 k^2 = \nu\alpha(1 + s + 2s^2/R)^2(1 + s + s^2/R)$, which is~\eqref{eq:linear_neutral}.

For each mode the positive terms in~\eqref{eq:linear_neutral} give a lower bound $2s^3/k$ on the neutral drive scaled by $\alpha/\nu^2$. The minimum of this lower bound occurs at $j=1$. On $L_y=2\pi$ the wavenumbers are integers. The function $(\pi^2+k^2)^3/k$ increases for $k>\pi/\sqrt5$, so it suffices to compare $k=1$ and $2$. The smaller value occurs at $1$. As $R\to0$, the scaled drive of mode $(1,1)$ tends to $2(1+\pi^2)^3$, attaining the lower bound in the limit.

\paragraph{2. Orthogonal diagonalization~\eqref{eq:orth_diag} and $V_r$ threshold~\eqref{eq:gnl}.}
On mode $(j,k)$, $\tilde{q} = -s\phi - n$ and $w = n - \phi$ invert to $n = (sw - \tilde{q})/(1+s)$ and $\phi = -(\tilde{q} + w)/(1+s)$; substituting into $\nu s|n|^2 + \nu s^2|\phi|^2 + \alpha|w|^2$ cancels the $\tilde{q}\bar{w}$ cross-term identically and yields~\eqref{eq:orth_diag}. For $V_r = \frac{1-r}{2}(\|n\|^2 + \|\nabla\phi\|^2) + \frac{r}{2}\|\hat{q}\|^2$, summing $(1-r)\times\eqref{eq:A2}$ and $r$ times the PV enstrophy balance yields
\[
\frac{dV_r}{dt} = G\Gamma - \sum_{j,k}\left[(1-r)\left(\frac{\nu s}{1+s}|\tilde{q}|^2 + \left(\alpha + \frac{\nu s^2}{1+s}\right)|w|^2\right) + r\nu s|\tilde{q}|^2\right] - \text{(zonal diss.\ $\ge 0$)}.
\]
Using $\Gamma = -\sum_{j\ge1,k\ne0}\frac{k}{1+s_{j,k}}\ImPart(\overline{w_{j,k}}\,\tilde{q}_{j,k})$ from~\eqref{eq:skew_flux}, the per-mode quadratic form is strictly coercive iff $G^2 k^2/(1+s)^2 < 4(\frac{1-r}{1+s} + r)\nu s\cdot(1-r)(\alpha + \frac{\nu s^2}{1+s})$. Applying the identity $4(1-r)s(1+rs) = (1+s)^2[1 - (\frac{1+(2r-1)s}{1+s})^2]$ yields~\eqref{eq:gnl}. By $2ab\le a^2+b^2$, the absolute mixed term uses at most
$G/G_{\rm NL}(j,|k|;r)\le G/G_{\rm NL}(R;r)$
of the diagonal dissipation on each non-zonal mode.
The zonal modes retain their full dissipation. For
$0<G<G_{\rm NL}(R;r)$, Poincar\'e therefore gives
\[
 V_r'\le-2\nu\pi^2\big(1-G/G_{\rm NL}(R;r)\big)V_r .
\]

\begin{itemize}
\item \emph{Continuous $k$.} At fixed $k>0$ and $r$, as $R\to\infty$ the normalized square $G_{\mathrm{NL}}(1,k;r)^2/(\alpha\nu)$ tends to $g(t) = \frac{(1+s)^3}{t}[1 - (\frac{1+(2r-1)s}{1+s})^2]$ ($t = k^2, s = \pi^2 + t$). For continuous $t > 0$, $(1+\pi^2+t)^3/t$ is minimized at $t_* = (1+\pi^2)/2$, $s_* = (3\pi^2+1)/2$, $u_* := 1 + s_* = \frac{3}{2}(1+\pi^2)$. Setting $r = r_{*,\mathrm{cont}} := (s_* - 1)/(2s_*)$ makes $1 + (2r-1)s = -\xi/s_*$ where $\xi := t - t_* \in (-t_*, \infty)$, giving the exact factorization
\[
g(t_* + \xi) - g(t_*) \equiv \frac{\xi^2}{t_* + \xi}\Big[(3 - s_*^{-2})u_* + (1 - s_*^{-2})\xi\Big] > 0 \qquad (\forall\,\xi \in (-t_*, \infty)\setminus\{0\}).
\]
\item \emph{Discrete $L_y = 2\pi$ coincidence at $r_{*,2\pi}$.} Setting $r = r_{*,2\pi} := (\pi^2+3)/[2(\pi^2+4)]$ ($c := r/(1-r) = (\pi^2+3)/(\pi^2+5)$) makes $1 + (2r-1)s_{1,2} = 0$ at $(1,2)$. The same normalized limit is $F(t) = 4s[1 + c(1+s)](1+s)/[(1+c)^2 t]$, which is a positive constant times $1/t$ plus a polynomial in $t$ with strictly positive coefficients, hence strictly convex on $t > 0$. From $9.86 < \pi^2 < 9.88$, direct rational bounds give $F(1) > 1400$, $F(4) = (5+\pi^2)^3/4 < 830$, and $F(9) > 850$; strict convexity implies $F(k^2) > F(4)$ for all positive integers $k \neq 2$ (and $j \ge 2$ increases $s$ and $F$). Thus $(1,2)$ is the unique global minimizer and $\lim_{R\to\infty} G_{\mathrm{NL}}(R; r_{*,2\pi})/G_L(R) = 1$.
\item \emph{Certified $0<R\le50$ segment at $L_y=2\pi$.} Set $r=6/13$ and $c=6/7$. For $j,k\in\mathbb N_{\ge1}$ the squared modal threshold $G_{\mathrm{NL}}(j,k;r)^2/(\alpha\nu)$ in~\eqref{eq:gnl} increases with $s$ at fixed $k$. Using $\pi^2>197/20$ and $R\le50$ gives the lower bound $H(k^2)$, where $H(t)=28s(13+6s)(1+s+s^2/50)/(169t)$ and $s=197/20+t$. This function is strictly convex for $t>0$, with $H(1)>1500$, $1025<H(4)<1040$ and $H(9)>1100$. Thus $\min_{k\in\mathbb N_{\ge1}}H(k^2)=H(4)>32^2$. At $L_y = 10\pi/11$ ($k = 11/5$), direct evaluation of~\eqref{eq:gnl} at $R = 50$ gives $31.962761 < 32$ at $r = 6/13$ and $31.963881 < 32$ at the optimal $r$ for that mode.
\item \emph{Open-neighborhood period-tie obstruction.} Adjacent wavenumbers $mh$ and $(m+1)h$ tie in $(1+\pi^2+t)^3/t$ when $[1+\pi^2+(m+1)^2 h^2]/[1+\pi^2+m^2 h^2] = ((m+1)/m)^{2/3}$ (for $m = 1$: $h^2 = (1+\pi^2)(4^{1/3}-1)/(4 - 4^{1/3})$, with $h^2 < (1+\pi^2)/2 < 4h^2$). Matching both simultaneously requires $r = (s_1-1)/(2s_1) = (s_2-1)/(2s_2)$, impossible since $s_1 \neq s_2$. Let $g_i(r,L_y)$ denote the limiting value of the $(1,k_i)$ threshold in~\eqref{eq:gnl} divided by $\sqrt{\alpha\nu}$, and let $g_L(L_y)$ be the corresponding limit for the minimum in~\eqref{eq:linear_neutral}. By compactness and continuity the strict gap in $\max_{0\le r\le1}\min_{i=1,2}g_i(r,L_y)/g_L(L_y)$ persists in an open neighborhood of each tie.
\end{itemize}

\paragraph{3. Small-adiabaticity stability and the two-mode limitation.}
In the derivative of the full $V_{\varepsilon,1}$ the advective
terms vanish after spatial integration. For a non-zonal mode the
diagonal dissipation coefficients are $\varepsilon(Ds+\alpha)$
and $\mu s^2+\alpha$. The mixed term has coefficient of modulus
$|\alpha(1+\varepsilon)-i\varepsilon Gk|$, giving the stated
discriminant. For fixed parameters, period and $\varepsilon>0$, the squared modulus of the mixed coefficient divided by four times the product of the diagonal coefficients is $O(s^{-2})$ since $k^2\le s$. Only finitely many non-zonal modes can have this ratio above $1/2$. Strict inequality on those modes therefore gives a uniform margin below one.

For $0<\alpha\le\sqrt{D\mu}$ choose
$\varepsilon=\alpha^2/(D\mu)$. If $0<G\le D\mu/\alpha$, then
\[
 \frac{\varepsilon^2G^2k^2+\alpha^2(1+\varepsilon)^2}
 {4\varepsilon(Ds+\alpha)(\mu s^2+\alpha)}
 \le\frac{k^2+4}{4s^3}\le\frac{1}{2\pi^4}<1.
\]
Thus a uniform fraction of the diagonal dissipation remains.
The zonal modes retain pure diffusion, so Poincar\'e gives
exponential decay.

Now take $L_y=2\pi$, $\mu=D=\nu$ and any sequence $R\to0$
admitting such a scalar energy estimate, with the weight allowed
to vary. Set $g=\alpha G/\nu^2$, $\beta_0=R^2/\varepsilon$. Write $s_k=\pi^2+k^2$, $h=(s_2/s_1)^3\in(2.06,2.10)$ and $z=(16-4h)/3\in(2,2h)$.
At $j=1$ the necessary inequalities are
\[
 g^2k^2+(\beta_0+R^2)^2
 \le 4\beta_0(s_k+R)(s_k^2+R),\qquad k=1,2.
\]
The first bounds both $\beta_0$ and $g$ above. Pass to a subsequence
realising $\limsup g=g_*$, with $\beta_0\to b$. If $g_*=0$ the
claim follows. Otherwise the same inequality gives $b>0$.
Writing $x=b/s_1^3$ yields
\[
 (g_*/s_1^3)^2\le
 \min\{4x-x^2,(4hx-x^2)/4\}.
\]
The second quadratic is smaller up to $z=(16-4h)/3$ and
increases there. The first decreases thereafter since $2<z<2h$.
As $\alpha G_L/\nu^2\to2s_1^3$, the limiting upper ratio is
at most $\sqrt{4z-z^2}/2\approx0.9595$. \qed

\subsection{Proof of Theorem~\ref{thm:skewpv}}
\label{app:A3}

From~\eqref{eq:skew_flux}, $\Gamma_T = -\langle\tilde{q}, \mathcal{K}w\rangle_T$, while~\eqref{eq:A2} and~\eqref{eq:orth_diag} yield $\langle\|H^{1/2}w\|^2\rangle_T \le G\Gamma_T + E(0)/T$ with diagonal symbol $H_j(k) = \alpha + \nu s_j(k)^2/(1 + s_j(k))$.
If $\diag(d_j(k))\preceq fB\mathbf M_p$ for every $k$,
then $\|H^{-1/2}\mathcal K^*\tilde q\|^2
\le fB\langle p\tilde q^2\rangle$ by summing the modal inequalities.
Thus space--time Cauchy--Schwarz gives
\[
 \Gamma_T^2\le f B\langle p\tilde q^2\rangle_T
                 (G\Gamma_T+E(0)/T).
\]
Now use~\eqref{eq:pv_equal} and pass to a maximizing subsequence
to obtain~\eqref{eq:skewpv_bound}.

\paragraph{1. Uniform diagonal envelope~\eqref{eq:Dj_env}.}
For $j = 1$, $d_1(k)/B \le 1 = D_1$. For $j \ge 2$ and $k \ge 1$, $B \ge d_1(3)$ while $s_j(k) \ge 4\pi^2 + 1 > \pi^2 + 9 = s_1(3)$, so $H_1(3)/H_j(k) < 1$ for every $\alpha, \nu > 0$. Maximizing $k^2/(1 + j^2\pi^2 + k^2)^2 \le [4(1 + j^2\pi^2)]^{-1}$ over continuous $k > 0$ and using $(10+\pi^2)^2/[36(1+\pi^2)] = 1 + (\pi^2 - 8)^2/[36(1+\pi^2)] < 51/50$ and $(1+\pi^2)/(1+j^2\pi^2) < 10/(1+9j^2)$ (since $\pi^2 > 9$) yields
\[
\frac{d_j(k)}{B(\alpha,\nu)} \le \frac{(10+\pi^2)^2}{36(1+\pi^2)}\cdot\frac{1+\pi^2}{1 + j^2\pi^2} < \frac{51}{50}\cdot\frac{10}{1 + 9j^2} = \frac{51}{5(1 + 9j^2)} = D_j,
\]
uniformly in $\alpha, \nu, k$.

\paragraph{2. Analytic $1$-cosine proof ($f = 17/20$).}
For $p(x) = 1 - \frac{2}{3}\cos(2\pi x)$ ($\min p = 1/3$), $\mathbf{M}_p$ has diagonal $4/3$ at $j = 1$, $1$ for $j \ge 2$, and off-diagonal $-1/3$ at $|i - j| = 2$, decoupling even and odd indices. Write $\tilde{D}_j := \frac{20}{17}D_j = \frac{12}{1+9j^2}$ ($j \ge 2$).
\begin{itemize}
\item \emph{Even block:} $\mathbf{M}_p \succeq \frac{1}{3}I$ and $\tilde{D}_2 = 12/37 < 1/3$, so $\mathbf{M}_p - \diag(\tilde{D}_{2m}) \succ 0$.
\item \emph{Odd tail ($j \ge 5$):} Each diagonal satisfies $1 - \tilde{D}_j \ge 1 - \tilde{D}_5 = 107/113 > 169/180 = 4/5 + 5/36$. Since $(4/5)(5/36) = 1/9 = (-1/3)^2$, charging $5/36$ to node $j$ and $4/5$ to node $j+2$ via edgewise Young inequalities absorbs every tail edge $(j, j+2)$ ($j \ge 5$), leaving $\ge \frac{4}{5}|u_5|^2$ at node $5$.
\item \emph{Nodes $1$ and $3$:} Charging $5/36$ to node $3$ absorbs edge $(3,5)$ against $4/5$ at node $5$, leaving diagonal $\ge 1 - \tilde{D}_3 - 5/36 = 1055/1476 > 17/24$ at node $3$, and $4/3 - 20/17 = 8/51$ at node $1$. Since $(17/24)(8/51) = 1/9$, edge $(1,3)$ passes strictly. Extending from finitely supported vectors by density proves $\frac{17}{20}\mathbf{M}_p \succeq \diag(D_j)$.
\end{itemize}

\paragraph{3. Exact $R$-uniform $8$-cosine proof ($f = 8283/10000$).}
For $p(x)$ in~\eqref{eq:p8}, telescoping $\sum_{r=1}^8 \frac{2}{4r^2-1} = \sum_{r=1}^8(\frac{1}{2r-1}-\frac{1}{2r+1}) = 16/17$ gives $\min p = 1/17$ (at $x = 0, 1$). Since only even cosines appear, $\mathbf{M}_p$ decouples even and odd indices with bandwidth $16$. Splitting $f\mathbf{M}_p - \diag(D_j)$ at $J = 40$ and charging each cross-block entry symmetrically by Young's inequality leaves: (a) on every tail row $j \ge 41$ (where reflection terms $i + j = 2r$ vanish), remaining diagonal $\ge f(1 - 16/17) - D_{41} = 8283/170000 - 51/75650 = 726987/15130000 > 0$; and (b) two decoupled $20\times 20$ rational blocks on $j \le 40$, both verified strictly positive definite by independent forward ($LDL^T$) and reverse (Schur) exact rational elimination using Python \texttt{fractions.Fraction} (companion verifiers \texttt{weighted\_pv.py} and \texttt{weighted\_pv\_replay.py}; Appendix~\ref{app:verify}). Since~\eqref{eq:Dj_env} is independent of $(\alpha, \nu, k)$, this single finite rational proof holds uniformly for all $\alpha, \nu > 0$. \qed

\Needspace{6\baselineskip}
\subsection{Proof of Theorem~\ref{thm:kinpv}}
\label{app:A4}

\paragraph{1. Shared-spectrum Jensen bound~\eqref{eq:kinpv}.}
Write $K(t)=\|\nabla\phi(t)\|^2/2$ for kinetic energy.
Integrating~\eqref{eq:A1} over $[0, T]$, dropping nonnegative zonal dissipation and terminal kinetic energy, writing $M_{j,k} = \nu s_{j,k}^2 + \alpha(1 + s_{j,k})$, and completing the square in $\tilde{\phi}$ using $\tilde{n} = -\mathbf{S}_k\tilde{\phi} - \tilde{q}$ yields
\[
\big\langle\|M^{1/2}(\tilde{\phi} + \tfrac{\alpha}{2}M^{-1}\tilde{q})\|^2\big\rangle_T \le \frac{\alpha^2}{4}\big\langle\|M^{-1/2}\tilde{q}\|^2\big\rangle_T + \frac{K(0)}{T}.
\]
By skew-symmetry, $\langle\partial_y\tilde{q}, M^{-1}\tilde{q}\rangle = 0$, and hence
\[
\Gamma_T = -\langle\partial_y\tilde{q},\, \tilde{\phi} + \tfrac{\alpha}{2}M^{-1}\tilde{q}\rangle_T.
\]
Define $z_{j,k} := \langle|\tilde{q}_{j,k}|^2\rangle_T / M_{j,k}$, $X := \sum z_{j,k}$, and $Y := \sum k^2 z_{j,k}$, noting $\sum M_{j,k} z_{j,k} = Q_T$. Space--time Cauchy--Schwarz gives $|\Gamma_T| \le \sqrt{Y}(\frac{\alpha^2}{4}X + K(0)/T)^{1/2}$. For $X > 0$, set $\bar{t} := Y/X \ge 0$; since $M_{j,k} \ge m(k^2)$ and $m(t)$ is convex, Jensen's inequality with weights $z_{j,k}/X$ gives $Q_T \ge X m(\bar{t})$, hence $\sqrt{XY} \le Q_T\sqrt{\bar{t}}/m(\bar{t})$. Passing to $T\to\infty$ with $\limsup Q_T \le G^2/4$ yields~\eqref{eq:kinpv}. Differentiating $\sqrt{t}/(c_0 + c_1 t + \nu t^2)$ gives the unique positive maximizer $t_* = 2c_0/[c_1 + (c_1^2 + 12\nu c_0)^{1/2}]$. Dropping $\nu(\pi^2+t)^2$ gives $G^2/(16\sqrt{1+\pi^2})$; dropping $\alpha(1+\pi^2+t)$ maximizes at $t = \pi^2/3$ to give $9\alpha G^2/(128\sqrt{3}\,\pi^3\nu)$. At $(G,\alpha,\nu) = (2, 0.1, 10^{-3})$, $\pi^2 > 49/5$ implies $m(t) - \frac{5}{39}(t+9) > 10^{-3}[(t - 9/2)^2 + 7/4] > 0$, and $\sqrt{t}/(t+9) \le 1/6$ yields $\max\sqrt{t}/m(t) < 13/10$, hence $\Nu \le 1 + 25\cdot\frac{13}{10} = 33.5$.

\paragraph{2. Radial-weight dichotomy and all-$\alpha$, all-$L_y$ reductions~\eqref{eq:kinpv_1720}.}
Taking the Schur complement in $\hat{\phi}_k$ of $c_\phi\langle M_k\hat{\phi}_k, \hat{\phi}_k\rangle + \RePart\langle(c_\phi\alpha + ik)\hat{q}_k, \hat{\phi}_k\rangle + \gamma\langle\mathbf{M}_p\hat{q}_k, \hat{q}_k\rangle \ge 0$ gives $\gamma\mathbf{M}_p \succeq \diag_{j\ge 1}(e_j(k))$ with $e_j(k) = (c_\phi^2\alpha^2 + k^2)/(4 c_\phi M_{j,k})$. Here $c_\phi>0$. To see the connection with transport, sum the original quadratic inequalities with weight two for each $k>0$. The terms containing $ik$ sum to $-\Gamma(t)$ by the flux identity. By~\eqref{eq:A1} the time average of the kinetic terms is at most $c_\phi K(0)/T$, since the terminal energy and zonal dissipation are nonnegative. Thus
\[
 \Gamma_T\le \gamma\langle p\tilde q^2\rangle_T+c_\phi K(0)/T .
\]
The variance bound~\eqref{eq:pv_equal} gives $\limsup\Gamma_T\le\gamma G^2/4$.
In the viscosity-independent comparison at $c_\phi=u/\alpha$,
$e_j(k)=(u^2+k^2)/[4u(1+j^2\pi^2+k^2)]$.
Test the Schur inequality on any fixed finite sine sum $v$
and then let the admissible $k$ tend to infinity. This gives
$\gamma\int p|v|^2\ge \|v\|_2^2/(4u)$.
Boundedness of $p$ extends the inequality by density to $L^2$.
Testing indicators of sets where $p$ is within any positive
distance of its essential infimum gives the claim.
If this infimum is zero no finite $\gamma$ suffices.
For $p=1$, equality in the best constant follows already at $j=1$.

For positive viscosity, at every $\alpha, \nu, L_y > 0$, setting $c_\phi = \pi/(\sqrt{3}\alpha)$ and using $M_{j,k} > \nu s_{j,k}^2$ yields $e_j(k) < \frac{\sqrt{3}\alpha}{4\pi\nu}\frac{\pi^2/3 + k^2}{(j^2\pi^2 + k^2)^2}$. For each $j\ge1$ this viscosity-only majorant attains its maximum over real $t=k^2\ge0$ at $t=(j^2-2/3)\pi^2$. For $j=1$ this gives $e_1(k)\le e_1^*:=3\sqrt3\alpha/(32\pi^3\nu)$. For $j\ge2$ we obtain
\[
\frac{e_j(k)}{e_1^*} \le \frac{2}{3j^2 - 1} < \frac{10}{1 + 9j^2} < \frac{51}{5(1 + 9j^2)} = D_j \qquad (\forall\, j \ge 2,\; k > 0,\; \alpha > 0,\; L_y > 0).
\]
Theorem~\ref{thm:skewpv}(1)'s three-inequality proof therefore yields $\gamma = \frac{17}{20}e_1^*$ and~\eqref{eq:kinpv_1720}, and Theorem~\ref{thm:skewpv}(2)'s exact rational $8$-cosine certificate yields the sharper prefactor $8283/10000$ in Remark~\ref{rem:thm3} uniformly across all $\alpha, \nu, L_y > 0$. \qed

\subsection{Energy decay and proof of Theorem~\ref{thm:wirtinger}}
\label{app:A5}

\begin{lemma}[Energy decay]\label{lem:energy_decay}
Let $\mu=D=\nu>0$, $\alpha,L_y>0$ and $0<G<4\pi^2\nu$. For each smooth global solution of~\eqref{eq:mhw}--\eqref{eq:bc}, the energy $E$ decays exponentially and $\Nu_T\to1$.
\end{lemma}
\begin{proof}
For $\mu=D=\nu>0$ put $g=G/\nu$.
The zonal mode contributes no flux. For $k\ne0$,
$s^{3/2}/|k|\ge3\sqrt3\,\pi^2/2>2\pi^2$.
Thus Cauchy--Schwarz and $2ab\le a^2+b^2$ give
\[
 G\Gamma(t)\le G|\Gamma(t)|
 \le \frac{G}{2\pi^2}\|\nabla n\|\,\|\zeta\|
 \le \frac{g}{4\pi^2}\nu(\|\nabla n\|^2+\|\zeta\|^2).
\]
For $0<g<4\pi^2$, \eqref{eq:A2} and Poincar\'e therefore give
$E'\le-2\nu\pi^2(1-g/(4\pi^2))E$.
Hence $E$ decays exponentially and $\Nu_T\to1$.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:wirtinger}.}

Take piecewise-linear $\sigma \in H^1(0,1)$ with $\sigma'(x) = G/(2\delta)$ on $I_\delta = [0,\delta]\cup[1-\delta, 1]$ ($\delta \in (0, 1/2]$) and $0$ in the interior, so $\|\sigma'\|_2^2 = G^2/(2\delta)$. Dividing~\eqref{eq:lifted_pv} by $\nu G^2$ gives
\[
\Nu_T + \frac{1}{G^2}\langle\|\nabla\vartheta\|^2\rangle_T = \frac{1}{2\delta} - \frac{1}{\nu G\delta}\left\langle\int_{I_\delta}\langle u_x\tilde{q}\rangle_y\,dx\right\rangle_T + O(1/T).
\]
One-end Dirichlet Wirtinger inequalities on both layers, $\|\partial_x u_x\| \le \frac{1}{2}\|\tilde{\zeta}\|$, and $\|\partial_x\tilde{q}\| \le \|\nabla\vartheta\|$ give $\frac{1}{\delta}\int_{I_\delta}|\langle u_x\tilde{q}\rangle_y|\,dx \le \frac{2\delta}{\pi^2}\|\tilde{\zeta}\|\|\nabla\vartheta\|$. Absorbing $\|\nabla\vartheta\|$ into $\frac{1}{G^2}\langle\|\nabla\vartheta\|^2\rangle_T$ via Young's inequality and using $\limsup Z_T \le G^2/4$ from~\eqref{eq:enstrophy} yields $\limsup\Nu_T \le \frac{1}{2\delta} + \frac{g^2\delta^2}{4\pi^4}$ ($g := G/\nu$). For $g \ge 2\sqrt{2}\pi^2$, minimizing at $\delta_* = \pi^{4/3}/g^{2/3} \le 1/2$ yields $\frac{3}{4\pi^{4/3}}g^{2/3}$. 

For $g<2\sqrt2\,\pi^2$ Lemma~\ref{lem:energy_decay} gives $\Nu_T\to1$. This completes the proof of~\eqref{eq:wirtinger}. \qed

\Needspace{6\baselineskip}
\subsection{Proof of Theorem~\ref{thm:wd_mhw}}
\label{app:A6}

\paragraph{1. Exact supremum $\sup_{k>0}\Sigma_{\mathrm{str}}(k) = \frac{1}{3\pi}$.}
Set $f_k(u) := k^2 u^2/(u^2 + k^2)^{5/2}$ and $\Sigma_{\mathrm{str}}(k) := \sum_{n=1}^\infty f_k(n\pi)$. For $0 < k \le 1$, $\Sigma_{\mathrm{str}}(k) \le k^2\zeta(3)/\pi^3 < \frac{3}{2\pi^3} < \frac{1}{3\pi}$. For $k \ge 1$, writing $f_k(u) = k^2(u^2+k^2)^{-3/2} - k^4(u^2+k^2)^{-5/2}$ and using $\int_{-\infty}^\infty (u^2+k^2)^{-3/2}e^{-i\omega u}\,du = \frac{2|\omega|}{k}K_1(k|\omega|)$, $\int_{-\infty}^\infty (u^2+k^2)^{-5/2}e^{-i\omega u}\,du = \frac{2\omega^2}{3k^2}K_2(k|\omega|)$, and $K_2(z) = K_0(z) + \frac{2}{z}K_1(z)$ gives ($z := k|\omega| > 0$)
\[
\hat{f}_k(\omega) := \int_{-\infty}^\infty f_k(u)e^{-i\omega u}\,du = \frac{2}{3}z\big[K_1(z) - z K_0(z)\big], \qquad \hat{f}_k(0) = \frac{2}{3}.
\]
Recall $K_\ell(z) = \int_0^\infty e^{-z\cosh v}\cosh(\ell v)\,dv$. Integrating $\frac{d}{dv}(\sinh v\,e^{-z\cosh v})$ gives
\[
\int_0^\infty e^{-z\cosh v}\sinh^2 v\,dv = \frac{K_1(z)}{z}.
\]
Because $\cosh v - 1 \le \frac{1}{2}\sinh^2 v$ for $v \ge 0$, we get $K_1(z) - K_0(z) \le K_1(z)/(2z)$. Hence $K_1(z)\le 2zK_0(z)/(2z-1)$ for $z>1/2$, giving $K_1(z) < z K_0(z)$ for all $z > 3/2$. Since $f_k(0) = 0$ and $z = 2lk \ge 2 > 3/2$ for all $l, k \ge 1$, Poisson summation yields
\[
\Sigma_{\mathrm{str}}(k) = \frac{1}{2\pi}\hat{f}_k(0) + \frac{1}{\pi}\sum_{l=1}^\infty \hat{f}_k(2l) = \frac{1}{3\pi} + \frac{1}{\pi}\sum_{l=1}^\infty \hat{f}_k(2l) < \frac{1}{3\pi} \qquad (\forall\, k > 0).
\]
Moreover, $\Sigma_{\mathrm{str}}(k) = \frac{1}{k}\sum_{n=1}^\infty \frac{(n\pi/k)^2}{(1+(n\pi/k)^2)^{5/2}} \to \frac{1}{\pi}\int_0^\infty \frac{y^2}{(1+y^2)^{5/2}}\,dy = \frac{1}{3\pi}$ as $k \to \infty$, proving $C_S := \sup_{k>0}\Sigma_{\mathrm{str}}(k) = \frac{1}{3\pi}$.

\paragraph{2. The wall estimate.} Use the two linear layers of width $\delta$ from Appendix~\ref{app:A5}. The first optimization below bounds total transport. For the coupled estimate we keep the subtraction of the conductive contribution before optimizing.
In the remaining transport proofs let
$\overline{\Gamma}=\limsup_{T\to\infty}\Gamma_T$.
It is finite by the energy bound and nonnegative by~\eqref{eq:A2}.
In the orthonormal two-sided sine--Fourier basis $e_{n,k}(x,y) = \sqrt{2}\sin(n\pi x)e^{iky}$ ($n \ge 1$, $k \in \frac{2\pi}{L_y}(\mathbb{Z}\setminus\{0\})$), Parseval yields $\|\tilde{\zeta}\|^2 = \sum s_{n,k}^2|\hat{\phi}_{n,k}|^2$ and $\|\nabla\tilde{\zeta}\|^2 = \sum s_{n,k}^3|\hat{\phi}_{n,k}|^2$. Applying Parseval in $y$ to $u_x = -\partial_y\phi$, pulling out $|\sqrt{2}|^2 = 2$, using $|\sin(n\pi x)| \le n\pi\,\delta_\partial(x)$ ($\delta_\partial(x) := \min(x, 1-x)$), and applying Cauchy--Schwarz in $n$ with weight $s_{n,k}^{5/2}$ gives
\[
\begin{aligned}
\|u_x(x,\cdot)\|_{L^2_y}^2 &\le 2 \delta_\partial(x)^2\sum_{k\neq 0}\left(\sum_{n=1}^\infty \frac{k^2(n\pi)^2}{s_{n,k}^{5/2}}\right)\left(\sum_{n=1}^\infty s_{n,k}^{5/2}|\hat{\phi}_{n,k}|^2\right) \\
&\le 2 C_S \delta_\partial(x)^2\|\tilde{\zeta}\|\|\nabla\tilde{\zeta}\| =: \delta_\partial(x)^2 X(t)^2.
\end{aligned}
\]
On $[0, \delta]$, $\|\tilde{q}(x)\|_y \le \int_0^x \|\partial_x\tilde{q}(r)\|_y\,dr$, so Fubini yields $\int_0^\delta x\|\tilde{q}(x)\|_y\,dx \le \int_0^\delta \frac{\delta^2 - r^2}{2}\|\partial_x\tilde{q}(r)\|_y\,dr \le \sqrt{2\delta^5/15}\|\partial_x\tilde{q}\|_{L^2([0,\delta])}$. Summing both disjoint walls gives an extra $\sqrt{2}$ factor and $\|\partial_x\tilde{q}\| \le \|\nabla\vartheta\|$:
\[
\frac{1}{\delta}\left|\int_{I_\delta}\langle u_x\tilde{q}\rangle_y\,dx\right| \le \frac{2}{\sqrt{15}}\delta^{3/2} X(t)\|\nabla\vartheta(t)\|.
\]
Cauchy--Schwarz in time gives $\langle X^2\rangle_T\le2C_S\sqrt{Z_T P_T}$, since $\|\nabla\tilde\zeta\|\le\|\nabla\zeta\|$.
Absorbing $\|\nabla\vartheta\|$ into $\frac{\nu}{G}\langle\|\nabla\vartheta\|^2\rangle_T$ in~\eqref{eq:lifted_pv} yields $\limsup\Nu_T \le \frac{1}{2\delta} + \frac{\delta^3 m^2}{15}$ for all $\delta \in (0, 1/2]$, where $m := W/\nu$, $W := \sqrt{2C_S}(Z P)^{1/4}$ (with $Z := \limsup Z_T$, $P := \limsup P_T$). From~\eqref{eq:pv_equal} and~\eqref{eq:enstrophy}, $Z \le G^2/4$ and $\nu P \le \alpha G^2/16$, so $m \le \bar{m} := \frac{\sqrt{C_S}}{2} g R^{1/4}$ ($g = G/\nu, R = \alpha/\nu$). Substituting $m \le \bar{m}$ before optimizing $\delta$:
\begin{itemize}
\item For $\bar{m} \ge \sqrt{40}$, optimal $\delta_* = (5/2)^{1/4}/\sqrt{\bar{m}} \le 1/2$ yields $\Nu \le A\sqrt{\bar{m}}$ with $A := \frac{2}{3}(2/5)^{1/4}$, giving $C_D = A(2\sqrt{3\pi})^{-1/2} = \frac{2}{3}(30\pi)^{-1/4}$.
\item For $\bar{m} < \sqrt{40}$ ($g R^{1/4} < \sqrt{480\pi}$), if $R>1$ then $g<\sqrt{480\pi}<4\pi^2$ and Lemma~\ref{lem:energy_decay} applies. If $0 < R \le 1$, take $\varepsilon = R^2$ in Theorem~\ref{thm:dome}(2): dividing by $\alpha^2$ requires $R^2 g^2 k^2 + (1+R^2)^2 < 4(s+R)(s^2+R)$. Since $R^2 g^2 = R^{3/2}(g R^{1/4})^2 \le 480\pi$, $s^3 \ge \frac{27}{4}\pi^4 k^2$, and $s \ge \pi^2$, we have $480\pi k^2 + 4 \le (\frac{1920}{27\pi^3} + \frac{4}{\pi^6})s^3 < 2.30 s^3 < 4(s+R)(s^2+R)$ for every $L_y > 0$, proving global exponential stability ($\Nu \equiv 1$) and establishing~\eqref{eq:wd_mhw}.
\item For~\eqref{eq:wd_coupled}, optimize with $m$ itself.
The two choices of $\delta$ above give
$\overline{\Gamma}/(\nu G)\le A\sqrt m$ (for $0\le m<\sqrt{40}$
use $\delta=1/2$ and $m^2/120\le A\sqrt m$).
Since $\langle\tilde\phi,\tilde\zeta\rangle=-\|\nabla\tilde\phi\|^2$,
\eqref{eq:enstrophy} and~\eqref{eq:A2} give
\[
\begin{aligned}
\nu P_T
 &\le -\alpha\langle w,\tilde\zeta\rangle_T
       +\frac{\|\zeta(0)\|^2}{2T}\\
 &\le \sqrt{\alpha}\,\big(G\Gamma_T+E(0)/T\big)^{1/2}
       Z_T^{1/2}+\frac{\|\zeta(0)\|^2}{2T}.
\end{aligned}
\]
The radicand bounds $\alpha\langle\|w\|^2\rangle_T$ from above.
Taking upper limits gives
$\nu P\le\sqrt{\alpha G\overline{\Gamma} Z}
\le\frac12\sqrt\alpha\,G^{3/2}\sqrt{\overline{\Gamma}}$.
Hence
\[
\overline{\Gamma}\le A G\sqrt{\nu}(2C_S)^{1/4}(ZP)^{1/8}
\le A(2C_S)^{1/4}2^{-3/8}
 \nu^{3/8}\alpha^{1/16}G^{23/16}\overline{\Gamma}^{1/16}.
\]
For $\overline{\Gamma}>0$ divide by $\overline{\Gamma}^{1/16}$ and raise to $16/15$
to obtain~\eqref{eq:wd_coupled}. The case $\overline{\Gamma}=0$ is immediate. \qed
\end{itemize}

\Needspace{6\baselineskip}
\subsection{Proof of Theorem~\ref{thm:unequal_basic}}
\label{app:A7}

\paragraph{1. Stress-free and no-slip global cap~\eqref{eq:unequal_global}.}
At no-slip walls $\phi=\partial_x\phi=0$, so the boundary term
$\zeta\partial_x\phi-\phi\partial_x\zeta$ vanishes even when
$\zeta$ does not. Thus $\langle-\phi,\Delta\zeta\rangle=-\|\zeta\|^2$.
The time term gives $\tfrac12 d\|\nabla\phi\|^2/dt$ and the
advective term vanishes by incompressibility, impermeability and
$\mathbf u\cdot\nabla\phi=0$. Hence~\eqref{eq:A1} still holds.
With fixed wall densities the same density tests therefore
give~\eqref{eq:lifted_energy}.
For any smooth $\phi$ with $\phi|_{x=0,1} = 0$, $\phi_{yy}|_{x=0,1} = 0$, so integrating $\langle\phi_{xx}, \phi_{yy}\rangle = \langle\phi_{xy}, \phi_{xy}\rangle$ by parts twice has zero boundary trace under both stress-free ($\phi = \phi_{xx} = 0$) and no-slip ($\phi = \phi_x = 0$) walls. Hence $\|\Delta\phi\|^2 = \|\phi_{xx}\|^2 + 2\|\phi_{xy}\|^2 + \|\phi_{yy}\|^2 \ge 4\|\phi_{xy}\|^2 = 4\|\partial_x u_x\|^2$. Taking piecewise-linear $\tau_\delta \in H^1(0,1)$ ($\tau_\delta' = -G/(2\delta)$ on $I_\delta$) in~\eqref{eq:lifted_energy} gives $2|\langle\tau_\delta' u_x, \theta\rangle| \le \frac{2G\delta}{\pi^2}\|\nabla\theta\|\|\Delta\phi\|$, absorbed into $D\|\nabla\theta\|^2 + \mu\|\Delta\phi\|^2$ whenever $G\delta/\pi^2 \le \sqrt{D\mu}$. Choosing $\delta = \min(\frac{1}{2}, \pi^2\sqrt{D\mu}/G)$ gives $\limsup\Nu_T \le \frac{1}{2\delta} = \max(1, G/(2\pi^2\sqrt{D\mu}))$ for all $\alpha \ge 0$ and $L_y > 0$.

\paragraph{2. Perturbative bound~\eqref{eq:C_norm}--\eqref{eq:unequal_pert}.}
By~\eqref{eq:skew_flux}, $\Gamma_T = \langle w, \mathcal{K}\tilde{q}\rangle_T \le C_{\mathcal{K}} u Q_T^{1/2}$, where $u := \langle\|w\|^2\rangle_T^{1/2}$, $v := \langle\|\nabla n\|^2\rangle_T^{1/2}$, and $C_{\mathcal{K}} = (2\sqrt{1+\pi^2})^{-1} \ge \|\mathcal{K}\|_{L^2\to L^2}$. By~\eqref{eq:A2}, $\alpha u^2 + D v^2 \le G\Gamma_T + E(0)/T$. Inserting the intermediate overshoot-gradient bound $Q_T^{1/2} \le \frac{G}{2} + d v + o(1)$ from Appendix~\ref{app:A1}(4) into $\Gamma_T \le C_{\mathcal{K}} u Q_T^{1/2}$ and applying joint AM--GM $u v \le \frac{1}{2\sqrt{\alpha D}}(\alpha u^2 + D v^2)$ yields
\[
\Gamma_T \le \frac{C_{\mathcal{K}} G}{2\sqrt{\alpha}}\sqrt{G\Gamma_T + E(0)/T} + \frac{C_{\mathcal{K}} d G}{2\sqrt{\alpha D}}\left(\Gamma_T + \frac{E(0)}{GT}\right) + o(1).
\]
With $\eta_{\mathrm{sharp}} := C_{\mathcal{K}} d G/(2\sqrt{\alpha D}) < 1$, passing to $T \to \infty$ along a maximizing sequence gives $(1 - \eta_{\mathrm{sharp}})\overline{\Gamma} \le \frac{C_{\mathcal{K}} G^{3/2}}{2\sqrt{\alpha}}\sqrt{\overline{\Gamma}}$, whence $\overline{\Gamma} \le C_{\mathcal{K}}^2 G^3/[4\alpha(1 - \eta_{\mathrm{sharp}})^2]$ and~\eqref{eq:unequal_pert}.

\paragraph{Kinetic--PV variant.}
For stress-free walls use the kinetic balance~\eqref{eq:A1}
as in Appendix~\ref{app:A4}, now with
$M_{j,k}=\mu s_{j,k}^2+\alpha(1+s_{j,k})$.
When $X>0$ put $\bar t=Y/X$ as before. Then
$\sqrt{XY}=X\sqrt{\bar t}$ and $X m_\mu(\bar t)\le Q_T$,
where $m_\mu(t)=\mu(\pi^2+t)^2+\alpha(1+\pi^2+t)$.
The same square completion and Jensen estimate yield
\[
 |\Gamma_T|\le\tfrac\alpha2\sqrt{XY}
       +\sqrt{YK(0)/T}\le K_{\mathrm{new}}Q_T+o(1).
\]
Indeed $Y\le Q_T/(\mu\pi^2)$ and $Q_T$ is bounded by
Lemma~\ref{lem:identities}. If $X=0$ the flux vanishes.
Taking upper limits along $\Gamma_T\to\overline{\Gamma}$ and using
\eqref{eq:pv_unequal} gives
\[
 \sqrt{\overline{\Gamma}}\le\sqrt{K_{\mathrm{new}}}
       \left(G/2+d\sqrt{G\overline{\Gamma}/D}\right).
\]
For $\eta_{\mathrm{kin}}=d\sqrt{K_{\mathrm{new}}G/D}<1$,
move the last term to the left, square and divide by $DG$.
Thus $\limsup\Nu_T\le1+K_{\mathrm{new}}G/
[4D(1-\eta_{\mathrm{kin}})^2]$. \qed

\subsection{Proof of Theorem~\ref{thm:unequal_wallstrain}}
\label{app:A8}

Theorem~\ref{thm:unequal_basic}(1) bounds the flux. Choose $T_m\to\infty$ such that $\Gamma_{T_m}\to\overline{\Gamma}$, where $\overline{\Gamma}=\limsup_{T\to\infty}\Gamma_T$.
\begin{enumerate}
\item \emph{Lifted energy on $N = \tau_\delta + \theta$.} Using piecewise-linear $\tau_\delta \in H^1(0,1)$ ($\tau_\delta' = -G/(2\delta)$ on $I_\delta$, $\tau_\delta \in [0, G]$, so $F(T) \le G^2$ uniformly in $\delta$) in~\eqref{eq:lifted_energy} eliminates $(\mu - D)\Delta n$ and yields
\[
G\Gamma_T + D\langle\|\nabla\theta\|^2\rangle_T \le D G^2\left(\frac{1}{2\delta} - 1\right) + \frac{G}{\delta}\left\langle\int_{I_\delta}|\langle u_x\tilde{\theta}\rangle_y|\,dx\right\rangle_T + O(1/T).
\]
\item \emph{Kinematic wall strain and Fubini on $\tilde{\theta}$.} Because the velocity estimate $\|u_x(x,\cdot)\|_y \le \delta_\partial(x)X(t)$ ($X^2 = \frac{2}{3\pi}\|\tilde{\zeta}\|\|\nabla\tilde{\zeta}\|$) is purely kinematic and $\tilde{\theta}|_{x=0,1} = 0$, Appendix~\ref{app:A6} gives $\frac{1}{\delta}\int_{I_\delta}|\langle u_x\tilde{\theta}\rangle_y|\,dx \le \frac{2}{\sqrt{15}}\delta^{3/2} X(t)\|\nabla\theta(t)\|$. Absorbing $\|\nabla\theta\|$ into $\frac{D}{G}\langle\|\nabla\theta\|^2\rangle_T$ yields $\frac{\Gamma_T}{DG} \le (\frac{1}{2\delta} - 1) + \frac{\delta^3 m_{D,T}^2}{15} + O(1/T)$ for all $\delta \in (0, 1/2]$, where $m_{D,T} := W_T/D$, $W_T := \langle X^2\rangle_T^{1/2}$.
Here set $W=\limsup_{m\to\infty}W_{T_m}$ and
$Q=\limsup_{m\to\infty}Q_{T_m}$ along the same sequence.
Both are finite by Lemma~\ref{lem:identities} and Cauchy--Schwarz.
In particular~\eqref{eq:pv_unequal} gives
$\sqrt Q\le G/2+d\sqrt{G\overline{\Gamma}/D}$.
First pass to the upper limit at each fixed
$\delta$, so the bound for $\overline{\Gamma}/(DG)$ contains $m_D=W/D$.
For $m_D\ge\sqrt{40}$ take $\delta=(5/2)^{1/4}/\sqrt{m_D}$.
Otherwise take $\delta=1/2$ and use $m_D^2/120\le A\sqrt{m_D}$.
Both give $\overline{\Gamma}\le AG\sqrt{DW}$.
\item \emph{$\mu$-enstrophy balance and projected wall-clipped PV bound.} Lemma~\ref{lem:identities}(4) gives $Z_T \le Q_T + o(1)$ and $\mu P_T \le \frac{\alpha}{4}Q_T + o(1)$, so $W_T \le \frac{1}{\sqrt{3\pi}} R_\mu^{1/4}\sqrt{Q_T} + o(1)$ ($R_\mu := \alpha/\mu$). Combining with~\eqref{eq:pv_unequal} and squaring $\overline{\Gamma} \le A G\sqrt{D W}$ before splitting $\sqrt{Q}$ yields $\overline{\Gamma}^2 \le a^2 + b^2\sqrt{\overline{\Gamma}}$, with $a := C_D D^{1/2} R_\mu^{1/8} G^{3/2}$ and $b := A(3\pi)^{-1/4} D^{1/4} R_\mu^{1/8} d^{1/2} G^{5/4}$.
\item \emph{Solving the flux inequality.} If $\overline{\Gamma} \le a$, \eqref{eq:thm7_gamma} is immediate. If $\overline{\Gamma} > a$, then $(\overline{\Gamma} - a)(\overline{\Gamma} + a) \le b^2\sqrt{\overline{\Gamma}}$: using $\overline{\Gamma} + a \ge 2\sqrt{\overline{\Gamma} a}$ gives $\overline{\Gamma} - a \le b^2/(2\sqrt{a})$, while using $\overline{\Gamma} + a > \overline{\Gamma} \ge \sqrt{\overline{\Gamma}}\sqrt{\overline{\Gamma} - a}$ gives $(\overline{\Gamma} - a)^{3/2}\sqrt{\overline{\Gamma}} \le b^2\sqrt{\overline{\Gamma}} \implies \overline{\Gamma} - a \le b^{4/3}$. Dividing by $DG$ and adding $1$ establishes~\eqref{eq:thm7_nu} with $C_{\neq} = [A(3\pi)^{-1/4}]^{4/3} = [32/(1215\pi)]^{1/3}$. \qed
\end{enumerate}

\Needspace{6\baselineskip}
\subsection{Proofs of Theorem~\ref{thm:onset} and Corollary~\ref{cor:interp}}
\label{app:A9}

\paragraph{Proof of Theorem~\ref{thm:onset}.}
Fix $\alpha, \nu, L_y > 0$ and $r \in (0, 1)$ ($a_E^0 = 1-r$, $a_q^0 = r$, $c_\phi = 1$), with $G_E(r) = \inf_{j\ge 1, k > 0} G_{\mathrm{NL}}(j,k;r)$. The first radial block is the only one that can lose coercivity at the threshold. Its coupling to the third block costs order $\eta^2$ after absorption. We choose the first block's margin to cover that cost, and then specify an interval on which the construction works.
\begin{enumerate}
\item \emph{Exact factorization, strict radial monotonicity, and spectral gap.} Expanding the $2\times 2$ dissipation determinant of $\mathcal{Q}_k$ (Appendix~\ref{app:B1}) at $s_j(k) = j^2\pi^2 + k^2$ gives
\begin{align*}
\det_{\mathrm{diss}}(s; r) &:= (\nu s + a_E^0\alpha)\big((a_E^0 + a_q^0 s)\nu s^2 + a_E^0\alpha\big) - (a_q^0\nu s^2 - a_E^0\alpha)^2 \\
&\equiv a_E^0\nu s(1 + a_q^0 s)\big[\nu s^2 + \alpha(1+s)\big] \equiv \frac{k^2}{4}G_{\mathrm{NL}}(j,k;r)^2.
\end{align*}
The determinant increases strictly with $s$. Thus at fixed $k$ only $j=1$ can realize $G_E$. Since $G_{\mathrm{NL}}(j,k;r)^2\ge4a_E^0a_q^0\nu^2 s_j(k)^3\to\infty$ as $j+k\to\infty$, only finitely many modes have squared threshold at most $2G_E^2$. Consequently there exist $\delta_0\in(0,1]$ and $K_0>0$ such that $G_{\mathrm{NL}}(j,k;r)^2\ge(1+\delta_0)G_E^2$ for $j\ge2$ and $G_{\mathrm{NL}}(1,k;r)^2\ge2G_E^2$ for $k>K_0$.
\item \emph{Block-diagonal plus off-diagonal split.} With $a_E = a_E^0/\Delta G$, $a_q = a_q^0/\Delta G$, $\lambda = G/\Delta G - 1$, $c_\zeta = \gamma_{\max} = 0$, and~\eqref{eq:thm8_profiles}, dividing $\mathcal{Q}_k$ by $\beta := 1/\Delta G$ yields $\frac{1}{\beta}\mathcal{Q}_k = \mathcal{D}_k + \mathcal{O}_k$, where $\mathbf{M}(\cos 2\pi x)$ has $(1,1)$ entry $-1/2$, diagonal $0$ for $j \ge 2$, and off-diagonal $+1/2$ for $|j - m| = 2$. The diagonal mixed entry after multiplication by $\Delta G$ is
\[
 a_q^0\nu s_j^2-a_E^0\alpha
 +ik\left[\frac{G+\Delta G}{2}
 +\eta M_{jj}(\cos 2\pi x)\right].
\]
Indeed $(V-U)\Delta G=G+\eta\cos(2\pi x)-(G-\Delta G)/2$ since $a_E^0+a_q^0=1$. The entries with $|j-m|=2$ belong to $\mathcal O_k$. Thus $\mathcal{D}_k = \bigoplus_{j=1}^\infty H_{k,j}$ has $a_j = \nu s_j + a_E^0\alpha$, $b_j = (a_E^0 + a_q^0 s_j)\nu s_j^2 + a_E^0\alpha$, effective gradient $G_{\mathrm{eff},1} = G + \Delta G - \eta = G_E - \varepsilon$ ($\varepsilon := \eta - 2\Delta G > 0$) on $j = 1$, and $G_{\mathrm{eff},j} = G_E + 2\Delta G$ on $j \ge 2$.
\item \emph{Uniform coercivity.} Put $\chi(s)=\det_{\mathrm{diss}}(s;r)/(a(s)b(s))$. This function is continuous and positive on $[\pi^2,\infty)$ with limit $a_E^0>0$, so $\sigma_0=\inf\chi>0$. We use $0<\varepsilon\le2\Delta G\le\delta_0 G_E/5$ from step~5.
For $S=\diag(a_j,b_j)$ let $M=S^{-1/2}H_{k,j}S^{-1/2}$.
The squared modulus of the mixed entry adds
$k^2G_{\mathrm{eff},j}^2/4$ to the squared real part. Hence
\[
 \det M=\chi(s_j)\left(1-
 \frac{G_{\mathrm{eff},j}^2}{G_{\mathrm{NL}}(j,k;r)^2}\right).
\]
For $j\ge2$, $2\Delta G\le\delta_0 G_E/5$ and the spectral gap
bound the fraction by
$(1+\delta_0/5)^2/(1+\delta_0)\le1-\delta_0/4$.
For $j=1$, $k>K_0$, the fraction is at most $1/2$ since
$0<\varepsilon\le2\Delta G\le G_E$ and
$G_{\mathrm{NL}}(1,k;r)^2\ge2G_E^2$.
Thus $\det M\ge\sigma_0\delta_0/4$ on the non-critical set.
The Hermitian matrix $M$ has unit diagonal, so
\[
 \lambda_{\min}(M)=1-\sqrt{1-\det M}
 \ge 1-\sqrt{1-\sigma_0\delta_0/4}=:\kappa_{\mathrm{nc}}.
\]
Consequently $H_{k,j}\succeq\kappa_{\mathrm{nc}}S$ there.
\item \emph{Absorption of the off-diagonal terms.} Couplings between non-critical blocks use at most half the coercivity of each such block. For $0<k\le K_0$ we reserve the other half at $j=3$ for the pair $(1,3)$.
Fix $k>0$, write $h=\Delta G$, $\kappa=\kappa_{\mathrm{nc}}$,
$r=a_q^0$, and suppress hats on the amplitudes. For $\ell=j+2$,
the pair $(j,\ell)$ contributes to the scaled form the term
\[
 2\RePart\left\{\frac{ik\eta}{2}
 \left[\overline{\theta_j}\phi_\ell+\overline{\theta_\ell}\phi_j
 +r(s_j-s_\ell)\overline{\phi_j}\phi_\ell\right]\right\}.
\]
Indeed the two slope perturbations add with total weight one
in the mixed block, and the last term is the commutator
in~\eqref{eq:B2}. Its pairwise absolute value is bounded by
\[
 k\eta\left(|\theta_j\phi_\ell|+|\theta_\ell\phi_j|
      +4\pi^2 r(j+1)|\phi_j\phi_\ell|\right).
\]
Put $U_j=\sqrt{a_j}|\theta_j|$, $V_j=\sqrt{b_j}|\phi_j|$.
Using $a_j\ge\nu s_j$, $b_j\ge r\nu s_j^3$,
$s_j\ge 2\pi jk$ and $s_j\ge\pi^2 j^2$ gives
\[
 \max\left\{\frac{k}{\sqrt{a_j b_\ell}},
             \frac{k}{\sqrt{a_\ell b_j}}\right\}
 \le\frac{1}{2\pi^3\nu\sqrt r},\qquad
 \frac{4\pi^2 r(j+1)k}{\sqrt{b_j b_\ell}}
 \le\frac{2(j+1)}{\pi^3\nu(j\ell)^{5/2}}
 \le\frac{2}{\pi^3\nu}.
\]
For example, $\sqrt{s_j s_\ell^3}\ge\sqrt{s_j s_\ell}\,s_\ell
\ge 2\pi^3 k$ and $s_j^3\ge 2\pi^5 j^5 k$.
Let $\eta_0=\frac{\kappa}{4}\min\{2\pi^3\nu\sqrt r,\pi^3\nu/4\}$.
For $\eta\le\eta_0$ each pair of non-critical blocks costs at most
\[
 \frac{\kappa}{4}(U_j V_\ell+U_\ell V_j+V_jV_\ell)
 \le\frac{\kappa}{8}
 (U_j^2+U_\ell^2+2V_j^2+2V_\ell^2).
\]
Each index has at most two neighbours, so these pairs use at most
$\kappa(U_j^2+V_j^2)/2$ per non-critical index.

For $k\le K_0$ only the pair $(1,3)$ remains. Applying
$xy\le d y^2+x^2/(4d)$ three times yields
\[
\begin{aligned}
 k\eta|\theta_1\phi_3|
 &\le \tfrac{\kappa}{4} V_3^2+
 \frac{k^2\eta^2}{\kappa b_3}|\theta_1|^2,\\
 k\eta|\theta_3\phi_1|
 &\le \tfrac{\kappa}{2} U_3^2+
 \frac{k^2\eta^2}{2\kappa a_3}|\phi_1|^2,\\
 8\pi^2 r k\eta|\phi_1\phi_3|
 &\le \tfrac{\kappa}{4} V_3^2+
 \frac{64\pi^4 r^2 k^2\eta^2}{\kappa b_3}|\phi_1|^2.
\end{aligned}
\]
These use the remaining half of the reserve at $j=3$.
Since $a_3,b_3$ increase with $k$, the cost at $j=1$ is at most
$k^2\eta^2 C_1(|\theta_1|^2+|\phi_1|^2)/\kappa$, where
\[
 C_1=\max\left\{\frac1{b_3(0)},
 \frac1{2a_3(0)}+\frac{64\pi^4r^2}{b_3(0)}\right\}.
\]
For $0<\varepsilon\le G_E$, the first block has determinant at least
$k^2[G_E^2-(G_E-\varepsilon)^2]/4\ge k^2G_E\varepsilon/4$.
Dividing by the trace gives a lower bound on its smallest eigenvalue
of $k^2G_E\varepsilon/[4(a_1(K_0)+b_1(K_0))]$.
Thus $\varepsilon=K_8\eta^2$ suffices with
\[
 K_8=\frac{4[a_1(K_0)+b_1(K_0)]C_1}{\kappa G_E}.
\]
\item \emph{Choice of interval and objective.} Take
\[
 \Delta_0=\min\left\{\frac{\delta_0G_E}{10},
                  \frac{1}{8K_8},\frac{\eta_0}{4}\right\}.
\]
For $0<h\le\Delta_0$, the smaller root in~\eqref{eq:thm8_profiles}
satisfies $\eta=4h/(1+\sqrt{1-8K_8 h})\le4h$, hence
$0<\varepsilon=\eta-2h=K_8\eta^2\le 2h\le G_E$.
These choices also ensure $\eta\le\eta_0$ and
$2h\le\delta_0 G_E/5$. The form is therefore nonnegative on finite
sine sums and, by density, on the stated form domain.
Since $a_E+a_q=1/h$ and $\lambda=G/h-1$, $D_{\mathrm{den}}=1$.
Both squared slopes integrate to $G^2+\eta^2/2$ by orthogonality.
Since the nonconstant slope cost is
$(a_E+a_q)\eta^2/2=\eta^2/(2h)$, \eqref{eq:master_ineq}
gives~\eqref{eq:thm8_bound}.

At fixed $r$, evaluating the ratio defining $\sigma_0$ at $s=\pi^2$
gives $\sigma_0=O(R^{-1})$ since the determinant is
$O(\nu^2 R)$ there and $a b$ is of order $\nu^2 R^2$.
Thus $\kappa_{\mathrm{nc}}\le\delta_0\sigma_0/4=O(R^{-1})$
and this choice of $\Delta_0$ is $O(\nu/R)$.

\end{enumerate}

\paragraph{Proof of Corollary~\ref{cor:interp}.}
Fix $\alpha = 10$, $\nu = 10^{-3}$, $L_y = 2\pi$, $G_0 = 2.85$, $G_1 = 3.2$, and hold $(a_E, a_q, c_\phi = 1, p)$ fixed from certificate $\mathcal{C}_2$ ($c = a_q/a_E \in (4/5, 401/500)$, $a_E > 6$, $\gamma_1 < 5\times 10^{-9}$, $p(x) = 1 - \frac{91}{101}\cos(2\pi x) < 2$).
Let $\gamma_1=101101/25000000000000$ be the variance multiplier
of $\mathcal C_2$ in its archived normalization. Write
$\mathcal Q_i$ for the non-zonal sum $2\sum_{k>0}\mathcal Q_k$
at endpoint $i=0,1$, distinguishing endpoint labels from wavenumbers.
Use $\mathcal C_2$ at $G_1$. At $G_0$ take
$\tau'_0=-G_0$, $\sigma'_0=G_0$, $\lambda_0=(a_E+a_q)G_0$,
$\gamma_0=0$. Then $D_{\mathrm{den},0}=0$.
We use this form only for stability and interpolation, without
dividing by its denominator. With $r=a_q/(a_E+a_q)$,
\[
\begin{aligned}
\mathcal D_{\mathrm{diss}}
 &=a_E[\nu(\|\nabla\tilde n\|^2+\|\tilde\zeta\|^2)
          +\alpha\|w\|^2]+a_q\nu\|\nabla\tilde q\|^2,\\
\mathcal Q_0&=\mathcal D_{\mathrm{diss}}-(a_E+a_q)G_0\Gamma .
\end{aligned}
\]
Drop the positive finite-$R$ term from~\eqref{eq:gnl} and use $\pi^2>493/50$, $c>4/5$ and $1+c<901/500$. By monotonicity in $s$, $G_{\mathrm{NL}}(j,k;r)^2/(\alpha\nu)\ge L(k^2)$ for all positive integers $j,k$, where $L(t)=4s[1+\frac45(1+s)](1+s)/[(901/500)^2t]$ and $s=493/50+t$. Strict convexity for $t>0$ and the values $L(1)>1400$, $816<L(4)<830$, $L(9)>850$ give $\min_{k\in\mathbb N_{\ge1}}L(k^2)=L(4)>816>28.5^2$.
Modewise AM--GM and~\eqref{eq:orth_diag} give
\[
\begin{aligned}
\mathcal Q_0 &\ge (1-28.5/\sqrt{816})\mathcal D_{\mathrm{diss}}
              \ge\mathcal D_{\mathrm{diss}}/500,\\
\mathcal D_{\mathrm{diss}} &\ge (9/10)a_E\nu\|\tilde q\|^2
             \ge 5.4\times10^{-3}\|\tilde q\|^2 .
\end{aligned}
\]
Thus $\mathcal Q_0\ge10^{-5}\|\tilde q\|^2
\ge\gamma_1\langle p\tilde q^2\rangle$.
For $0<G\le G_0$ the corresponding form is the convex combination
$(1-G/G_0)\mathcal D_{\mathrm{diss}}+(G/G_0)\mathcal Q_0$.
Restoring the full zonal dissipation in the balance for $V_r$
and using Poincar\'e gives
$V_r'\le-(2\nu\pi^2/500)V_r$.
Consequently $\Gamma(t)$ decays exponentially and $\Nu_T\to1$.

For $G \in (G_0, G_1]$, put $\rho := (G - G_0)/(G_1 - G_0) \in (0, 1]$, linearly interpolate $\tau'_\rho = (1-\rho)\tau'_0 + \rho\tau'_1$, $\sigma'_\rho = (1-\rho)\sigma'_0 + \rho\sigma'_1$, $\lambda_\rho = (1-\rho)\lambda_0 + \rho\lambda_1$, and set $\gamma_\rho := \rho^2\gamma_1$. Because $(n, q)$ coordinates in~\eqref{eq:B3} are independent of $G$ and $\mathcal{Q}$ is affine in $(\tau', \sigma', \lambda, \gamma_{\max})$,
\[
\mathcal{Q}_\rho = (1-\rho)\mathcal{Q}_0 + \rho\mathcal{Q}_1 - \rho(1-\rho)\gamma_1\langle p\tilde{q}^2\rangle = (1-\rho)\big[\mathcal{Q}_0 - \rho\gamma_1\langle p\tilde{q}^2\rangle\big] + \rho\mathcal{Q}_1 \ge 0.
\]
Zonal squares remain nonnegative, wall integrals equal $-G$ and $+G$, and $D_{\mathrm{den},\rho} = \rho D_{\mathrm{den},1} > 0$ ($D_{\mathrm{den},1} := (a_E + a_q)G_1 - \lambda_1$). Writing $V := \frac{1}{2}(a_E\sum a_\ell^2 + a_q\sum b_\ell^2)$ for the nonconstant slope cost at $G_1$, the excess numerator is $\rho^2 V + \rho^2\gamma_1 G^2/(4\nu)$, so dividing by $G\cdot\rho D_{\mathrm{den},1}$ and using $G \le G_1$ on the second term yields
\[
\begin{aligned}
\Nu_T - 1 &\le \rho\left(\frac{V}{G D_{\mathrm{den},1}} + \frac{\gamma_1 G}{4\nu D_{\mathrm{den},1}}\right) + o(1) \\
&\le \rho\,\frac{G_1}{G}\left(\frac{V}{G_1 D_{\mathrm{den},1}} + \frac{\gamma_1 G_1}{4\nu D_{\mathrm{den},1}}\right) + o(1) = \rho\,\frac{G_1}{G}(U_1 - 1) + o(1),
\end{aligned}
\]
establishing~\eqref{eq:cor_interp}. \qed

\small
\section{Modal positivity and certification}
\label{app:modal}

\subsection{Sine-Basis Multiplication Matrix and \texorpdfstring{$(\theta, \phi)$}{(theta, phi)} Hermitian Blocks}
\label{app:B1}

On $\Omega = (0, 1)\times\mathbb{T}_{2\pi}$ under the two-sided real-field Fourier convention~\eqref{eq:fourier_conv}, expand each non-zonal poloidal mode $k \in \mathbb{Z}_{\ge 1}$ in the orthonormal radial sine basis $e_j(x) = \sqrt{2}\sin(j\pi x)$ ($j \ge 1$), with diagonal Laplacian matrix $\mathbf{S}_k := \diag(s_j(k))$ ($s_j(k) := j^2\pi^2 + k^2$). For any finite-band cosine profile $f(x) = c_0 + \sum_{\ell=1}^{P_f} c_\ell\cos(\ell\pi x)$, its exact real symmetric sine-basis multiplication matrix $\mathbf{M}(f)$ has entries
\begin{equation}
\label{eq:B1}
M_{jm}(f) := \int_0^1 f(x)\,2\sin(j\pi x)\sin(m\pi x)\,dx = c_0\delta_{jm} + \frac{1}{2}\sum_{\ell=1}^{P_f} c_\ell\big(\delta_{|j-m|,\ell} - \delta_{j+m,\ell}\big),
\end{equation}
vanishing identically for $|j - m| > P_f$. Set $\mathbf{M}_\tau := \mathbf{M}(\tau')$, $\mathbf{M}_\sigma := \mathbf{M}(\sigma')$, and $\mathbf{M}_p := \mathbf{M}(p)$, and normalize complex amplitudes $(\hat{\theta}, \hat{\phi})$ so that $\|\theta_k\|_2^2 = \sum|\hat{\theta}_j|^2$, $\|\phi_k\|_2^2 = \sum|\hat{\phi}_j|^2$, and $\Gamma_k = \RePart(\hat{\theta}^*(-ik I)\hat{\phi})$ (with conjugate pair $\{+k, -k\}$ contributing $2\|\hat{\theta}_k\|_2^2$ and $\Gamma_{\pm k} = 2\Gamma_k$).

Write $\mathcal Q_k=(\hat\theta^*,\hat\phi^*)\mathbf H_k(\hat\theta,\hat\phi)^T$. The term from the PV profile in~\eqref{eq:B3} illustrates the origin of the commutator.
Write $\theta,\phi$ for the radial coefficient
vectors of one positive Fourier mode. Its PV wall term is
\[
\begin{aligned}
 2a_q\RePart[(-\mathbf S_k\phi-\theta)^*
                 \mathbf M_\sigma(-ik\phi)]
 &=2a_q\RePart[ik\theta^*\mathbf M_\sigma\phi]\\
 &\quad+ik a_q\phi^*(\mathbf S_k\mathbf M_\sigma
                      -\mathbf M_\sigma\mathbf S_k)\phi .
\end{aligned}
\]
The sign follows from $u_x=-\partial_y\phi$ and Hermitian
symmetrization. The resulting blocks are
\begin{equation}
\label{eq:B2}
\begin{aligned}
H_k^{(\theta\theta)} &= a_E(\nu\mathbf{S}_k + \alpha I) + a_q\nu\mathbf{S}_k + \gamma_{\max}\mathbf{M}_p, \\
H_k^{(\phi\phi)} &= a_E\big(c_\phi\nu\mathbf{S}_k^2 + c_\phi\alpha I\big) + (a_q + c_\zeta)\nu\mathbf{S}_k^3 + c_\zeta\alpha\mathbf{S}_k + i k\,a_q(\mathbf{S}_k\mathbf{M}_\sigma - \mathbf{M}_\sigma\mathbf{S}_k) + \gamma_{\max}\mathbf{S}_k\mathbf{M}_p\mathbf{S}_k, \\
H_k^{(\theta\phi)} &= -\frac{a_E\alpha(1 + c_\phi)}{2}I - \frac{c_\zeta\alpha}{2}\mathbf{S}_k - i k\left(a_E\mathbf{M}_\tau - a_q\mathbf{M}_\sigma + \frac{\lambda}{2}I\right) + a_q\nu\mathbf{S}_k^2 + \gamma_{\max}\mathbf{M}_p\mathbf{S}_k.
\end{aligned}
\end{equation}
For a sign check take $\hat\phi_1=1$, $\hat\phi_2=i$,
all other amplitudes zero and $M_{12}(\sigma')=1$.
The commutator contributes
$2\RePart[ik a_q(s_1-s_2)i]=2ka_q(s_2-s_1)$.
For a second check take $a_E=c_\phi=1$,
$a_q=c_\zeta=\gamma_{\max}=0$, $\tau'=-G$ and $\lambda=G$.
The drive term is
\[
 2\RePart\{\hat\theta^*[-ik(-G+G/2)]\hat\phi\}=-G\Gamma_k .
\]
Thus the form is modal dissipation minus $G\Gamma_k$.
After summing conjugate pairs and restoring zonal dissipation
we obtain $-dE/dt$ by~\eqref{eq:A2}. Nonlinear transfer can
redistribute energy between modes. This substitution checks
the sign only, since $D_{\mathrm{den}}=0$.

\subsection{Well-Conditioned \texorpdfstring{$(n, q)$}{(n, q)} Coordinate Form}
\label{app:B2}

The interval checks use the density and PV form~\eqref{eq:B3} from Section~\ref{sec:sdp_formulation}. Substituting $\phi=-\mathbf S_k^{-1}(n+q)$ and $\zeta=n+q$ in~\eqref{eq:B2} separates the density and PV diffusion terms without subtracting nearly equal sixth-order blocks. The mean parts of $U$ and $V$ are $U_0=-a_EG+\lambda/2$ and $V_0=a_qG$.

At fixed $c_\phi$ the resistive term is linear in $a_E$. The cross-term $c_\zeta\alpha\RePart\langle n,n+q\rangle$ can have either sign. The negative control in \texttt{master\_arb\_v2.py -{}-test} checks this point.

\subsection{Closed-Form Radial (\texorpdfstring{$j > J$}{j > J}) and Poloidal (\texorpdfstring{$k > K$}{k > K}) Tail Bounds}
\label{app:tails}

On any tail block with $s \ge s_{\min} > 0$ and $|k|/s \le t$, set $N := \|n\|$, $Q := \|q\|$, $f := a_E\sum_{\ell=1}^{P_\tau}|a_\ell|$, and $h := a_q\sum_{\ell=1}^{P_\sigma}|b_\ell|$. In~\eqref{eq:B3}, constant self-terms of $2\RePart\langle U_0 n + V_0 q, i k\mathbf{S}_k^{-1}(n+q)\rangle$ vanish, constant mixed terms contribute at most $2t|U_0 - V_0|NQ$, and oscillatory terms contribute at most $2t f N^2 + 2t h Q^2 + 2t(f + h)NQ$.

The kinetic and enstrophy dissipation together contribute at least
\[
 D_{\mathrm{com}}\|n+q\|^2\ge D_{\mathrm{com}}(N^2+Q^2-2NQ),
 \qquad D_{\mathrm{com}}=a_E c_\phi\nu+c_\zeta\nu s_{\min}.
\]
All weights here are nonnegative. In the resistive term, the inverse-Laplacian square and the $n$ self-term are nonnegative. The remaining cross-term costs at most $a_E\alpha(1+c_\phi)NQ/s_{\min}$. Together these estimates give $\mathcal{Q}_k \ge A_{\mathrm{tail}} N^2 + B_{\mathrm{tail}} Q^2 - 2C_{\mathrm{tail}} N Q$, where
\begin{equation}
\label{eq:B4}
\begin{aligned}
A_{\mathrm{tail}} &:= a_E(\nu s_{\min} + \alpha) + D_{\mathrm{com}} + c_\zeta\alpha - 2 t f, \\
B_{\mathrm{tail}} &:= a_q\nu s_{\min} + \gamma_{\max} p_{\min} + D_{\mathrm{com}} - 2 t h, \\
C_{\mathrm{tail}} &:= D_{\mathrm{com}} + \frac{c_\zeta\alpha}{2} + \frac{a_E\alpha(1 + c_\phi)}{2 s_{\min}} + t\big(|U_0 - V_0| + f + h\big).
\end{aligned}
\end{equation}
Whenever $A_{\mathrm{tail}} > 0$, $B_{\mathrm{tail}} > 0$, and $A_{\mathrm{tail}} B_{\mathrm{tail}} - C_{\mathrm{tail}}^2 > 0$ in 192-bit outward-rounded Arb interval arithmetic, $\delta_{\mathrm{tail}} := (A_{\mathrm{tail}} B_{\mathrm{tail}} - C_{\mathrm{tail}}^2)/(A_{\mathrm{tail}} + B_{\mathrm{tail}}) > 0$ is a certified uniform lower bound on the smallest eigenvalue of the tail block (an independent secondary tail floor completes the enstrophy square, subtracting at most $c_\zeta\alpha^2/(4\nu s_{\min})$ from the $c_\zeta = 0$ floor).
\begin{itemize}
\item \emph{Poloidal tail ($k>K$).} With $s_{\min}=\pi^2+(K+1)^2$ and $t=(K+1)^{-1}$, a positive tail margin certifies $\mathcal Q_k\succ0$ for all $k\ge K+1$.
\item \emph{Radial tail ($j>J$, fixed $k\le K$).} With $s_{\min}=(J+1)^2\pi^2+k^2$ and $t=k/s_{\min}$, we test for a positive margin $\delta_k$.
Split the realified $(n,q)$ form at $j=J$ into the low block
$L_k$ of size $4J$, the tail block $T_k$ and the upper-right
coupling $E_k$. Since $T_k\succeq\delta_k I$, completing the
square in the tail variables bounds the Schur complement below by
\[
 L_k-E_k T_k^{-1}E_k^T
 \succeq L_k-\delta_k^{-1}E_kE_k^T .
\]
Only the tail indices $J+1,\ldots,J+P$, with
$P=\max(P_\tau,P_\sigma,P_p)$, enter $E_k$ by cosine bandwidth.
We certify strict positivity of the finite lower bound by
192-bit interval $LDL^T$ factorization.
\end{itemize}

\paragraph{A second check for B5.}
For the B5 certificate with $a_E=\lambda=0$, $a_q=1$,
$c_\zeta=1/2$ and $p=1$, a second test eliminates vorticity first.
Write $S=\mathbf S_k$, $M=\mathbf M_\sigma$, $z=n+q$,
$c=c_\zeta$ and $\gamma=\gamma_{\max}$. Substitution of $n=z-q$
in~\eqref{eq:B3} gives
\[
 \begin{gathered}
 \mathcal Q_k=z^*Cz+2\RePart(q^*Bz)+q^*D_q q,\\
 C=c[\nu S+\alpha(I+S^{-1})],\quad
 B=-c\alpha I/2+ik a_q M S^{-1},\quad D_q=a_q\nu S+\gamma I .
 \end{gathered}
\]
Completing the square in $z$ leaves $H=D_q-BC^{-1}B^*$.
Set $b=|G|+\sum_\ell |b_\ell|$, so $\|M\|\le b$.
For $q$ supported on $j>J$, $B^*q$ has indices
$m\ge m_0=\max(1,J+1-P_\sigma)$ because $M$ is banded.
With $s_q=s_{J+1}(k)$ and $s_z=s_{m_0}(k)$,
$\|B^*q\|\le(c\alpha/2+a_q b |k|/s_z)\|q\|$ and
$C\ge c(\nu s_z+\alpha)I$ on that support. Thus
\[
 q^*Hq\ge\delta\|q\|^2,\qquad
 \delta=a_q\nu s_q+\gamma-
 \frac{(c\alpha/2+a_q b\,t)^2}{c(\nu s_z+\alpha)},\qquad
 t=|k|/s_z .
\]
For $k\ge37$ the same bound holds for the entire block with
$s_q=s_z=\pi^2+37^2$ and $t=1/37$.
For $1\le k\le36$ use $J=64$ and $P_\sigma=16$.
Only $m\le J+P_\sigma$ enters the rows $j\le J$ of $BC^{-1}B^*$,
and these rows couple only through $j\le J+2P_\sigma$.
Writing $L,E$ for the low and low-to-high blocks of $H$, the checker
verifies $\delta>0$ and $L-EE^*/\delta\succ0$ by a real
$2J$-dimensional interval $LDL^T$ test. The reduced and full checks
share profile parsing, sine overlaps, realification and interval
factorization. They use different elimination and tail estimates.

\subsection{Exact Conjugate-Convexity Transfer}
\label{app:conjugate}

For a certificate at $G_*>G>0$, scale $(\tau'_*,\sigma'_*,\lambda_*)$ by $t=G/G_*$ alone. The Hermitian matrices in~\eqref{eq:B3} and~\eqref{eq:B2} retain their real part $\mathcal R_k$ while their imaginary part $i\mathcal I_k$ scales by $t$. By positivity of the original matrix and its entrywise conjugate,
\begin{equation}
\label{eq:B5}
\mathcal{Q}_k(G) = \mathcal{R}_k + i t\mathcal{I}_k = \frac{1 + t}{2}\mathcal{Q}_k(G_*) + \frac{1 - t}{2}\overline{\mathcal{Q}_k(G_*)} \succeq 0 \qquad (\forall\, k \ge 1).
\end{equation}
The new slopes integrate to $-G$ and $G$, respectively. Since $D_{\mathrm{den}}(G)=t D_{\mathrm{den}}(G_*)$, both $G D_{\mathrm{den}}$ and each numerator term in~\eqref{eq:master_ineq} scale by $t^2$. Thus $\mathcal C_1$ transfers from $G_*=253/25$ to $G=\sqrt{512/5}$ in B1, since $G_*^2-G^2=9/625>0$. \qed

\begin{table}[!t]
\centering
\caption{Replay of the five bounds in Table~\ref{tab:five_fixtures}. The B5 rows include two certificates for the same bound, an inconclusive test and a superseded bound.}
\label{tab:replay}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.19\textwidth} >{\raggedright\arraybackslash}p{0.25\textwidth}@{}}
\toprule
\textbf{Case \& Cert.} & \textbf{Archive Input \& SHA-256} & \textbf{Checker \& Tail} & \textbf{Exit, Status \& Exact Rational $\Nu \le$} \\
\midrule
\texttt{ray32-R10000}\newline ($\mathcal{C}_2$, $1.354599$) & \texttt{profiles/P51e01afeff5f.json}\newline \texttt{\tiny\seqsplit{51e01afeff5f6e53d57ba67d23a0a33e5d52ed4c8941be8ade060e2815f8bf07}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 65$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{298813656625050346524228917/220592028108955450000000000}} \\
\addlinespace[2pt]
\texttt{ray32-R100000}\newline ($\mathcal{C}_1$, $1.441141$) & \texttt{profiles/Pe1a148382394.json}\newline \texttt{\tiny\seqsplit{e1a148382394e1e6538a3197341bb57b139f482e33440366ac9052379902ccab}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 65$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{6200208761364901412996841701/4302293912141951700000000000}} \\
\addlinespace[2pt]
\texttt{ray100-R10000}\newline ($\mathcal{C}_3$, $16.847573$) & \texttt{profiles/Pe014f0fe09af.json}\newline \texttt{\tiny\seqsplit{e014f0fe09af8c9f47d91baa709985c00f4482192b039dbe763bc6ad8d494ff0}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 65$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{318864324614260056253009/18926425798995000000000}} \\
\addlinespace[2pt]
\texttt{dome-alpha1}\newline ($\mathcal{C}_4$, $5.378240$) & \texttt{profiles/P393f9360edd4.json}\newline \texttt{\tiny\seqsplit{393f9360edd4afe8ed483b806a96aa3225517af90196e7c089913682e5cb8ea0}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 65$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{1626396081919754964123969443/302403082941317450000000000}} \\
\addlinespace[2pt]
\texttt{dome-alpha01-original}\newline ($K=36$ diagnostic) & \texttt{profiles/P33427c4af154.json}\newline \texttt{\tiny\seqsplit{33427c4af15415b790225c73b3e7c4c346d2391bbfe7618bbf93c81f30aea066}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 37$) & \texttt{1} (\texttt{inconclusive}; expected poloidal-tail cutoff diagnostic) \\
\addlinespace[2pt]
\texttt{dome-alpha01-schur}\newline ($\mathcal{C}_5$, $8.253536$) & \texttt{profiles/P33427c4af154.json}\newline \texttt{\tiny\seqsplit{33427c4af15415b790225c73b3e7c4c346d2391bbfe7618bbf93c81f30aea066}} & \texttt{pv\_enstrophy\_schur.py}\newline ($k \ge 37$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{16507070211357/2000000000000}} \\
\addlinespace[2pt]
\texttt{dome-alpha01-K64}\newline ($\mathcal{C}_5$, $8.253536$) & \texttt{profiles/Pf64422e79ca0.json}\newline \texttt{\tiny\seqsplit{f64422e79ca0b0a95d85de6921d5cddd2f741099ac58b13383616dff02feb72d}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 65$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{16507070211357/2000000000000}} \\
\addlinespace[2pt]
\texttt{dome-alpha01-batch2}\newline ($9.854193$, superseded) & \texttt{profiles/Pebf45aa59451.json}\newline \texttt{\tiny\seqsplit{ebf45aa59451acf7a1e88764089c007f8937dd0f548ac5db19680e11ca073958}} & \texttt{master\_arb\_v2.py}\newline ($k \ge 65$) & \texttt{0} (\texttt{certified})\newline \texttt{\tiny\seqsplit{4015416774096689964891/407483066087500000000}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Verification of the certificates}
\label{app:verify}

The accompanying supplement contains the certificate checks below. Section~\ref{sec:dns_arch} describes the separate simulation evidence.
\begin{enumerate}
\item \emph{Exact rational checks of Theorem~\ref{thm:skewpv}(2).} Both scripts use only the Python~3 standard library.
\begin{itemize}
\item \texttt{weighted\_pv\_replay.py} (SHA-256 {\scriptsize\ttfamily\seqsplit{142e72725915aca73873531d74202d274d985ec39d1d4bcb14b5819a8794db85}}): checks $f=8283/10000$ on both $20\times20$ blocks by rational reverse Schur elimination and reports the tail margin $726987/15130000$.
\item \texttt{weighted\_pv.py} (SHA-256 {\scriptsize\ttfamily\seqsplit{bac293cd8e4359870e6b57d8c8c7fd014a228ca69f1a9046a38ce4a8d4f1c741}}): checks the same factor by rational forward $LDL^T$ elimination.
\end{itemize}
\item \emph{Five transport bounds.} The archive \texttt{five-fixture-replay-v020.tar.gz} uses Python 3.12 with \texttt{python-flint==0.9.0} for 192-bit Arb arithmetic.
\begin{itemize}
\item Archive SHA-256: {\scriptsize\ttfamily\seqsplit{2626bc6eb745782bdedb845cded53b6a5ed06203e81f8a9f9de793910a339d98}}
\item \texttt{cases.tsv} SHA-256: {\scriptsize\ttfamily\seqsplit{b5e907c2ab9d901d15ac7ba0724c158caf5d01d1ddd9eac492654d7bec798407}}
\item Internal \texttt{SHA256SUMS} SHA-256: {\scriptsize\ttfamily\seqsplit{00038220c681c98a2845473222873d15ca2aeadf801c730b6ed23faa5940a4b4}}
\end{itemize}
Table~\ref{tab:replay} lists the eight cases in \texttt{cases.tsv}. For $\mathcal C_5$ the two checks share numerical routines but use different eliminations. Both recover the exact bound below the input ceiling $8254/1000$.

\end{enumerate}

\paragraph{Checking the archive and replaying the certificates.}
Unpack the archive, enter \texttt{five-fixture-replay/} and run \texttt{sha256sum -c SHA256SUMS}.
\begin{quote}
\texttt{python3 run.py -{}-check-archive} \quad (fast integrity check, $< 1\,\mathrm{s}$)\\
\texttt{python3 run.py -{}-out replay-output} \quad (full fresh 192-bit Arb replay)
\end{quote}
The fast \texttt{run.py -{}-check-archive} checks the digests, precision, input hashes and statuses. For each certificate it verifies the exact rational \texttt{nu\_upper}, \texttt{all\_k\_from} and consecutive modes from one to the start of the tail, excluding that endpoint. For the inconclusive case it checks \texttt{k\_from} and the poloidal tail coercivity diagnostic. With a fresh output directory, \texttt{run.py -{}-out replay-output} runs both \texttt{-{}-test} suites and checks the same fields on new results. A separate byte comparison matched all eight archived receipts (supplement README).

\FloatBarrier
\raggedbottom

\end{document}